\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,booktabs,tabularx,enumitem,microtype,tikz,xcolor,xurl}
\usepackage{needspace}
\DeclareMicrotypeSet[expansion]{bodytext}{encoding=T1, family=lmr, series=m, shape={n,it}}
\UseMicrotypeSet[expansion]{bodytext}
\usepackage{hyperref}

\definecolor{ink}{HTML}{142F45}
\definecolor{ocean}{HTML}{086961}
\definecolor{refblue}{HTML}{164577}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\setlist[enumerate]{label=\upshape(\arabic*)}
\newcommand{\continuedcontents}{%
  \newpage
  \begingroup
  \centering\contentsnamefont \contentsname\ (continued)\par
  \endgroup
  \nobreak\medskip
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}

\newcommand{\dd}{\,\mathrm{d}}

\newcommand{\rk}{\operatorname{rank}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\HH}{\mathsf H}

\newcommand{\lp}{\log^{+}}

\newcommand{\FF}{\mathcal F}

\newcommand{\ind}{\mathbf 1}

\newcommand{\CC}{\mathcal C}

\newcommand{\hn}{\mathcal H}
\newcommand{\bpar}{b(P_n)}
\newcommand{\ML}{L_n}

\newcommand{\fmark}{b_{\mathrm{end}}}
\newcommand{\cutbox}{\mathsf Q}
\newcommand{\coef}{\operatorname{coef}}

\hypersetup{
  pdftitle={The P\'or--Wood Blocker Conjecture: Convex-Position Counterexamples, Subdivision Ratios, and Localization},
  bookmarksnumbered=true, colorlinks=true,
  pdfsubject={Blocking points and visibility in finite planar point sets},
  pdfkeywords={blocking points, convex position, subdivision ratios, localization},
  linkcolor=black, citecolor=refblue, urlcolor=refblue, filecolor=refblue
}

\title[The P\'or--Wood Blocker Conjecture]{The P\'or--Wood Blocker Conjecture:\\
  Convex-Position Counterexamples,\\
  Subdivision Ratios, and Localization}
\author{Lutian Wang}
\hypersetup{pdfauthor={\authors}}
\date{December 29, 2026}


\begin{document}

\begin{abstract}
\small
We study the blocking-point conjectures of P\'or and Wood~\cite{PW} for finite planar point sets $P$ with at most $k$ points on any line and disjoint blocker sets $B\subset\R^2$ (with no collinearity restriction on $B$) intersecting every open line segment $(p,q)$ with $p,q\in P$. This paper brings together three closely related investigations with distinct methodological dependencies and verification status.

In Part~\ref{part:convex}, we give a completely elementary, unconditional counterexample to the convex-position conjecture of P\'or and Wood~\cite[Conjecture~12]{PW}: the strictly convex integer set $P_n=\{(2i,4i^2):1\le i\le n\}$ can be blocked by $o(n^2)$ points (and embeds projectively into any non-degenerate circular arc). We further determine the leading logarithmic term of the saving factor on $P_n$:
\[
\log\frac{n^2}{b(P_n)}=\left(\log 2+O\!\left(\frac{\log\log\log n}{\log\log n}\right)\right)\frac{\log n}{\log\log n},
\]
valid for arbitrary real blockers on the lower-bound side and realized by integer blockers on the upper-bound side, and we determine the exact minimum number of subdivision-ratio records on $P_n$.

In Part~\ref{part:ratios}, we investigate the total number $M=\sum_{b\in B} q_b$ of distinct subdivision-ratio records across all blockers, where $q_b$ counts distinct values of $\min(t,1-t)$ used at $b=(1-t)p+tq$. For every fixed $k\ge 2$, the minimum possible value of $M$ satisfies $n\exp(\Theta_k(\sqrt{\log n}))$, even when blocking only $\delta n^2$ pairs and allowing each segment to choose its recording point; in convex position we obtain the quadratic lower bound $M\ge n(n-2)/8$ (and $M\ge e^2/(4n^2)$ for $e$ pairs). We also construct a projective-grid counterexample to the literal formulation of~\cite[Conjecture~7]{PW}, and contrast bounded-collinearity settings using Sarkar's cubic-curve theorem~\cite{Sarkar} with the unrestricted blocker problem.

In Part~\ref{part:local}, we develop a localization framework aimed at~\cite[Conjectures~3 and~9]{PW} without imposing any collinearity bound on $B$. We formulate a local convex-position theorem: if every convex region $U$ satisfies $c(P\cap U)\le\psi(|V\cap U|)$ for a fixed function $\psi(s)=o(s)$, where $V=P\cup B$, then there are only $o_{k,\psi}(|V|^2)$ lines containing two points of $P$ and a third point of $V$. Combined with harmonic weighting and Tur\'an's theorem, this implies $b_{[k]}(n)/n\to\infty$ and the existence of arbitrarily large mutually visible cliques in linearly blocked configurations. The proof adapts the stationary-limit, scanning, and projective-rigidity program of Sarkar~\cite{Sarkar} (especially Section~9) to distinguish designated endpoints from unrestricted ambient blockers, and includes a global short-arc strengthening as well as a detailed verification roadmap. Because Part~\ref{part:local} relies on analytic inputs from~\cite{Sarkar} and has not yet undergone independent peer verification, its conclusions are presented explicitly as conditional candidate proofs.
\end{abstract}

\maketitle
\clearpage
\begingroup
  \fontsize{10}{11.5}\selectfont
  \makeatletter
  \renewcommand*\l@section{\@tocline{1}{1.5pt}{1pc}{}{}}
  \renewcommand*\l@subsection{\@tocline{2}{0pt}{3pc}{3pc}{}}
  \makeatother
  \pdfbookmark[1]{Contents}{contents}
  \tableofcontents
\endgroup
\clearpage

\section{Introduction and Overview}\label{sec:intro}

Let $P,B\subset\R^2$ be disjoint finite sets with $|P|=n$, such that every line contains at most $k$ points of $P$, where $k\ge 2$ is fixed, while no collinearity restriction is imposed on $B$. We say that $B$ \emph{blocks} $P$ if every pair of distinct points $p,q\in P$ satisfies $(p,q)\cap B\ne\varnothing$, where $(p,q)$ denotes the open line segment between $p$ and $q$. Define
\[
b_{[k]}(n)=\min_{\substack{|P|=n\\ \max_L |P\cap L|\le k}}\ \min_{\substack{P\cap B=\varnothing\\ B\text{ blocks }P}} |B|.
\]
In the journal version of P\'or and Wood~\cite{PW}, Conjecture~3 asks whether $b_{[2]}(n)/n\to\infty$, and Conjecture~9 asks the same for every fixed $k$ (written with no $\ell=k+1$ collinear points in~\cite{PW}). Conjecture~12~\cite[p.~36]{PW} asserts that every $n$-point set in convex position requires $\Omega(n^2)$ blockers, while Conjecture~7~\cite[p.~33]{PW} attempts to deduce affine small-doubling structure from linear blocking. For general position ($k=2$), classical benchmarks are the lower bound $(25/8-o(1))n$ of Dumitrescu, Pach, and T\'oth~\cite{DPT} and the upper bound $n\exp(O(\sqrt{\log n}))$ recorded by Matou\v{s}ek~\cite{Matousek} (building on Pach~\cite{Pach}).

This paper investigates these conjectures from three complementary directions, organized into three parts whose logical dependencies are strictly separated (summarized in Table~\ref{tab:overview}):

\begin{enumerate}
\item \textbf{Part~\ref{part:convex} (Counterexample in convex position; unconditional and self-contained).}
We disprove~\cite[Conjecture~12]{PW} by showing that the strictly convex parabolic point set $P_n=\{(2i,4i^2):1\le i\le n\}$ satisfies $b(P_n)=o(n^2)$, and embeds projectively into any non-degenerate circular arc (Theorem~\ref{thm:counter}). The short proof uses only quadratic residues and the Chinese remainder theorem; a second short proof uses Ford's multiplication-table bound~\cite{Ford}. We then establish the sharp logarithmic leading term $\log(n^2/b(P_n))=(\log 2+O(\eta))L_n$ where $L_n=\log n/\log\log n$ and $\eta=(\log\log\log n)/\log\log n$ (Theorem~\ref{thm:para}), matching integer-point constructions against lower bounds valid for arbitrary real blockers, and determine the exact minimum number of subdivision-ratio records on $P_n$ (Proposition~\ref{prop:match}).

\item \textbf{Part~\ref{part:ratios} (Subdivision ratios, additive energy, and projective grids; independent of Part~\ref{part:local}).}
Assigning to each blocked pair $\{p,q\}$ a witness $b=(1-t)p+tq\in(p,q)\cap B$ and counting distinct values $q_b$ of $\min(t,1-t)$ per blocker, we show that the total ratio-record count $M=\sum_{b\in B} q_b$ satisfies $\min M=n\exp(\Theta_k(\sqrt{\log n}))$, even for any fixed positive density $\delta n^2$ of blocked pairs and with flexible per-segment attribution (Theorem~\ref{th:tags}). The proof combines directional projections, conditional entropy minimization~\cite{Raghavan}, additive-energy estimates from Gowers--Green--Manners--Tao~\cite{GGMT}, and affine-group energy bounds of Petridis--Roche-Newton--Rudnev--Warren~\cite{PRRW}. In convex position, a direct upper/lower-chain argument gives $M\ge n(n-2)/8$ and $M\ge e^2/(4n^2)$ for any $e$ pairs (Theorem~\ref{th:chain}), separating ratio-record counts sharply from blocker counts. We also construct a projective-grid counterexample to the literal statement of~\cite[Conjecture~7]{PW}, and show how Sarkar's theorem~\cite[Theorem~1.1]{Sarkar} rules out linear blockers whenever $P\cup B$ has bounded collinearity.

\Needspace{14\baselineskip}
\item \textbf{Part~\ref{part:local} (Local convex position and stationary limits; candidate proof requiring independent verification).}
To eliminate collinearity bounds on $B$, we formulate Theorem~\ref{th:local}: if $P\subseteq V\subset\R^2$ has at most $k$ points of $P$ per line and every convex region $U$ satisfies $c(P\cap U)\le\psi(|V\cap U|)$ for a fixed $\psi(s)=o(s)$ (where $c(S)$ is the maximum size of a strictly convex-position subset of $S$), then only $o_{k,\psi}(|V|^2)$ lines carry at least two points of $P$ and a third point of $V$. Combined with harmonic weighting and Tur\'an's theorem, this yields Corollary~\ref{th:vis}: $b_{[k]}(n)/n\to\infty$ and every linearly blocked $P$ contains arbitrarily large mutually visible cliques. The proof adapts the triangular-grid, scanning, coordinate-recovery, stationary-limit, scalar-lift, and projective-rigidity architecture of Sarkar~\cite{Sarkar} while keeping unrestricted background points in the convex regions. We also develop a global short-arc strengthening (Theorem~\ref{th:global}) and conclude in Section~\ref{sec:audit} with a section-by-section verification roadmap and precise scope boundaries.
\end{enumerate}

\begin{table}[htbp]
\centering
\caption{Structure, dependencies, and verification status of the three parts.}
\label{tab:overview}
\renewcommand{\arraystretch}{1.2}
\small
\begin{tabularx}{\linewidth}{@{}p{.10\linewidth}>{\raggedright\arraybackslash}p{.29\linewidth}>{\raggedright\arraybackslash}p{.29\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Part & Core results & Main external inputs & Status and independence \\
\midrule
Part~\ref{part:convex} & $b(P_n)=o(n^2)$ (disproves~\cite[Conj.~12]{PW}); $\log(n^2/b(P_n))=(\log 2+o(1))\frac{\log n}{\log\log n}$; exact ratio-record count on $P_n$. & None for Theorems~\ref{thm:counter} and~\ref{thm:para}; \cite{Ford} only for an alternative proof in Section~\ref{sec:what}. & Completely self-contained and unconditional; independent of Parts~\ref{part:ratios}--\ref{part:local}. \\
\addlinespace
Part~\ref{part:ratios} & $\min M=n\exp(\Theta_k(\sqrt{\log n}))$; convex-position $M\ge n(n-2)/8$; projective-grid counterexample to~\cite[Conj.~7]{PW}. & \cite{GGMT,PRRW,Raghavan}; optional constant from~\cite{Song}; \cite[Thm.~1.1]{Sarkar} only in a bounded-collinearity comparison. & Main bounds unconditional on Part~\ref{part:local}; separates ratio records from blocker counts. \\
\addlinespace
Part~\ref{part:local} & Local convex-position Theorem~\ref{th:local}, Corollary~\ref{th:vis} (\cite[Conj.~3, 9]{PW}), and global curve strengthening Theorem~\ref{th:global}. & Proof program and Section~9 rigidity of~\cite{Sarkar}, plus~\cite{ST,PRRW,FK,Lindenstrauss,Kallenberg,LT}. & Candidate proof conditional on~\cite{Sarkar} and awaiting independent verification (see Section~\ref{sec:audit}). \\
\bottomrule
\end{tabularx}
\end{table}

\begin{samepage}
\begin{remark}
Neither Part~\ref{part:ratios} nor Part~\ref{part:local} resolves Pinchasi's quantitative strengthening $b_{[2]}(n)\gg n\log n$ or~\cite[Conjecture~11]{PW} (which asks about pairwise-crossing color classes). Likewise, Part~\ref{part:convex} determines the logarithmic order of the saving factor on the specific parabolic set $P_n$, not the minimum of $b(P)$ over all $n$-point sets in convex position.
\end{remark}
\end{samepage}

\clearpage
\part{A Counterexample to the Convex-Position Blocker Conjecture}\label{part:convex}

\section{Blocking All Open Line Segments}\label{sec:quick}

Conjecture~12 of P\'or and Wood \cite[p.~36]{PW} asserts that every $n$-point set in convex position in the plane requires $\Omega(n^2)$ blocking points. We show below that an explicit integer point set in strictly convex position requires only $o(n^2)$ blocking points; subsequent sections determine the leading logarithmic term of the saving factor for this point set.

Let $p_i = (2i, 4i^2)$ and $P_n = \{p_i : 1 \le i \le n\}$. Every tangent line to the parabola $y = x^2$ meets $P_n$ in at most one point, so all points of $P_n$ are vertices of its convex hull. Let $\bpar$ denote the minimum cardinality of a point set disjoint from $P_n$ that intersects every open line segment $(p_i, p_j)$ for $1 \le i < j \le n$. Blocking points are allowed to be collinear in arbitrary ways and may have arbitrary real coordinates.

\begin{theorem}\label{thm:counter}
We have $\bpar = o(n^2)$. The same counterexample can be placed inside any prescribed nondegenerate arc of a circle.
\end{theorem}

\begin{proof}
Let $i < j$ and $d = j - i$. For any integer $0 \le r < d$, set
\begin{equation}\label{eq:keypoint}
  X = i + j - r, \qquad H = d^2 - r^2, \qquad b = (X, X^2 + H).
\end{equation}
Since $X - 2i = d - r > 0$, $2j - X = d + r > 0$, and at abscissa $X$ the chord $(p_i, p_j)$ lies at height $(X - 2i)(2j - X) = H$ above the parabola $y = x^2$, the point $b$ lies in the open segment $(p_i, p_j)$. The condition $H > 0$ guarantees that $b \notin P_n$. It suffices to choose a single value of $r$ for each $1 \le d < n$: if $s$ distinct height differences $H$ are used, then since $X$ takes integer values strictly between $2$ and $2n$, at most $2ns$ blocking points are used in total.

Let $Q \le n$ be the product of the first $k$ odd primes, with $k$ chosen as large as possible. Set
\[
  F = \prod_{p \mid Q} \frac{2p}{p + 1}, \qquad
  m = 2^a Q, \qquad
  n\sqrt{F} \le m < 2n\sqrt{F}.
\]
Such a nonnegative integer $a$ exists. Modulo each odd prime $p$, there are $(p + 1)/2$ quadratic residues (including $0$). By the Chinese Remainder Theorem, there are at most $m/F$ quadratic residues modulo $m$, using only the trivial upper bound for the power-of-$2$ factor.

Partition $\{1, \dots, n - 1\}$ according to $d^2 \bmod m$. For the smallest $d$ in each class, set $r = 0$. For every other $d$ in the same class, let $r$ be the smallest element of that class; then $H = d^2 - r^2$ is a positive multiple of $m$ not exceeding $n^2$. Therefore,
\[
  s \le \frac{m}{F} + \frac{n^2}{m} \le \frac{3n}{\sqrt{F}}, \qquad
  \bpar \le \frac{6n^2}{\sqrt{F}} = o(n^2),
\]
because $k \to \infty$ as $n \to \infty$ and $F \ge (3/2)^k$.

Finally, the projective transformation $(x,y) \mapsto (2x/(1+y), (y-1)/(1+y))$ has strictly positive denominator on the convex hull of $P_n$, preserves open line segments, and maps the parabola $y = x^2$ onto the unit circle. First rescaling $(x,y) \mapsto (tx, t^2 y)$ with $t > 0$ sufficiently small and then rotating the circle places the image inside any prescribed nondegenerate arc.
\end{proof}

\Needspace{22\baselineskip}
\section{How One Point Blocks Chords of Different Lengths}\label{sec:what}

Take $n = 13$ as an example. For the length parameter $d = 7$ we take $r = 5$, and for $d = 5$ we take $r = 1$; both choices give $H = 24$. Formula~\eqref{eq:keypoint} also permits replacing $-r$ with $+r$. Setting $X = 14$, the single point $(14, 220)$ simultaneously blocks the four chords displayed in Figure~\ref{fig:parabola-shared}. Throughout this part, the ``length'' of a chord always refers to half the difference of its $x$-coordinates (that is, $d = j - i$), rather than Euclidean distance.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.97cm,y=.102cm]
\draw[gray!40] (0,-.6)--(0,37);
\draw[ink!55,line width=.85pt,domain=-6:6,samples=100] plot (\x,{\x*\x});
\draw[ocean,line width=1.12pt] (-6,36)--(1,1) (-1,1)--(6,36);
\draw[orange!85!black,line width=1.12pt] (-3,9)--(2,4) (-2,4)--(3,9);
\foreach \x in {-6,-5,...,6} {
  \fill[ink] (\x,{\x*\x}) circle(1.8pt);
  \pgfmathtruncatemacro{\idx}{\x+7}
  \node[below=2pt,font=\footnotesize,color=ink] at (\x,{\x*\x}) {$\idx$};
}
\fill[white] (0,6) circle(4pt);
\fill[red!75!black] (0,6) circle(2.7pt);
\draw[red!75!black,thin] (0,6.9)--(0,20);
\node[above=1pt,fill=white,inner sep=1pt,text=red!70!black,font=\small] at (0,20) {$(14,220)$};
\node[anchor=west,font=\small,text=ocean] at (-2.7,35) {$d=7$};
\node[anchor=west,font=\small,text=orange!85!black] at (1.4,35) {$d=5$};
\end{tikzpicture}
\caption{The point set $P_{13}$ after an affine transformation, with points labeled by their indices $1, \dots, 13$. The teal chords join $(1,8)$ and $(6,13)$ ($d = 7$), while the orange chords join $(4,9)$ and $(5,10)$ ($d = 5$); all four are blocked by the single point $(14,220)$.}
\label{fig:parabola-shared}
\end{figure}

\medskip\noindent\textbf{Relation to the complete bipartite graph in \cite{PW}.}\
P\'or and Wood \cite[p.~34]{PW} already used products on opposite sides of a parabola to block a complete bipartite graph: taking $x$-coordinates $\pm 2^i$, only $2m - 1$ points suffice to block all $m^2$ cross-chords. Section~\ref{sec:quick} instead uses arithmetic-progression parameters so that different chord lengths share a common pool of height differences across all translates, thereby covering \emph{all} pairs of points, including same-side chords.

\medskip\noindent\textbf{Another short proof.}\
One may also use only vertical bisectors. Split $s$ consecutive endpoints into two adjacent halves and use the vertical line at the odd integer abscissa $X$ separating them. For every chord crossing between the two halves, the two horizontal distances to $X$ are positive integers at most $s$, so the number of blocking points needed on this vertical line is at most $T(s)$, the number of distinct entries in the $s \times s$ multiplication table. Recurse within each half. For $n = 2^u$, every pair of points is blocked at the first level where its endpoints are separated, giving
\[
  \bpar \le \sum_{j=0}^{u-1} 2^j T(n/2^j)
  \ll \frac{n^2}{(\log n)^\delta (\log\log n)^{3/2}},
  \qquad
  \delta = 1 - \frac{1 + \log\log 2}{\log 2}.
\]
Here we apply Ford's multiplication table estimate \cite{Ford} to the levels with $2^j \le \sqrt{n}$, while the remaining levels contribute $O(n^{3/2})$ in total. For general $n$, one may pad to the next power of $2$ and delete the extra endpoints. Even the qualitative bound $T(s) = o(s^2)$ already yields a counterexample. The proof in Section~\ref{sec:quick} does not require the multiplication table theorem.

\medskip\noindent\textbf{Scope.}\
This counterexample refutes Conjecture~12 of \cite[p.~36]{PW}. The quantity $\bpar$ remains far larger than $n \log n$, so it is entirely consistent with the superlinear lower bounds asked for in Conjectures~3 and~9 of \cite{PW}, and it does not affect the quadratic lower bound for regular polygons.

\section{The Blocker Number for Arithmetic Abscissas}\label{sec:strong}

From this section onward, $\log$ denotes the natural logarithm, while $\log_2$ denotes the base-$2$ logarithm. For sufficiently large $n$, write
\[
  G = \log n, \qquad s = \log\log n, \qquad
  \ML = G/s, \qquad \eta = \frac{\log s}{s}.
\]

\begin{theorem}\label{thm:para}
Let $P_n$ be as in Section~\ref{sec:quick}. Its minimum number of blocking points satisfies
\begin{equation}\label{eq:sharp}
  \log \frac{n^2}{\bpar}
  = (\log 2)\ML + O(\eta \ML).
\end{equation}
For the upper bound, all blocking points may be required to have integer coordinates. The lower bound allows arbitrary real blocking points, and holds even if one only requires blocking any prescribed collection of at least $\delta n^2$ pairs, for any fixed $\delta > 0$.
\end{theorem}

This determines the leading logarithmic term of the saving factor, though not the asymptotics of $\bpar$ up to a constant factor. The remainder of this section and Section~\ref{sec:lower} prove the upper and lower bounds, respectively; neither proof requires \cite{Ford} or any preprint concerning cubic curves.

\subsection{Many available height differences for each length}

Partition the lengths $d$ into dyadic ranges $D \le d < 2D$ (with $D$ a power of $2$). When $D < n e^{-\ML}$, we simply set $r = 0$ for all such $d$, contributing fewer than $2n e^{-\ML}$ height differences in total. Assume henceforth that $n e^{-\ML} \le D \le n$. Let $Q$ be the product of the longest initial segment of odd primes whose product does not exceed $D$, and let $k$ be the number of its prime factors. Then, uniformly in $D$,
\begin{equation}\label{eq:prime}
  D/Q \ll \log D, \qquad k = (1 + O(\eta))\ML.
\end{equation}

\medskip\noindent\textbf{Elementary justification of the prime estimates.}\
For $x = 2m$, we have $\binom{2m}{m} \ge 4^m / (2m + 1)$. By Legendre's formula for the prime valuation of factorials, the exponent of each prime $p$ in $\binom{2m}{m}$ is at most $\lfloor \log(2m)/\log p \rfloor$, since the floor difference at each power of $p$ is either $0$ or $1$. Thus $\binom{2m}{m} \le (2m)^{\pi(2m)}$, whence $\pi(x) \gg x/\log x$. Consequently, the $j$-th odd prime $p_j$ satisfies $j + 1 \le p_j \ll j\log(2j)$. Summing logarithms gives
\[
  k\log k - O(k) \le \log Q \le k\log k + O(k\log\log(3k)).
\]
From $Q \le D < Q p_{k+1}$, we first deduce $k \asymp G/s$; substituting back $\log k = s - \log s + O(1)$ and $\log D = G + O(\ML)$ yields \eqref{eq:prime}.

The admissible values of $r$ for a given $d$ include all integers satisfying
\[
  0 \le r < Q, \qquad r^2 \equiv d^2 \pmod{Q}.
\]
Because $Q \le D \le d$, all of them are strictly smaller than $d$. Let $\nu(d)$ denote the number of prime factors of $Q$ that divide $d$. Modulo each prime dividing $Q$, there are either one or two solutions, so there are exactly $2^{k - \nu(d)}$ such integers $r$. They produce distinct height differences $H = d^2 - r^2$, all of which are positive multiples of $Q$.

\subsection{Sharing height differences across different lengths}\label{sec:greedy}

Set $t = \lceil k/\log k \rceil$. We first handle the lengths with $\nu(d) \ge t$. For any $t$ primes dividing $Q$, their product is at least $t!$, so it has at most $2D/t!$ multiples in $[1, 2D)$. Hence the number of such lengths is at most
\begin{equation}\label{eq:rare}
  2D \binom{k}{t} / t!
  \le 2D (e^2 k / t^2)^t
  \le D \exp\big(-(1 - O(\eta))k\big).
\end{equation}
The last inequality uses $\log t = \log k - \log\log k + o(1)$. For each of these lengths, we simply take $r = 0$.

Each remaining length $d$ corresponds to the set
\[
  \hn_d = \{d^2 - r^2 : 0 \le r < Q,\ r^2 \equiv d^2 \pmod{Q}\},
  \qquad |\hn_d| \ge 2^{k-t}.
\]
The common universe $\{Q, 2Q, \dots, \lfloor 4D^2/Q \rfloor Q\}$ containing all these sets has size $U \le O(D \log D)$. It now suffices to select a set that intersects every $\hn_d$.

\begin{lemma}[Greedy hitting set]\label{lem:greedy}
Suppose there are at most $D$ subsets of a universe of size $U$, each containing at least $w$ elements. Then one can choose at most $\lceil (U/w)\log(2D) \rceil$ elements so that every subset is hit.
\end{lemma}

\begin{proof}
Whenever $q$ subsets remain unhit, averaging over incidences shows that at least one element hits at least $qw/U$ of them. Repeatedly picking such an element leaves at most $D(1 - w/U)^j \le D e^{-jw/U}$ unhit subsets after $j$ steps. The stated number of steps makes this bound strictly less than $1$.
\end{proof}

Applying Lemma~\ref{lem:greedy}, the total number of height differences needed for this dyadic range is at most
\begin{align*}
  & D\exp\big(-(1 - O(\eta))k\big) + O\big(D(\log D)^2 2^{-k+t}\big) + 1 \\
  &\qquad \le D\exp\big(-(\log 2 - O(\eta))\ML\big).
\end{align*}
Here $t = O(\ML/s)$ and $\log\log D = O(s) = o(\eta \ML)$, while the first term is absorbed because $1 > \log 2$. Summing over all dyadic ranges $D$ (whose sum is less than $2n$) and adding the small-length contribution, the total number of distinct height differences required is at most
\begin{equation}\label{eq:heightup}
  n \exp\big(-(\log 2 - O(\eta))\ML\big).
\end{equation}
For each $d$, fix one hit height difference and recover the corresponding $r$. Applying \eqref{eq:keypoint} to every chord, each height difference requires at most $2n$ integer $x$-coordinates. Together these give the upper bound on $\bpar$ in Theorem~\ref{thm:para}.

\begin{remark}
In Section~\ref{sec:quick}, each quadratic residue class borrowed only a single value of $r$ from its smallest length. Here we use a smaller modulus instead, leaving $2^{(1+o(1))\ML}$ options for almost every length, and then make a unified choice across all lengths. The entire procedure produces only points that actually lie on open chords of $P_n$.
\end{remark}

\section{Lower Bound for Arbitrary Real Blocking Points}\label{sec:lower}

Define the \emph{load} of a point to be the number of distinct chords of $P_n$ that it blocks in their interiors. In this section we prove that, after discarding $o(n)$ lengths, every point blocking at least one of the remaining chords has total load at most
\begin{equation}\label{eq:cap}
  \exp\big((\log 2 + O(\eta))\ML\big).
\end{equation}
It is essential to allow points whose $x$-coordinates have nontrivial denominators; applying the integer-coordinate divisor bound directly to all points would miss this part of the argument.

\subsection{Writing concurrent chords as congruent factor pairs}

Suppose $b = (X, Y)$ blocks at least two chords. Every chord $(p_i, p_j)$ passing through $b$ satisfies
\[
  Y = 2(i + j)X - 4ij, \qquad 2i < X < 2j.
\]
Two distinct chords through $b$ have no common endpoint. If their left endpoint indices satisfy $i < i'$, then $X - 2i > X - 2i'$. From $(X - 2i)(2j - X) = Y - X^2 = (X - 2i')(2j' - X)$, we must have $j < j'$, and hence $i < i' < j < j'$. Subtracting the two equations shows that $X = u/h$ is a rational number in lowest terms, with
\[
  1 \le h \le (i' + j') - (i + j) = (j' - i) - (j - i') < n, \qquad v = hY \in \Z.
\]
Consequently,
\begin{equation}\label{eq:factors}
  \begin{gathered}
    A = u - 2hi, \quad B = 2hj - u, \quad K = hv - u^2 = AB, \quad A + B = 2hd, \\
    A, B \in \Z_{>0}, \qquad A \equiv u \pmod{h}, \qquad
    \gcd(K, h) = 1, \qquad K \le h^2 n^2.
  \end{gathered}
\end{equation}
Each chord through $b$ determines a distinct positive divisor $A$ of $K$; conversely, given the point $b$ and the divisor $A$, one recovers $i$ and $j$ uniquely.

\subsection{Splitting the prime factors into two ranges}

Set $z = G/s^4$ and $y = 2z$. For any integer $1 \le K \le n^4$, factor $K = K_0 K_1$, where $K_0$ contains all prime factors of $K$ not exceeding $y$ with their full multiplicities, and all prime factors of $K_1$ are strictly greater than $y$. Let $q(K)$ be the number of prime factors of $K_1$ counted with multiplicity, and let $\tau$ denote the positive divisor function. Since each prime exponent is $O(G)$,
\begin{equation}\label{eq:smooth}
  \begin{gathered}
    \log \tau(K_0) \ll y \log G = O(G/s^3), \qquad
    q(K) \le 4G/\log y = O(\ML), \\
    \tau(K) \le \tau(K_0) 2^{q(K)} = \exp(O(\ML)).
  \end{gathered}
\end{equation}
These bounds hold uniformly for all $K$. Next we sharply narrow the permissible range of $q(K)$ for most lengths, and then exploit the congruence condition in \eqref{eq:factors} to control the extra prime factors allowed by the denominator.

\subsection{Excluding only very few lengths}\label{sec:rare}

For any $x \le 4n^4$, we have
\begin{equation}\label{eq:rankin}
  \sum_{K \le x} z^{q(K)}
  \le x \prod_{y < p \le x} (1 - z/p)^{-1}
  \le x \exp(O(G/s^3)).
\end{equation}
In the first inequality we bound $z^{q(K)}$ above by $\sum z^{q(d)}$ over all divisors $d \mid K$ whose prime factors all exceed $y$ (which includes the term $d = K_1$), and use that each such $d$ has at most $x/d$ multiples up to $x$. In the second inequality we use $z/p < 1/2$ together with $\sum_{p \le x} 1/p = O(\log\log(3x))$. To verify this elementary estimate, for $x \ge 3$ take $\sigma = 1 + 1/\log x$; then
\[
  \sum_{p \le x} \frac{1}{p}
  \le e \sum_{p \le x} p^{-\sigma}
  \le e \log \prod_{p \le x} (1 - p^{-\sigma})^{-1}
  \le e \log(1 + \log x).
\]
The final inequality expands the finite product and bounds the resulting sum by $\sum_{j \ge 1} j^{-\sigma} \le 1 + 1/(\sigma - 1)$.

Partition the possible denominators $h$ into dyadic ranges $H \le h < 2H$, where $H$ is a power of $2$ (temporarily not denoting a height difference). Let $\alpha_0 = (\log H)/G \in [0, 1]$, so that $K \le 4H^2 n^2$. Call an integer $K$ in this range \emph{exceptional} if
\[
  q(K) > (1 + 2\alpha_0 + 20\eta)\ML.
\]
By \eqref{eq:rankin}, the logarithm of the number of exceptional integers $K$ is at most
\begin{align*}
  &(2 + 2\alpha_0)G - (1 + 2\alpha_0 + 20\eta)\ML \log z + O(1 + G/s^3) \\
  &\qquad = \bigl(1 - (16 - 8\alpha_0)\eta + 80\eta^2\bigr)G + O(1 + G/s^3)
  \le (1 - 6\eta)G.
\end{align*}
Here $\log z = s - 4\log s$, and the inequality holds simultaneously for all ranges once $n$ is sufficiently large.

\medskip\noindent\textbf{How to avoid summing over all denominators.}\
For a fixed $K$, first enumerate all positive factor pairs $AB = K$, and then enumerate all positive divisors $2h$ of $A + B$; this uniquely determines $d = (A + B)/(2h)$. These two enumerations together yield at most
\[
  \tau(K) \max_{AB = K} \tau(A + B) = \exp(O(\ML))
\]
possibilities. Here one may restrict to feasible representations with $K \le n^4$ and $A + B \le 2n^2$, or enlarge the constant range in \eqref{eq:smooth} to $2n^4$. There is no need to enumerate $X$, $Y$, or the endpoint indices. Multiplying by the $O(G)$ dyadic denominator ranges produces at most $n \exp(-\eta G) = o(n)$ exceptional lengths in total, because $\eta G / \ML = \log s \to \infty$.

Therefore, whenever a point blocks a chord of a non-exceptional length and has total load at least $2$, setting $\alpha = (\log h)/G$, we have
\begin{equation}\label{eq:rbound}
  q(K) \le (1 + 2\alpha + 20\eta)\ML.
\end{equation}
The dependence on $h$ here cannot yet be discarded.

\subsection{How congruences cancel the effect of the denominator}\label{sec:distance}

Fix such a point $b$. Group all permissible divisors $A$ according to their $K_0$-part and the dyadic interval $[2^j, 2^{j+1})$ in which $A$ lies. Since $A \le 2n^2$, there are at most $O(G)\tau(K_0)$ groups. Within a single group, list the $q = q(K)$ prime factors of $K_1$ in nondecreasing order as $p_1, \dots, p_q$, repeating each prime according to its multiplicity. Encode each $A$ as a binary vector of length $q$ by selecting the first $m$ positions of a prime whenever that prime divides $A$ to the exact power $m$. Assign weight $\log p_j$ to the $j$-th coordinate.

For two distinct divisors $A, A'$ in the same group, let $g = \gcd(A, A')$. The total weight of the coordinates where their binary vectors differ satisfies
\[
  \log(A/g) + \log(A'/g) \ge 2\log h - \log 2.
\]
Indeed, $\gcd(g, h) = 1$, so by \eqref{eq:factors} the two quotients $A/g$ and $A'/g$ are distinct and congruent modulo $h$; hence the larger one is at least $h$. Belonging to the same dyadic interval forces the smaller one to be at least $h/2$.

Allow the lightest
\[
  l = \left\lfloor q\,\frac{(4\alpha - \eta)_+}{2 + 2\alpha} \right\rfloor
\]
coordinates to vary, and fix the remaining $q - l$ coordinates. If $l = 0$, at most one vector remains. Otherwise, the total weight of the varying coordinates is at most $(4\alpha - \eta)G$, because the average weight of the $l$ lightest coordinates is at most the average weight of all coordinates, and $\log K_1 \le (2 + 2\alpha)G$. Suppose $J$ vectors share a given assignment to the $q - l$ fixed coordinates. Drawing two of them independently and uniformly at random, any coordinate differs with probability at most $1/2$. Comparing the expected total weight of differing coordinates gives
\[
  (1 - 1/J)(2\alpha G - \log 2) \le (4\alpha - \eta)G/2.
\]
Rearranging yields $J \le (2\alpha G - \log 2)/(\eta G/2 - \log 2) = O(1/\eta)$. This is a weighted binary average-distance argument.

Hence the total load $D_b$ is at most $O(G/\eta)\tau(K_0) 2^{q - l}$. Substituting \eqref{eq:smooth} and \eqref{eq:rbound},
\begin{align}
  \log_2 D_b
  &\le \left(\frac{1 - \alpha}{1 + \alpha} + \eta\right) q + O(\eta \ML) \notag \\
  &\le \left(1 - \frac{2\alpha^2}{1 + \alpha} + O(\eta)\right) \ML.
  \label{eq:denom}
\end{align}
The second step uses $(1 + 2\alpha)(1 - \alpha)/(1 + \alpha) = 1 - 2\alpha^2/(1 + \alpha)$. This establishes \eqref{eq:cap}. Each length corresponds to at most $n$ chords, so all exceptional lengths together involve only $o(n^2)$ chords. Among any prescribed collection of at least $\delta n^2$ blocked chords, the remaining at least $\delta n^2/2$ chords must be blocked by points whose load satisfies \eqref{eq:cap}. Dividing yields the lower bound of Theorem~\ref{thm:para}, and combining it with \eqref{eq:heightup} proves \eqref{eq:sharp}.\hfill$\square$

\Needspace{13\baselineskip}
\section{Quantitative Consequences}\label{sec:consequences}

\medskip\noindent\textbf{Dense subsets and circles.}\
If $P_n$ is replaced by any subset of $m \ge c n$ of its endpoints, with $c > 0$ fixed, retaining the blocking points used for these endpoints gives the upper bound, while the positive-density form of Theorem~\ref{thm:para} gives the lower bound. Hence \eqref{eq:sharp} remains valid with $n$ replaced by $m$. The projective transformation of Section~\ref{sec:quick} and its inverse have denominators of constant sign on the respective convex hulls. After deleting all unused blocking points, feasible blocker sets for the two configurations map bijectively onto one another, so the minimum values on both sides are equal.

\medskip\noindent\textbf{Denominators in near-optimal configurations.}\
Suppose $n^2 \exp(-(\log 2 + o(1))\ML)$ points are used to block all chords of $P_n$, and assign one of these points to each chord. Then for every fixed $\epsilon > 0$, all but $o(n^2)$ chords are assigned a point whose $x$-coordinate is a rational number with denominator less than $n^\epsilon$. Indeed, points that block only a single chord account for $o(n^2)$ chords in total. After deleting the exceptional lengths and applying \eqref{eq:denom} to points with $\alpha \ge \epsilon$, the total remains $o(n^2)$. This quantifier is counted per chord.

\medskip\noindent\textbf{Covering numbers for positive differences of squares.}\
If $f(N)$ denotes the minimum cardinality of a set $T$ of positive integers such that for every $1 \le d \le N$ there exists an integer $0 \le r < d$ with $d^2 - r^2 \in T$, then
\[
  \log \frac{N}{f(N)}
  = \left(\log 2 + O\!\left(\frac{\log\log\log N}{\log\log N}\right)\right)
    \frac{\log N}{\log\log N}.
\]
The upper bound follows from \eqref{eq:heightup}, and the lower bound follows from $b(P_{N+1}) \le 2(N + 1) f(N)$. Because the height differences are required to be positive, the zero difference is never used.

\subsection{Why the maximum load of a single point does not suffice}

Write $D_{\max}$ for the maximum number of chords that any single blocking point can block. Then
\begin{equation}\label{eq:maxd}
  \log_2 D_{\max} = (2 + o(1))\ML.
\end{equation}
For the upper bound, follow the average-distance estimate of Section~\ref{sec:distance}, replacing \eqref{eq:rbound} with $q \le (2 + 2\alpha)G/\log y = (2 + 2\alpha + O(\eta))\ML$, which gives $\log_2 D_b \le (2 - 2\alpha + O(\eta))\ML$.

For the lower bound, let $Q$ be the largest product of an initial segment of odd primes not exceeding $n^{2 - \eta}$. As in \eqref{eq:prime}, $Q$ has $(2 + o(1))\ML$ distinct prime factors. Draw a divisor $a \mid Q$ uniformly at random and set $b = Q/a$. Each prime factor of $Q$ is chosen independently with probability $1/2$, so $\log a$ has mean $\tfrac{1}{2}\log Q$ and variance $\tfrac{1}{4}\sum_{p \mid Q} (\log p)^2 = O(Gs)$. Since $Gs = o((\eta G)^2)$, Chebyshev's inequality shows that a $1 - o(1)$ fraction of divisors satisfy $a, b \le n/3$. Setting $j = \lfloor n/2 \rfloor$, the point $(2j, 4j^2 + 4Q)$ blocks every pair $(p_{j-a}, p_{j+b})$, and the resulting chords are distinct. Thus \eqref{eq:maxd} holds. The leading logarithmic term of the single-point extremum is exactly twice the upper bound required for typical chord lengths.

\Needspace{28\baselineskip}
\section{Counting Blocker--Ratio Records Simultaneously}\label{sec:match}

Take $n$ points on the parabola $y = x^2$ with arbitrary $x$-coordinates $x_1 < \cdots < x_n$, and assign an interior blocking point to each chosen chord. A \emph{record} consists of a blocking point $b$ together with the undirected division ratio $\min(t, 1 - t)$, where $b = (1 - t)p + tq$. In this section we also treat the blocking points as freely selectable and seek the minimum number $M_{\min}$ of distinct records. Let $e$ denote the number of chosen chords.

\begin{proposition}\label{prop:match}
Group the chosen chords by their horizontal span $D$. Within each group, list the left-endpoint $x$-coordinates and join two of them by an edge if their absolute difference is strictly less than $D$. Let $\nu_D$ be the maximum matching size of this graph. Then
\[
  M_{\min} = e - \sum_D \nu_D.
\]
For all chords of $P_n$, the exact value is
\[
  M_{\min} = \binom{n}{2} - \left\lfloor (n - 2)^2 / 4 \right\rfloor
  = n^2/4 + O(n).
\]
\end{proposition}

\begin{proof}
For a given record, let the blocking point be $(X, Y)$ and the undirected ratio be $u$. The horizontal span $D$ must satisfy
\[
  Y - X^2 = u(1 - u)D^2.
\]
Thus $D$ is fixed, and the left-endpoint $x$-coordinate belongs to $\{X - uD, X - (1 - u)D\}$. A single record can therefore be used by at most two chords; if it is used by two chords, the distance between their left endpoints is strictly less than $D$.

Conversely, suppose two chords of horizontal span $D$ have left-endpoint $x$-coordinates $a < a'$ with $a' - a < D$. The two chords intersect at abscissa $X = (a + a' + D)/2$, since the two horizontal distances from the endpoints to $X$ are exchanged between the two chords. Thus the undirected ratio is the same on both chords, and the intersection lies in the interior of both. Every matching can therefore be realized with two matched chords sharing a single record, while every unmatched chord takes an arbitrary interior point. Conversely, in any assignment the pairs of chords sharing a record form a matching, so no fewer records are possible.

To find a maximum matching, scan from left to right. If the leftmost vertex is not adjacent to its immediate neighbor, it must remain alone. If it is adjacent to its immediate neighbor, then some maximum matching pairs them together: if each currently has another partner, both partners lie to the right of the second vertex at distance less than $D$ from it and can still be paired with each other; if only one has a partner, we simply replace that edge. Induction establishes the greedy matching algorithm.

For $P_n$, the group of horizontal span $2d$ has $n - d$ chords. No pairing is possible for $d = 1$, whereas for $d \ge 2$ adjacent chords can be paired. Hence the sum of the matching sizes is $\sum_{j=1}^{n-2} \lfloor j/2 \rfloor = \lfloor (n - 2)^2/4 \rfloor$.
\end{proof}

\begin{remark}
On the same point set $P_n$, the number of blocking points can be $o(n^2)$, yet no matter how those points are chosen, the total number of blocker--ratio records is always at least $(1/4 + o(1))n^2$. This directly tests the limitation of passing from ratio-record counts back to blocking-point counts in Part~\ref{part:ratios}.
\end{remark}

\Needspace{40\baselineskip}
\section{Computational Experiments and Literature Remarks}\label{sec:num}

\medskip\noindent\textbf{Empirical sizes of the constructions.}\
Each entry in Table~\ref{tab:constructions} reports the actual number of distinct blocking points used. The first construction uses the quadratic residue classes from Section~\ref{sec:quick}, and the second uses recursive vertical bisection from Section~\ref{sec:what}. The third applies greedy hitting-set selection directly to the congruence solutions $0 \le r < Q$ within each dyadic range (in the finite tests this also includes the small and exceptional lengths). The fourth places all height differences $d^2 - r^2$ with $0 \le r < d$ into a single table and repeatedly selects the height difference covering the largest number of uncovered lengths, breaking ties by choosing the smallest height difference. Blocking points are assigned via \eqref{eq:keypoint} and deduplicated.

\begin{table}[htbp]
\centering
\caption{Number of distinct blocking points used on $P_n$ by four explicit constructions.}
\label{tab:constructions}
\begin{tabular}{rrrrrr}
\toprule
Points $n$ & All chords & Residue classes & Vertical bisection & Dyadic greedy & Global greedy \\
\midrule
16 & 120 & 119 & 73 & 120 & 90 \\
32 & 496 & 438 & 269 & 455 & 285 \\
64 & 2,016 & 1,577 & 984 & 1,645 & 890 \\
128 & 8,128 & 6,245 & 3,657 & 6,421 & 2,883 \\
256 & 32,640 & 21,641 & 13,750 & 22,962 & 8,613 \\
512 & 130,816 & 70,820 & 52,462 & 74,344 & 26,923 \\
1,024 & 523,776 & 260,048 & 201,426 & 273,150 & 84,232 \\
\bottomrule
\end{tabular}
\end{table}

The global greedy algorithm obeys the same asymptotic guarantee. If the optimal set of height differences has size $f(n - 1)$, then each step hits at least a $1/f(n - 1)$ fraction of the remaining lengths, so the number selected exceeds $f(n - 1)$ by at most a factor of $O(\log n)$. The values in Table~\ref{tab:constructions} provide constructive upper bounds only and do not establish finite optimality.

\medskip\noindent\textbf{Reproducibility and finite verification.}\
The end of \texttt{anc/parabola.json} lists the $1023$ offsets for $n = 1024$, with the $d$-th entry equal to $r(d)$. Without repeating the search, running \texttt{anc/verify\_certificate.py} verifies pairwise the open-segment membership, the total of $110$ height differences, and the $84,232$ integer blocking points.

In addition, \texttt{anc/parabola.py} computes the exact intersections of all $58,905$ pairs of crossing chords for $n = 36$, obtaining $47,142$ distinct points, of which $43,166$ have non-integer $x$-coordinates. From each intersection point, it independently reconstructs all chords passing through it and verifies the factor pairs, congruences, and average-distance bound. It also checks the greedy matching algorithm of Section~\ref{sec:match} against exact recursive computation on $4,095$ sets of $x$-coordinates. Finite checks do not verify asymptotic limits.

\medskip\noindent\textbf{Relation to the literature.}\
All references to the original problem follow the numbering in the journal version of \cite{PW}. The product of the two horizontal distances on a parabola and the complete bipartite graph example with geometric-progression $x$-coordinates come from \cite{PW}. This part uses arithmetic-progression $x$-coordinates and first seeks shared positive differences of squares indexed by chord length. Section~\ref{sec:what} presents the multiplication table approach as an alternative derivation; the estimate of \cite{Ford} is used only in that paragraph. This part does not rely on Part~\ref{part:ratios}, Part~\ref{part:local}, or their preprint inputs. No claim of priority is made.

\clearpage
\part{Subdivision Ratios, Additive Energy, and Projective Grids}\label{part:ratios}

\section{The Original Problem and Two Counts}\label{sec:q}

Let $P, B \subset \R^2$ be disjoint finite sets with $|P| = n$ such that every line contains at most $k$ points of $P$, where $k \ge 2$ is fixed. The collinearity of $B$ is completely unrestricted. We say that $B$ \emph{blocks} $P$ if $(p,q) \cap B \neq \varnothing$ for all distinct $p,q \in P$, where $(p,q)$ denotes the open line segment joining $p$ and $q$. Write
\[
  b_{[k]}(n) = \min_{\substack{|P|=n\\ \max_L |P\cap L|\le k}}
               \ \min_{B \text{ blocks } P} |B|.
\]
In the journal version of P\'or and Wood~\cite{PW}, Conjecture~3 (p.~31) asks whether $b_{[2]}(n)/n \to \infty$, and the standard reading of Conjecture~9 (p.~35) asks whether the same holds for every fixed $k$ (the original text states no $\ell = k+1$ collinear points). P\'or and Wood~\cite{PW} also record Pinchasi's stronger question asking whether $b_{[2]}(n) \gg n\log n$. Dumitrescu, Pach, and T\'oth~\cite[Theorem~1]{DPT} proved the general lower bound $(25/8 - o(1))n$ (see also Matou\v{s}ek~\cite[Theorem~3]{Matousek}). We make no claim of optimality for general lower bounds on $b_{[k]}(n)$.

\medskip\noindent\textbf{How many ratios each point uses.}\
For each unordered pair of distinct points in $P$, select one blocking point $b \in (p,q) \cap B$; after orienting the pair as $(p,q)$, write
\[
  b = (1-t)p + tq, \qquad 0 < t < 1.
\]
Let $q_b$ be the number of distinct values of $\min(t, 1-t)$ occurring at $b$, with the convention $q_b = 0$ for unused points $b$. Define $M = \sum_{b \in B} q_b$. The same ratio occurring at two different blocking points is counted twice. A single blocking point may serve many pairs of endpoints, and different pairs may occur with different ratios.

\begin{theorem}[Total number of subdivision ratios]\label{th:tags}
For every admissible pair $(P,B)$ and every choice of blockers,
\[
  M \gg_k n \exp\bigl(c_k \sqrt{\log n}\bigr).
\]
There exist examples with no three collinear points in $P$ achieving $M \le n \exp(C\sqrt{\log n})$. The lower bound also holds when only at least $\delta n^2$ pairs of points in $P$ are required to be blocked, with the implied constant allowed to depend on $\delta > 0$.
\end{theorem}

\begin{remark}
If each blocking point uses at most $q$ distinct ratios, then Theorem~\ref{th:tags} immediately implies $|B| \gg_k q^{-1} n \exp(c_k \sqrt{\log n})$. If $|B| \le Cn$, then the average number of ratios per blocker must be large. Because the original conjecture allows $q_b$ to vary arbitrarily with both the point $b$ and the size $n$, this result alone does not resolve the original conjecture.
\end{remark}

\medskip\noindent\textbf{Distinguishing three classes of problems.}\
Conjecture~7 of~\cite[p.~33]{PW} attempts to deduce an affine small-doubling structure from linear-size blocking; Section~\ref{sec:partition} shows that it admits a counterexample. Conjecture~12 of~\cite[p.~36]{PW} asks for a quadratic lower bound in convex position; Section~\ref{sec:chain} proves a quadratic bound for ratio records, whereas Part~\ref{part:convex} gives a counterexample for the number of blocking points itself. Blocking by entire lines permits exterior division points and does not possess the local convexity properties of Section~\ref{sec:convex}.

\section{From Subdivision Ratios to Lines in a Cartesian Product}\label{sec:tags}

Write
\[
  E(A) = \#\{(a,b,c,d) \in A^4 : a - b = c - d\}, \qquad
  \beta = E(P)/n^3, \qquad n^{-1} \le \beta \le 1.
\]
Section~\ref{sec:energy} provides a proof of $\beta \le C_k \exp(-c_k\sqrt{\log n})$ together with a comparison to the literature. We first separate the additive-energy bound completely from the geometric step.

\subsection{A more flexible recording scheme}

On an arbitrary collection of $e$ unordered pairs of points in $P$, select one blocking point for each pair. For each resulting triple $\{p,q,b\}$, we may choose any one of the three locations $v \in \{p,q,b\}$ at which to record the ratio:
\begin{itemize}
\item If $v = b$ is the blocker, orient the endpoints so that $t \le 1/2$ (choosing either orientation if $t = 1/2$), and set $y = q$, $x = p$. Then $y = ax + (1-a)v$ with $a = -(1-t)/t < 0$.
\item If $v$ is one of the endpoints, set $x = b$ and let $y$ be the other endpoint. Then the same formula $y = ax + (1-a)v$ holds with $a > 1$.
\end{itemize}
A \emph{record} is a pair $(v,a)$, and its number of uses (multiplicity) is denoted by $d(v,a)$. Each record corresponds to a homothety, so a given input $x$ appears at most once under a given record. Blocker-side records are in bijection with the pairs $(b, \min(t, 1-t))$ defined in Section~\ref{sec:q}. Let $T$ be the number of distinct records used, $m$ the number of distinct blocking points used, $J = 1 + m/n$, $Q = T/n$, and $\delta = e/n^2$.

\begin{theorem}[Bound with optional recording locations]\label{th:mix}
We have
\begin{align}
  \delta^{28} &\ll_k \beta J^{31} Q^{22}, \label{eq:any}\\
  \delta^{14} &\ll_k \beta Q^{11}
    \qquad (\text{when recording only at blockers}). \label{eq:onlyb}
\end{align}
In particular, whenever $e \gg n^2$, even if each triple selects its own recording location, $m + T$ is still at least $n \exp(\Omega_k(\sqrt{\log n}))$, where the implied constant may depend on the positive density $\delta$.
\end{theorem}

The next two subsections prove Theorem~\ref{th:mix}.

\subsection{Simultaneously projecting two-dimensional inputs and outputs}

We treat the two types of records separately. The input set $X$ is $P$ for blocker-side records and the set of used blockers in $B$ for endpoint-side records; the output set is $P$ in both cases. Set $J_0 = 1$ in the first case and $J_0 = J$ in the second. Choose a real linear functional $\pi : \R^2 \to \R$ that is injective on all points involved, preserves all equalities and inequalities among $y - ax$ for every occurring $a$, and preserves the concurrency test below. Represent each parameter $(v,a)$ as the planar line
\[
  Y = a X_1 + (1-a)\pi(v).
\]
Distinct records of the same type yield distinct lines. If a family of lines with distinct slopes is concurrent, then prior to projection there exist vectors $x_0, y_0 \in \R^2$ such that
\[
  y_0 = a x_0 + (1-a)v
\]
holds for the entire family. Indeed, the vector equations of any first two lines uniquely determine $(x_0, y_0)$, which can then be substituted into a third line; it suffices to choose $\pi$ outside the zero hyperplanes of all nonzero residuals. This requires avoiding only finitely many proper hyperplanes.

\medskip\noindent\textbf{Parallel families.}\
For a fixed slope $a$, if $L_1$ records each have multiplicity at least $rn$, then
\begin{align}
  L_1 (rn)^2
  &\le \sum_u \#\{(x,y) \in X \times P : y - ax = u\}^2 \notag\\
  &\le \sqrt{E(P) E(X)}
  \le \beta_0 n^3, \label{eq:par}
\end{align}
where we may take $\beta_0 = \beta$ for blocker-side records and $\beta_0 = \beta^{1/2} J^{3/2}$ for endpoint-side records. The middle inequality follows by applying Cauchy--Schwarz to the two difference functions along $y - y' = a(x - x')$, and does not require $a$ to be rational.

\medskip\noindent\textbf{Concurrent families.}\
If $L_2$ such records are concurrent, then every used input-output pair $(x,y)$ satisfies
\[
  y - y_0 = a(x - x_0).
\]
For each fixed $x \neq x_0$, the point $y$ must lie on a single line through $y_0$, leaving at most $k$ possibilities. If $x = x_0$, then $y = y_0$. For blocker-side records, each pair $(x,y)$ is counted at most once. For endpoint-side records, given distinct $x = b$ and $y \in P$, there are at most $k - 1$ possibilities for the other endpoint. Hence in both cases,
\begin{equation}\label{eq:conc}
  L_2 rn \le k^2 J_0 n.
\end{equation}

\subsection{Level-set counting and integration}

For a fixed record type, write $L(r) = \#\{(v,a) : d(v,a) \ge rn\}$ for $0 < r \le 1$. Pad $\pi(X \cup P)$ to a finite set of real numbers of size $N = n$ or $N = n + m$, respectively. Each corresponding line contains at least $\alpha N$ points of the Cartesian square of this set, where $\alpha = r/J_0$. Whenever $\alpha \ge C N^{-1/2}$, Theorem~2.3 of~\cite{PRRW} (over $\R$) yields at least one of the two estimates
\[
  L_1 \gg \alpha^{12} N^{-2} L(r)^3, \qquad
  L_2 \gg \alpha^6 N^{-1} L(r)^2.
\]
Combining these with \eqref{eq:par} and \eqref{eq:conc} gives, respectively,
\[
  \frac{L(r)}{n} \ll \beta_0^{1/3} J_0^{14/3} r^{-14/3},
  \qquad
  \frac{L(r)}{n} \ll_k n^{-1/2} J_0^4 r^{-7/2}.
\]
The second bound is dominated by the first because $\beta_0 \ge 1/n$, $J_0 \ge 1$, and $r \le 1$. Below the threshold $\alpha < C N^{-1/2}$, we use the trivial estimate $L(r)/n \le 1/r$. In that range $r < C\sqrt{J_0/n}$, so $r^{11/3} \ll n^{-1/3} J_0^{14/3}$, and the first bound still holds.

Set $A = \beta_0^{1/3} J_0^{14/3}$. Letting $e_0$ be the number of pairs handled by records of this type, we obtain
\begin{equation}\label{eq:tail}
  \frac{e_0}{n^2} = \int_0^1 \frac{L(r)}{n}\dd r
  \ll_k \int_0^\infty \min\bigl(Q, A r^{-14/3}\bigr)\dd r
  \ll_k A^{3/14} Q^{11/14}.
\end{equation}
The last step splits the integral at $(A/Q)^{3/14}$, and the bound holds trivially when $Q = 0$. Substituting the two values of $\beta_0$ gives \eqref{eq:onlyb} when recording only at blockers. For mixed records, since $\beta \le 1$ and $J \ge 1$, the sum of the two contributions is at most $C_k \beta^{1/28} J^{31/28} Q^{11/14}$, proving \eqref{eq:any}. Finally, using $J, Q \le 1 + (m+T)/n$ yields the last statement of Theorem~\ref{th:mix}. \hfill\qedsymbol

\subsection{Most segments and conditional entropy}

In this subsection we restrict to blocker-side recording. Assign to each $b \in B$ an arbitrary list of $q_b'$ allowed ratios, normalized under swapping the two endpoints. Then the total number of pairs of points in $P$ that can be blocked using these lists is at most
\begin{equation}\label{eq:list}
  C_k n^2 \beta^{1/14}
  \left(\frac{\sum_b q_b'}{n}\right)^{11/14}.
\end{equation}
Indeed, selecting one valid blocker from the lists for each blockable pair allows us to apply Theorem~\ref{th:mix}. This holds even if the lists are chosen after observing all blocking incidences. In particular, if $|B| \le Cn$ and $q = \exp(o(\sqrt{\log n}))$, then selecting any $q$ ratios at each blocker can together block at most $o(n^2)$ pairs.

When every pair in $P$ has a chosen blocker, draw an unordered pair uniformly at random, let $Z$ denote its chosen blocker, and let $U$ denote its unordered subdivision ratio. Set $D = d(Z, a(U))$. By the bound on $L(r)$ established above,
\[
  \Pr(D \ge rn)
  = \frac{n\bigl(r L(r) + \int_r^1 L(s)\dd s\bigr)}{\binom{n}{2}}
  \ll_k \beta^{1/3} r^{-11/3}.
\]
Setting $r = \beta^{1/11} e^u$ and integrating over $u \ge 0$ gives $\E\lp(D/(n\beta^{1/11})) = O_k(1)$. Hence, measuring Shannon entropy with the natural logarithm,
\begin{equation}\label{eq:tagent}
  \HH(U \mid Z) = \log\binom{n}{2} - \E\log D - \HH(Z)
  \ge \log\frac{n}{|B|} + \frac{1}{11}\log(1/\beta) - O_k(1).
\end{equation}
When $|B| = O(n)$, the conditional entropy is at least of order $\sqrt{\log n}$. This rules out the explanation that the total number of ratios is driven up solely by a tiny number of exceptional pairs.

\medskip\noindent\textbf{Beyond controlling the number of distinct records.}\
Suppose only $e = \delta n^2 > 0$ pairs are chosen, and sample one uniformly at random. Let $p_\tau = d(\tau)/e$ be the probability of drawing record $\tau = (b,a)$. For every $1 < s < 14/3$, we also have
\begin{equation}\label{eq:renyi}
  \left(\sum_\tau p_\tau^s\right)^{-1/(s-1)}
  \gg_{k,s} n\,\delta^{14/11} \beta^{-1/11}.
\end{equation}
Indeed, the multiplicity $D$ of the record drawn from the selected pairs satisfies
\[
  \Pr(D \ge rn) \ll_k
  \min\bigl\{1, (\beta^{1/11} \delta^{-3/11} / r)^{11/3}\bigr\}.
\]
Integrating the tail of $(D/n)^{s-1}$ and using $\sum_\tau p_\tau^s = \E[(D/e)^{s-1}]$ gives \eqref{eq:renyi}. Taking $s = 2$, the probability that two independent draws produce the same blocker and the same ratio is $O_k(\beta^{1/11}/(n\delta^{14/11}))$.

When all pairs are assigned, let $d_b$ be the total number of pairs assigned to $b$, and let $C_b = \sum_a (d(b,a)/d_b)^2$ be the probability that two independently drawn chords assigned to $b$ share the same ratio. Then for any fixed $\xi > 0$,
\[
  \sum_{b:\, d_b \ge \xi n} C_b
  \le (\xi n)^{-2} \sum_\tau d(\tau)^2
  \ll_{k,\xi} n \beta^{1/11}.
\]
Consequently, for any $0 < \alpha < 1/11$, among the blockers carrying at least $\xi n$ chords, at most $O_{k,\xi}(n \beta^{1/11 - \alpha}) = o(n)$ satisfy $C_b > \beta^\alpha$. At each of the remaining blockers, any $q$ ratios together account for at most a fraction $\sqrt{q\beta^\alpha}$ of the pairs assigned to it, by Cauchy--Schwarz.

\section{An Additive Energy Bound Without the PFR Conjecture}\label{sec:energy}

\begin{proposition}\label{th:energy}
Let $P$ be a set of $n \ge 2$ points in an arbitrary real vector space such that every line contains at most $k \ge 2$ points of $P$, and write $h = \log(2/\beta)$. There is an absolute constant such that
\begin{equation}\label{eq:energy}
  \log n \ll h(h + \log k).
\end{equation}
\end{proposition}

For fixed $k$, the same order of magnitude for the additive energy can also be obtained from~\cite[Theorem~1.1 and Corollary~1.6]{Song}. Here we give a self-contained proof via the phase method: when selecting frequencies we work in the dual group, and at the end we compare only two phase vectors. The argument uses the low-dimensional subset theorem of Gowers, Green, Manners, and Tao~\cite[Theorem~1.3]{GGMT}; for the entropy-minimization approach, see Raghavan~\cite[Sections~3--4]{Raghavan}.

\subsection{A finite model and projection onto a line}

Choose a free abelian basis for the additive subgroup generated by $P$, and reduce modulo a sufficiently large prime $p$ to obtain $G = \mathbb{F}_p^D$, writing $g = |G|$. We may ensure that all equalities among points and two-term sums are preserved, and that every triple of points that was non-collinear remains non-collinear. Indeed, for any two $\R$-linearly independent difference vectors, their matrix of integer coordinates has a nonzero $2 \times 2$ minor, so it suffices to avoid the prime divisors of finitely many nonzero integers. Below we continue to write $P$ for its image in $G$.

For unit-circle characters $\gamma \in \widehat{G}$, write
\[
  F(\gamma) = \sum_{x \in P} \gamma(x), \qquad
  \mu(\gamma) = \frac{|F(\gamma)|^2}{gn}, \qquad
  S_* = \bigl\{\gamma \in \widehat{G} : |F(\gamma)| \ge n\sqrt{\beta/2}\bigr\}.
\]
By orthogonality, $\mu$ is a probability distribution on $\widehat{G}$ and $\sum_{\gamma \in \widehat{G}} |F(\gamma)|^4 = g\beta n^3$. The complement of $S_*$ contributes at most half of this fourth moment, whence
\[
  \beta g / (2n) \le |S_*| \le 2g / (\beta n).
\]
The key property is that for every $v \neq 0$ in $G$, every atom of the pushforward of $\mu$ under $\gamma \mapsto \gamma(v)$ has mass at most $k/p$. To prove this, let $\zeta$ be any $p$-th root of unity. Fourier expansion yields
\begin{align}
  \mu\{\gamma \in \widehat{G} : \gamma(v) = \zeta\}
  &\le \frac{1}{pn} \sum_{j=0}^{p-1} \#\{(x,y) \in P^2 : x - y = jv\}
  \le \frac{k}{p}. \label{eq:fibre}
\end{align}
The final inequality counts, for each $y \in P$, the points of $P$ on the line $y + \mathbb{F}_p v$.

\subsection{Selecting a small-doubling subset of strong frequencies}

We can choose a subset $S \subset S_*$, with $N = |S|$, such that
\begin{equation}\label{eq:sstar}
  N \ge e^{-O(h)} g/n, \qquad |S - S| \le e^{O(h)} N.
\end{equation}
The proof is as follows. Multiply each $\gamma \in S_*$ by a unit complex phase so that its sum over $P$ is a nonnegative real number. Applying Cauchy--Schwarz over $P$ to the sum of these functions and expanding gives
\[
  \sum_{\gamma, \eta \in S_*} |F(\gamma - \eta)|
  \ge (\beta/2) n |S_*|^2.
\]
Hence at least a $(\beta/4)$-fraction of all differences lie in $D = \{\xi \in \widehat{G} : |F(\xi)| \ge \beta n / 4\}$, where $|D| \le 16g / (\beta^2 n)$.

Set $m = |S_*|$, and form the bipartite graph between two copies of $S_*$ by joining two vertices whenever their difference lies in $D$; its edge density is $\alpha \ge \beta/4$. Call a pair of left vertices \emph{bad} if they have fewer than $\tau m$ common neighbors, where $\tau = \alpha^2/64$. The total number of bad pairs inside all right-vertex neighborhoods is at most $\tau m^3$. Meanwhile, the sum of squared degrees over right vertices of degree at least $\alpha m / 2$ is at least $\alpha^2 m^3 / 4$, so there is such a right neighborhood $U$ containing at most $|U|^2 / 16$ ordered bad pairs. Delete from $U$ all vertices having more than $|U|/4$ bad partners in $U$, and let $S$ be the remaining set. For each difference $a - b \in S - S$, fix a representing pair $(a,b) \in S^2$. There are at least $|U|/2$ elements $z \in U$ such that both $(a,z)$ and $(z,b)$ are good. Choosing common neighbors $u$ of $(a,z)$ and $w$ of $(z,b)$ gives
\[
  (a - u, z - u, z - w, b - w) \in D^4.
\]
The alternating sum of these four entries determines the difference $a - b$ and hence the fixed endpoints $(a,b)$, from which $u, z, w$ are uniquely recovered. Therefore $|S - S|(|U|/2)(\tau m)^2 \le |D|^4$. Combining this with $|S| \ge 3|U|/4$ gives \eqref{eq:sstar}.

\subsection{A one-sided low-rank phase representation}

We now show that there exist $T \subset S$, $\gamma_0 \in T$, and $\Omega \subset G$ satisfying
\begin{gather}
  |T| \ge N e^{-O(h)}, \qquad |\Omega| \ge (g/N) e^{-O(h^2)}, \label{eq:freqsize}\\
  (\gamma - \gamma_0)(x) = e^{2\pi i z_\gamma(x)}, \quad
  |z_\gamma(x)| \le \frac{1}{100}, \quad
  \rk_{\R}\bigl(z_\gamma(x)\bigr)_{\gamma \in T,\, x \in \Omega} \ll h. \label{eq:freqrank}
\end{gather}
Here additive notation for characters denotes multiplication. Let $\HH$ denote Shannon entropy (with the natural logarithm), and set $d(X,Y) = \HH(X - Y) - (\HH(X) + \HH(Y))/2$ for independent random variables $X,Y$. The triangle inequality for $d$ follows from $\HH(X - Z) + \HH(Y) \le \HH(X - Y) + \HH(Z - Y)$, which is proved by jointly observing $(X - Y, Z - Y)$: these determine $X - Z$, and conditioning further on $X$ and $Z$ leaves conditional entropy $\HH(Y)$.

Among pairs of probability distributions supported on $S$, choose a pair $(X,Y)$ minimizing the continuous functional
\[
  d(X,Y) + \eta\bigl(2\log N - \HH(X) - \HH(Y)\bigr), \qquad \eta = \frac{1}{128}.
\]
Comparing with the uniform distribution on $S$ shows that $d(X,Y) = O(h)$ and $\HH(X), \HH(Y) \ge \log N - O(h)$. Let $P_j X$ denote the alternating sum of $j$ independent copies of $X$ beginning with a plus sign, and set
\[
  D_j = d(P_j X, P_j Y), \qquad
  g_j = \HH(P_j X) + \HH(P_j Y) - \HH(X) - \HH(Y).
\]
For $j \ge 2$, write $U = P_j X$ and $V = P_j Y$, and let $X^U, Y^V$ denote the last summand (prior to attaching its sign) conditioned on $U$ and $V$, respectively. Observing both the difference of the first $(j-1)$-term alternating sums and the difference of the last summands recovers $U - V$; conditioning further on $U$ and $V$ in the residual entropy yields
\[
  \HH(P_{j-1}X - P_{j-1}Y) + \HH(X - Y)
  \ge \HH(U - V) + \E\HH(X^U - Y^V).
\]
For each single sequence we have $\HH(P_{j-1}X) + \HH(X) = \HH(U) + \E\HH(X^U)$, and likewise for $Y$. Subtracting half the sum of these two identities and applying the minimality of $(X,Y)$ gives
\[
  D_j - D_{j-1} \le D_1 - \E d(X^U, Y^V)
  \le \eta(g_j - g_{j-1}).
\]
When $j$ is a power of $2$, $P_{2j}X$ is the difference of two independent copies of $P_j X$, so the triangle inequality yields $g_{2j} - g_j \le 4 D_j$. Consequently, for powers of $2$,
\[
  D_j \le D_1 + \eta g_j \le D_1 (1 + 4\eta)^{\log_2 j}
  \ll h j^{1/16}.
\]
Choose a power of $2$, $l \in [C_0(2+h)^3, 2C_0(2+h)^3)$, with $C_0$ sufficiently large, and set $W = P_{2l}X$ and $Z = P_{2l^2}X + U_S$, where $U_S$ is uniform on $S$ and independent of everything else. Then
\begin{align}
  \HH(W + X) - \HH(W) &\le 2 D_l / l \le \frac{1}{32}, \label{eq:marginal}\\
  \HH(Z) &\le \log N + O\bigl(h (2l^2)^{1/16}\bigr)
          \le \log N + O_{C_0}(h^2). \label{eq:Z}
\end{align}
For \eqref{eq:marginal}, starting from $P_l X$ and adding $l$ further signed copies incurs total entropy cost at most $2 D_l$; each individual increment is at least the increment from adding $X$ to the final symmetric sum $W$, because adding independent noise does not increase mutual information. For \eqref{eq:Z}, by the same monotonicity, adding $U_S$ costs at most $\HH(U_S - X) - \HH(X) \ll h$, since the alternating sum $P_{2l^2}X$ contains a $-X$ term.

Set $\epsilon = 10^{-3}$ and $\Omega = \{x \in G : |\E W(x)| \ge 1 - \epsilon^2/2\}$. The left-hand side of \eqref{eq:marginal} is the average over $\gamma \sim X$ of the relative entropy from $W + \gamma$ to $W + X$. By Markov's and Pinsker's inequalities, there exists a subset $S_0 \subset S$ of $X$-mass at least $3/4$ such that every translate $W + \gamma$ ($\gamma \in S_0$) lies within total variation distance at most $1/4$ of $W + X$. Decomposing $\HH(X)$ according to whether $X \in S_0$ gives $|S_0| \ge N e^{-O(h)}$. Any two such translates share a common mass of at least $1/2$. For each $x \in \Omega$, choose a unit complex number $z$ such that $\E|W(x) - z|^2 \le \epsilon^2$. Restricting the two translates to their common mass and comparing $\gamma(x)z$ with $\gamma'(x)z$ yields
\[
  |\gamma(x) - \gamma'(x)|^2 / 2 \le 4\epsilon^2
  \qquad (\gamma, \gamma' \in S_0).
\]
Thus the principal phase of $(\gamma - \gamma')(x)$ has absolute value at most $1/100$. Moreover, by Parseval's identity and Jensen's inequality,
\[
  g^{-1} \sum_{x \in G} |\E W(x)|^{2l} |\E U_S(x)|^2 \ge e^{-\HH(Z)}.
\]
The contribution from $x \notin \Omega$ is at most $e^{-\epsilon^2 l}/N$. By the first bound in \eqref{eq:Z}, choosing $C_0$ sufficiently large makes this at most half of the right-hand side, so $\Omega$ satisfies \eqref{eq:freqsize}.

Fix an arbitrary basepoint in $S_0$, take the vector of principal phases on $\Omega$ for each difference from the basepoint, and let $D_0$ denote the resulting image set. Equalities of two-term sums in $S_0$ lift to equalities of vector sums in $D_0$, because the coordinatewise difference of two sums is an integer of absolute value strictly less than $1$. By \eqref{eq:sstar}, $|S_0 + S_0| \le e^{O(h)} |S_0|$. Here we use the inequality $|V + V| \le |V - V|^2 / |V|$: choose a nonempty $U \subset -V$ minimizing $\kappa = |U + V|/|U|$. When adding translates $U + c$ one by one, if the preimage of the overlap is $U' \subset U$, then adjoining $U + c + V$ introduces at most $|U + V| - |U' + V| \le \kappa(|U| - |U'|)$ new elements; hence $|U + 2V| \le \kappa |U + V|$, which yields the claimed inequality.

Let $F$ be a fibre of maximum size for the map from $S_0$ to $D_0$. Then $|D_0| |F| \le |S_0 + S_0|$, since choosing one representative from each image and adding $F$ produces pairwise disjoint sets. Let $D_1 \subset D_0$ consist of those images whose fibre has size at least $|S_0| / (2|D_0|)$. Then
\[
  |D_1| \ge |S_0| / (2|F|) \ge e^{-O(h)} |D_0|,
  \qquad |D_1 + D_1| \frac{|S_0|}{2|D_0|} \le |S_0 + S_0|.
\]
The second inequality follows by fixing one representation for each sum in $D_1 + D_1$ and adding all preimages of the first summand to a single preimage of the second summand. Since all phases are rational, after clearing denominators we may apply~\cite[Theorem~1.3]{GGMT} to $D_1$, retaining an $e^{-O(h)}$-fraction whose affine dimension is reduced to $O(h)$. Let $T \subset S_0$ be the full preimage of this subset, and re-choose the basepoint $\gamma_0 \in T$. All phase vectors are merely shifted by a single vector without wrap-around, establishing \eqref{eq:freqrank}.

\subsection{Phase separation and conclusion of the proof}

We have $\mu(T) \ge e^{-O(h)}$. If $x \neq x'$ belong to $\Omega$ and the corresponding columns of $(z_\gamma(x))$ have maximum coordinate difference at most $u$, then for $v = x - x'$, the values $\gamma(v)$ for $\gamma \in T$ all lie inside an arc centered at $\gamma_0(v)$ of normalized circumference length $2u$. By \eqref{eq:fibre},
\[
  \mu(T) \le k(2u + 1/p).
\]
Since $p$ may be taken arbitrarily large at the start and all implied constants are independent of $p$, we may ensure that $k/p \le \mu(T)/2$. Hence any two distinct columns are separated in the $\ell^\infty$ norm by at least $e^{-O(h)}/k$. Packing disjoint $\ell^\infty$-balls around the columns inside the column space and comparing volumes gives
\[
  n e^{-O(h^2)} \le |\Omega| \le \bigl(1 + k e^{O(h)}\bigr)^{O(h)},
\]
where the left-hand side uses $N \le |S_*| \le 2g/(\beta n)$ together with \eqref{eq:freqsize}. Taking logarithms establishes Proposition~\ref{th:energy}. \hfill\qedsymbol

\medskip\noindent\textbf{Upper bound in Theorem~\ref{th:tags}.}\
Partition $[m]^d$ into layers according to squared Euclidean radius; the largest layer contains at least $m^{d-2}/d$ points. Set $d = \lceil\sqrt{\log n}\rceil + 3$ and $m = \lceil(dn)^{1/(d-2)}\rceil$. Select any $n$ points from this layer and apply a generic linear projection to the plane, avoiding the finitely many zero loci of determinants that would force three points to be collinear. Since a sphere meets any line in at most two points, each such determinant condition is nontrivial. Blocking with all midpoints uses at most $(2m)^d \le n\exp(O(\sqrt{\log n}))$ blockers, each using only a single ratio. This is the classical spherical-layer construction of Pach~\cite[Theorem~2]{Pach}. Combining it with \eqref{eq:onlyb} and Proposition~\ref{th:energy} completes the proof of Theorem~\ref{th:tags}.

\subsection{Slowly growing collinearity bounds}

Let $\mathcal{M}_k(n)$ denote the minimum value of $M$ needed to block all pairs of $P$, minimized over all admissible endpoint configurations $P$, blocking sets $B$, and choices of blockers. Write $L = \log n$. The preceding proof also yields, uniformly for all sufficiently large $n$,
\begin{equation}\label{eq:joint}
  \log \frac{\mathcal{M}_k(n)}{n}
  \asymp \min\left\{\sqrt{L}, \frac{L}{\log k}\right\}
  \qquad \left(2 \le k \le \exp\left(\frac{L}{\log L}\right)\right).
\end{equation}
The lower bound follows from \eqref{eq:energy} and \eqref{eq:onlyb}. For blocker-side records, the concurrent-family bound may be sharpened to $L_2 rn \le kn$; thus whenever $k \le n^{1/3}$, we have $k^{1/2} n^{-1/2} \le n^{-1/3} \le \beta^{1/3}$, so the parallel term still dominates the concurrent term and the implied constant in \eqref{eq:onlyb} is independent of $k$. The range in \eqref{eq:joint} satisfies $k \le n^{1/3}$ for sufficiently large $n$, and the right-hand side is at least $\log L$, which absorbs the additive constant.

For the upper bound, besides the spherical layer, we may use the multidimensional grid at the end of Section~\ref{sec:partition}. Set $d = \lceil L / \log k \rceil$ and $m = \lceil n^{1/d} \rceil \le k$, keeping $n$ endpoints. Since $m^d \le 2^d n$, we obtain
\[
  \mathcal{M}_k(n) \le 4^d n (1 + \log_2 k), \qquad
  b_{[k]}(n) \le 4^d n.
\]
Upon taking logarithms in the first inequality, the extra cost $O(\log L)$ is absorbed by $O(L/\log k)$ across the stated range. Taking the minimum of the two upper bounds gives \eqref{eq:joint}. If one cares only about the number of blocking points, the second upper bound remains valid for all $k$, including the regime $k = n^{\Theta(1)}$.

More generally, whenever $\log k = o(L)$, \eqref{eq:energy} forces $h \to \infty$. Thus even when $k$ exceeds the range of \eqref{eq:joint}, we still have $\mathcal{M}_k(n)/n \to \infty$, although we do not determine its exact order there.

\section{Estimates in Convex Regions Without Ratio Restrictions}\label{sec:convex}

Now set $V = P \cup B$. Two endpoints $p,q \in P$ are said to be \emph{mutually visible} if $(p,q) \cap V = \varnothing$. For any convex region $U \subset \R^2$, visibility between endpoints in $U$ is determined solely by $U \cap V$. The region $U$ may be open, or, for example, the intersection of an open half-plane with a closed strip.

\begin{proposition}[Local convex position]\label{th:localcost}
Let $S \subset P \cap U$ be in strictly convex position, with $m = |S| \ge 3$, and let $t \ge 1$ be an integer.
\begin{enumerate}
\item If every pair of points in $S$ is blocked by $B$, then
\begin{equation}\label{eq:exact}
  |B \cap U| \ge W_m
  := m H_{\lfloor(m-1)/2\rfloor} + \ind_{\{2 \mid m\}},
  \qquad H_a = \sum_{i=1}^a \frac{1}{i}.
\end{equation}
\item If $S$ contains no $t+1$ pairwise mutually visible points, then
\begin{equation}\label{eq:tur}
  |(V \cap U) \setminus S|
  \ge m \sum_{s=t+1}^{\lfloor m/2 \rfloor} \frac{s/t - 1}{s^2 - 1}
  \ge \frac{m}{t}\left(\log\frac{m}{2(t+1)} - 1\right).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Label the points of $S$ in cyclic order around their convex hull, and let $j$ be the shorter cyclic step distance between two endpoints. Assign weight $1/j$ to each chord of step $j$. If a point blocks several chords, let $j_0$ be the minimum step among the chords it blocks. Every other blocked chord must cross this shortest chord, and no two of these chords share an endpoint; hence each remaining chord uses a distinct vertex in the shorter open arc (which contains $j_0 - 1$ vertices), so there are at most $j_0$ chords in total, and their total weight is at most $1$. This is the classical convex-position weighting of Dumitrescu, Pach, and T\'oth~\cite{DPT}; see also~\cite[p.~36]{PW}. There are $m$ chords of step $j$ for each $j < m/2$, while for even $m$ the $m/2$ diametral chords of step $m/2$ have total weight $1$, yielding \eqref{eq:exact}.

Now let $a_j$ denote the number of non-mutually-visible pairs in $S$ at step $j$. For each $s \le \lfloor m/2 \rfloor$, consider all $m$ contiguous cyclic blocks of $s$ vertices. By Tur\'an's theorem, each block contains at most $(1 - 1/t)s^2/2$ mutually visible pairs, whence
\[
  \sum_{j < s} (s - j) a_j \ge \frac{m}{2}\bigl(s^2/t - s\bigr),
\]
since each short chord of step $j$ lies in exactly $s - j$ such blocks. Multiply by $2/[s(s^2-1)]$ and sum over $s$ starting at $s = t+1$. Because
\[
  \sum_{s=j+1}^\infty \frac{2(s - j)}{s(s^2 - 1)} = \frac{1}{j}
\]
(telescoping the second difference of $1/j$), the resulting sum is a lower bound for $\sum_j a_j / j$. Every obstacle point in $(V \cap U) \setminus S$ still contributes at most $1$. Finally, applying $\sum_{s > t} 1/s^2 \le 1/t$ together with the integral lower bound for harmonic sums yields \eqref{eq:tur}; when the sum is empty, the right-hand side is nonpositive.
\end{proof}

\medskip\noindent\textbf{Two applications.}\
If $|S| \ge \alpha n$, then \eqref{eq:exact} gives $|B| \ge \alpha n \log n - O_\alpha(n)$. In particular, this holds whenever a fixed positive proportion of the endpoints lie on a real irreducible non-linear algebraic curve of fixed degree. Choosing a generic horizontal axis and splitting at singular points, vertical tangencies, inflection points, and branches at infinity, implicit differentiation and B\'ezout's theorem yield a bounded number of strictly convex or strictly concave graphs together with a bounded number of exceptional points; if the second derivative vanished identically along an entire arc, the curve would contain a linear component. Hence there exists a convex-position subset of positive proportion.

On the other hand, for any configuration containing no $t+1$ pairwise mutually visible endpoints, if $|(P \cup B) \cap U| \le CR$, then
\begin{equation}\label{eq:sparse}
  |S| \ll_{t,C} R / \log(2R).
\end{equation}
This is immediate when $|S| \le \sqrt{R}$, and otherwise follows from \eqref{eq:tur} using $\log|S| \ge \frac{1}{2}\log R$. It holds simultaneously for every convex region $U$, without requiring $U$ to contain a fixed proportion of all endpoints. The goal of Part~\ref{part:local} is to locate a convex region violating \eqref{eq:sparse}.

\subsection{Why ratio counts cannot be treated as point counts}

Fix the center $b = 0$ and choose pairwise distinct numbers $s_i > 1$. On distinct lines through the origin, successively select pairs $p_i, -s_i p_i$: at each step choose a new direction avoiding all previously selected endpoints, and then choose a scale avoiding the finitely many lines spanned by previous pairs of endpoints. This ensures that the $2m$ endpoints have no three collinear points, while the origin simultaneously blocks $m$ chords using $m$ distinct unordered ratios $1/(1+s_i)$. This construction accounts only for the designated diagonals; all remaining pairs must still be blocked separately.

\medskip\noindent\textbf{A necessary condition for a linear budget.}\
If there exists a sequence of counterexamples with $|B| \le Cn$, then for every fixed $\delta > 0$, even after keeping only $\delta n^2$ selected pairs, the number of blocking points and ratio records must still reach $n\exp(c_k \sqrt{\log n})$, with the implied constant allowed to depend on $\delta$. Each blocking point can block at most $(k-1)n/2$ distinct pairs of endpoints, since for a fixed endpoint there are at most $k-1$ possibilities for the other endpoint. Hence any set of blockers carrying $\delta n^2$ pairs must contain at least $2\delta n / (k-1)$ blocking points.

Specifically, set $q = \lfloor \exp(c_k'\sqrt{\log n}) \rfloor$ with $c_k' > 0$ sufficiently small. By \eqref{eq:list}, all points with $q_b \le q$ together carry only $o(n^2)$ pairs. Removing also those points carrying fewer than $n/(8C)$ pairs loses at most $n^2/8$ pairs. For large $n$, at least $n^2/4$ pairs remain, so at least $n/(2(k-1))$ blocking points simultaneously carry $\Omega_C(n)$ pairs and use more than $q$ distinct ratios. Any projective change of coordinates whose denominator is finite and of constant sign on $\operatorname{conv}(P)$ preserves interior division relations, so the same conclusion holds when the ratios are recomputed in every such affine chart.

\medskip\noindent\textbf{A converse bound on the proportion of mutually visible pairs.}\
Let $S \subset P \cap U$ remain in strictly convex position, set $v = |(V \cap U) \setminus S|$, and assume $m \ge 4$. For $1 \le a \le \lfloor(m-1)/2\rfloor$, assign weights only to chords of step at least $a$. Each mutually visible chord has weight at most $1/a$, so the number $N_{\mathrm{vis}}$ of mutually visible pairs in $S$ satisfies
\[
  N_{\mathrm{vis}}
  \ge a\left(m \sum_{j=a}^{\lfloor(m-1)/2\rfloor} \frac{1}{j} - v\right)
  \ge am\left(\log\frac{m}{2a} - \frac{v}{m}\right).
\]
In particular, whenever $m \ge 4\exp(1 + v/m)$, taking $a = \lfloor(m/2)\exp(-1 - v/m)\rfloor$ yields
\[
  N_{\mathrm{vis}} \ge \frac{1}{4} m^2 e^{-1 - v/m}.
\]
Thus even when $v/m$ is a rather large constant, mutually visible pairs still constitute a positive proportion of all pairs. If one wishes only to count chords not blocked by $B$, one may replace $v$ by $|B \cap U|$ and ignore other endpoints.

\medskip\noindent\textbf{A local corollary for larger mutually visible cliques.}\
Let $t$ be the size of a largest mutually visible clique in $S$. When $t \ge \sqrt{m}$ we already have a large clique; when $t < \sqrt{m}$, \eqref{eq:tur} yields
\[
  t v \ge m\left(\frac{1}{2}\log m - \log 4 - 1\right).
\]
For example, when $v = O(m)$, both cases give $t = \Omega(\log m)$. The assumption that $S$ is in convex position cannot be omitted in this proof.

\section{A Quadratic Lower Bound for Ratio Records in Convex Position}\label{sec:chain}

This section requires neither incidence theorems nor the additive-energy method. Suppose the $n \ge 3$ endpoints of $P$ are in strictly convex position, select an arbitrary collection of $e$ pairs of points in $P$, assign an interior blocking point to each selected pair, and record ratios only at blockers. Let $M_0$ be the number of records with ratio $1/2$, $M_1$ the number of records with other ratios, and $M = M_0 + M_1$. Let $a_i$ denote the degree of the $i$-th endpoint in the graph of selected pairs.

\begin{theorem}\label{th:chain}
When all pairs of $P$ are blocked,
\begin{equation}\label{eq:chainall}
  M_0 + 2 M_1 \ge \bigl\lfloor (n-1)^2 / 4 \bigr\rfloor,
  \qquad M \ge n(n-2)/8.
\end{equation}
For any collection of $e$ selected pairs,
\begin{equation}\label{eq:chainany}
  M_0 + 2 M_1
  \ge \frac{\sum_i a_i^2}{8n} + \frac{e}{2n}
  \ge \frac{e^2}{2n^2} + \frac{e}{2n}.
\end{equation}
In particular, any fixed positive density of pairs requires $\Omega(n^2)$ records. If each blocking point uses at most $q$ ratios, then the quadratic lower bound of~\cite[Conjecture~12, p.~36]{PW} holds for every fixed $q$, with $|B| \ge n(n-2)/(8q)$ when all pairs are blocked.
\end{theorem}

\begin{proof}
We begin with an observation valid for any direction. Choose a horizontal axis; splitting the convex hull at its leftmost and rightmost vertices decomposes it into an upper chain and a lower chain. A generic choice of direction guarantees that all abscissae are distinct. Each of the two extreme vertices may be assigned arbitrarily to either chain, yielding two disjoint vertex sets that are contiguous along the convex hull. Call a chord \emph{internal} if both of its endpoints lie in the same set. If one chain is empty, the statement still holds.

\medskip\noindent\textbf{A single record produces at most two internal chords.}\
An internal chord of the upper chain and an internal chord of the lower chain cannot intersect in their relative interiors, because the two pairs of endpoints do not interleave in cyclic order. Hence any blocking point contributes to at most one of the two chains. Take that chain and, if necessary, negate its vertical coordinates so that it forms a strictly convex sequence of points. Joining consecutive vertices produces a piecewise linear function $f$ whose segment slopes are strictly increasing. For a fixed record $(b, t)$ with $0 < t \le 1/2$, orient each chord as $b = (1-t)p + tq$. If $p$ has abscissa $x$, then
\begin{equation}\label{eq:chainf}
  (1-t) f(x) + t f\!\left(\frac{b_x - (1-t)x}{t}\right) = b_y.
\end{equation}
The left-hand side is convex on their common domain, and its first term bends strictly at every interior vertex. If there were three distinct vertex abscissae $x_1 < x_2 < x_3$ solving \eqref{eq:chainf}, then the left-hand side would be constant on $[x_1, x_3]$, contradicting the strict bend at $x_2$. Each $x$ determines at most one oriented chord, so there are at most two internal chords. When $t = 1/2$, both endpoints of the same unordered chord yield solutions, so there is at most one internal chord.

If the two chains receive $l$ and $n-l$ vertices, then among all pairs of $P$ there are $\binom{l}{2} + \binom{n-l}{2} \ge \lfloor(n-1)^2/4\rfloor$ internal chords. This already proves \eqref{eq:chainall}, without choosing any special direction.

\medskip\noindent\textbf{Summing over directions for sparse selections.}\
For each vertex $p_i$, select an outward normal $v_i$ supporting the convex hull exclusively at $p_i$, chosen in the interior of the normal cone at $p_i$. Avoiding finitely many directions ensures that all $2n$ directions $v_i$ and $-v_i$ are pairwise distinct. Label these $2n$ directions in cyclic order around the circle. Any open semicircle whose endpoints avoid all $2n$ directions contains exactly $n$ consecutive labels, because it contains exactly one vector from each antipodal pair $\{v_i, -v_i\}$. Assign the vertices with $v_i$ in this semicircle to the first group, and the remaining vertices to the second group. Taking the axis of symmetry of the semicircle as the positive vertical direction, the vertices whose normal has positive vertical component form the upper chain, those with negative vertical component form the lower chain, and the extreme vertices are already assigned to their respective sides. A slight perturbation of the direction ensures distinct abscissae without changing the partition.

Rotating the semicircle and recording the partitions between the $2n$ consecutive events, complementary semicircles yield the same unordered partition; identifying complements gives $n$ partitions (allowing repeated unordered partitions). Let $d_{ij}$ denote the shorter cyclic step distance from $v_i$ to $-v_j$ among the $2n$ labels. The pair $\{i,j\}$ appears as an internal chord in exactly $d_{ij}$ of these partitions. Indeed, if the shorter cyclic distance between $v_i$ and $v_j$ is $s$, then there are $n - s$ contiguous blocks of $n$ labels containing both $v_i$ and $v_j$, and $n - s = d_{ij}$. Therefore
\[
  \sum_{\{i,j\}\text{ selected}} d_{ij} \le n (M_0 + 2 M_1).
\]
For a fixed $i$, the distances $d_{ij}$ are positive integers, and each integer value occurs at most twice. Hence the sum of $d_{ij}$ over the $a_i$ selected neighbors of $i$ is at least $\sum_{s=1}^{a_i} \lceil s/2 \rceil \ge a_i^2 / 4 + a_i / 2$. Summing over $i$, dividing by $2$, and using $\sum_i a_i = 2e$ yields \eqref{eq:chainany}.
\end{proof}

\medskip\noindent\textbf{Can a few high-multiplicity records cover most chords?}\
Let $E_{\ge r}$ be the number of selected chords carried by records of multiplicity at least $r$. Restricting to these chords, \eqref{eq:chainany} gives
\[
  E_{\ge r}^2 / (4n^2) \le M_{\ge r} \le E_{\ge r} / r,
  \qquad E_{\ge r} \le 4n^2 / r.
\]
Draw a selected chord uniformly at random and let $D$ denote the multiplicity of its record. Then $\Pr(D \ge r) \le \min(1, 4n^2/(er))$, whence $\E\log D \le \log(4n^2/e) + 1$. Using the variables of Section~\ref{sec:tags}, when $e = \delta n^2$,
\[
  \HH(U \mid Z) \ge \log(n^2/|B|) + 2\log\delta - \log 4 - 1.
\]
This holds for every assignment of blockers. If $|B| = o(n^2)$ and we restrict to $q$ fixed ratios at each point, they can cover at most $2n\sqrt{q|B|} = o(n^2)$ pairs, where $q$ is the number of allowed ratios per blocker. This estimate does not impose any upper bound on $q$ absent from the original problem.

\medskip\noindent\textbf{A positive-density example.}\
Following the construction of~\cite[p.~34]{PW}, take $n = 2m$ endpoints on the parabola $y = x^2$ with abscissae $\pm 2^i$, $1 \le i \le m$. Every chord joining a negative-side point $-2^i$ to a positive-side point $2^j$ lies on the line
\[
  y = (2^j - 2^i) x + 2^{i+j}.
\]
Thus the $2m - 1$ points $(0, 2^s)$, $2 \le s \le 2m$, on the line $x = 0$ block all $m^2$ such pairs. Each chord has unordered ratio $1/(1 + 2^{|i-j|})$, while the ordinate of the blocker determines $i + j$. Hence there are exactly $m(m+1)/2$ distinct records, of which $m$ are midpoint records.

This concretely illustrates the difference between the two counts in this section: even when a positive density of pairs is blocked by linearly many points, the number of ratio records can still be quadratic. All endpoints lie in strictly convex position, whereas segments joining same-side endpoints do not cross $x = 0$, so this construction does not block all pairs. Part~\ref{part:convex} instead uses an arithmetic progression of abscissae to block all chords with $o(n^2)$ points.

\section{Can Blockers in Minimal Configurations Concentrate on Long Lines?}\label{sec:partition}

\begin{proposition}\label{th:sub}
For fixed $k$, the function $f(n) = b_{[k]}(n)$ is superadditive, that is, $f(a+b) \ge f(a) + f(b)$. Consequently,
\[
  \lim_{n\to\infty} \frac{f(n)}{n}
  = \sup_{a \ge 1} \frac{f(a)}{a} =: \lambda \in [1, \infty].
\]
If $\lambda < \infty$, take any blocking sequence with $|B| = \lambda n + o(n)$. Let $\{U_i\}_{i=1}^s$ be pairwise disjoint convex regions with $s = o(n)$ such that only $o(n)$ endpoints lie outside their union. Then uniformly,
\[
  \left|B \setminus \bigcup_i U_i\right|
  + \sum_i \bigl|\,|B \cap U_i| - \lambda |P \cap U_i|\,\bigr| = o(n).
\]
Here uniformity means that the bound holds for any sequence of region collections satisfying the hypotheses above, even when the regions depend on the configuration.
\end{proposition}

\begin{proof}
Order the $a+b$ endpoints in a generic direction and separate them into groups of sizes $a$ and $b$ by a line disjoint from all points. The blockers of internal segments on either side remain inside their respective open half-planes, proving superadditivity. Setting $f(0) = 0$ and partitioning $n$ into as many blocks of size $a$ as possible plus a remainder yields the limit formula. Moreover, $f(n) \ge n - 1$, since in a generic coordinate order the open segments between consecutive endpoints require distinct blocking points.

Write $p_i = |P \cap U_i|$ and $b_i = |B \cap U_i|$, so that $b_i \ge f(p_i)$. For any fixed integer $a \ge 1$ and $\lambda_a = f(a)/a$, we have
\[
  \sum_i (\lambda p_i - b_i)_+
  \le (\lambda - \lambda_a) n + s(a - 1)\lambda_a.
\]
Letting $n \to \infty$ first and then letting $\lambda_a \to \lambda$ shows that the total deficit is $o(n)$. Subtracting total counts on both sides shows that the number of blockers outside the regions plus the total excess inside the regions is also $o(n)$.
\end{proof}

\medskip\noindent\textbf{A finite version for a collection of lines.}\
Let $\mathcal{L}$ be a set of $r$ lines whose complement consists of $s$ open regions. Then
\[
  \Bigl|B \cap \bigcup \mathcal{L}\Bigr|
  \le |B| - \lambda_a\bigl(n - kr - s(a - 1)\bigr).
\]
In general $s \le 1 + r(r+1)/2$. Along a minimal sequence as in Proposition~\ref{th:sub}, any $o(\sqrt{n})$ lines together contain only $o(n)$ blockers. For a pencil of parallel or concurrent lines we have $s = O(r + 1)$, in which case one may take $r = o(n)$. This still allows many dispersed long lines, so an upper bound on the collinearity of $P \cup B$ cannot be assumed as given.

\Needspace{17\baselineskip}
\subsection{A comparison result invoking only an existing theorem statement}

If every line contains at most a fixed number of points of $P \cup B$, then Theorem~1.1 of Sarkar~\cite{Sarkar} applies directly to the collinear triples on each selected line. Specifically, if $|B| \le Cn$, choosing one endpoint pair together with an interior blocker from each line determined by pairs of $P$ gives at least $\binom{n}{2} / \binom{k}{2}$ distinct lines. That theorem yields an irreducible cubic curve containing all three vertices of $\Omega(n^2)$ of the chosen triples. Hence at least $\Omega(n)$ endpoints of $P$ lie on this curve, contradicting \eqref{eq:exact}. This paragraph is the only place in Part~\ref{part:ratios} where~\cite{Sarkar} is used; it relies solely on its stated main theorem without extending it. Even if $B$ has its own fixed collinearity bound $K$, one simply takes the combined collinearity bound to be $k + K$.

A useful strengthening is that if $B_0 \subseteq B$ has a fixed collinearity bound of its own, then $B_0$ can block only $o(n^2)$ pairs. Otherwise, applying~\cite{Sarkar} to $P \cup B_0$ alone and then blocking the resulting convex-position subset using \emph{all} of $B$ again yields a contradiction. Because every high-load blocker is assigned $\gg n$ segments, any positive-proportion subset of the blockers obtained in Section~\ref{sec:convex} must have unbounded collinearity. Combined with Proposition~\ref{th:sub}, in a minimal sequence they still cannot concentrate on very few lines.

\subsection{Why a counterexample to Conjecture~7 does not resolve Conjecture~3}

Take the grid $D = \{0, \ldots, 2m - 2\}^2$, let $P_0$ consist of the points with both coordinates even, and let $B_0 = D \setminus P_0$. The difference of any two endpoints in $P_0$ has the form $gw$, where $w$ is a primitive integer vector and $g \ge 2$; stepping by $w$ from the first point reaches an interior blocker in $B_0$. Set $s = 2m - 1$ and $q = 2s^4 + 1$, and apply the projective transformation
\[
  T(x, y) = \frac{(1, y)}{q + x + sy}.
\]
The denominator is positive on $D$, so $T$ preserves open line segments. Set $P = T(P_0)$ and $B = T(B_0)$. Then $n = m^2$ and $|B| < 3n$. Distinct points receive distinct integer labels $i = x + sy \in [0, s^2)$. From
\[
  \frac{1}{q + i} = \frac{1}{q} - \frac{i}{q^2} + \frac{i^2}{q^2(q + i)},
\]
if two pairs of reciprocals have equal sums, then the difference of the two corresponding label sums has absolute value strictly less than $2s^4/q < 1$, so the label sums must be equal. Putting each sum over a common denominator shows that the numerators agree, whence the denominators---and therefore the label products---must also agree. The unordered pair of labels is thus uniquely determined, so $|P + P| = \binom{n+1}{2}$. Any generalized arithmetic progression $Q$ of rank $d$ containing $P$ satisfies $2^d |Q| \ge |Q + Q| \ge |P + P|$, where the first step covers the sumset of each coefficient interval by two translates.

Every line contains at most $m \le n/2$ endpoints (for $m \ge 2$), satisfying the hypothesis of~\cite[Conjecture~7, p.~33]{PW}, yet $P$ cannot be contained in a generalized arithmetic progression $Q$ of bounded rank $d$ and size $|Q| = O(n)$. Here the longest line contains exactly $\sqrt{n}$ endpoints, which grows with $n$. For point sets satisfying the hypothesis of~\cite[Conjecture~3, p.~31]{PW}, this section does not produce a linear-size blocking example.

\Needspace{20\baselineskip}
\medskip\noindent\textbf{The threshold between fixed and power-type collinearity bounds.}\
The same construction works in any fixed dimension $d \ge 2$. In $\{0, \ldots, 2m - 2\}^d$, take the points with all coordinates even as endpoints and the remaining points as blockers. First apply a generic linear map into the plane that preserves distinctness and creates no new collinear triples, for the same reason as in the spherical-layer construction of Section~\ref{sec:energy}. Every line in the ambient space varies in at least one coordinate and therefore contains at most $m$ endpoints, while the one-step primitive-vector rule still provides blocking points. Thus
\[
  n = m^d, \qquad k = m = n^{1/d}, \qquad
  b_{[k]}(n) \le (2m - 1)^d - m^d < (2^d - 1)n.
\]
Consequently, for any given $\eta > 0$, if lines are allowed to contain $\lfloor n^\eta \rfloor$ endpoints, no superlinear lower bound can hold: choosing a fixed $d > 1/\eta$ yields infinitely many counterexample sizes. Taking $m = \lceil n^{1/d} \rceil$, retaining $n$ endpoints, and keeping the original blockers yields a linear upper bound for every sufficiently large $n$.

In this construction, if $p' - p = 2hw$ with $w$ primitive, we may instead block $(p,p')$ with $p + (h / 2^{\nu_2(h)}) w$. Because the coefficient is odd, the resulting point has at least one odd coordinate and thus lies in the blocking set. Its subdivision ratio is $2^{-1 - \nu_2(h)}$, so before any projective transformation each blocker uses at most $1 + \lfloor\log_2(m - 1)\rfloor$ ratios. This also explains why it is necessary to retain the dependence on $k$ in \eqref{eq:energy}.

\Needspace{15\baselineskip}
\section{Quantitative Comparisons and Quantifier Remarks}\label{sec:comparisons}

\medskip\noindent\textbf{How constants propagate.}\
The fixed-$k$ lower bound follows from Proposition~\ref{th:energy}. If one additionally adopts the remark following Theorem~7.1 regarding the first part of Corollary~1.6 in~\cite{Song}, then for planar point sets with no three collinear points, defining the reciprocal second-order collision energy $R_2(P) = n^4 / E(P) = n/\beta$, one has
\[
  \liminf_{n\to\infty} \frac{\log(1/\beta)}{\sqrt{\log n}}
  \ge \sqrt{\frac{\log 2}{39}}.
\]
Consequently, \eqref{eq:onlyb} yields, for every fixed positive density,
\[
  \liminf_{n\to\infty} \frac{\log(M/n)}{\sqrt{\log n}}
  \ge \frac{1}{11}\sqrt{\frac{\log 2}{39}} > 0.0121.
\]
This applies only to subdivision-ratio records. The numerical constant is taken from a recent preprint, and we have not independently verified the complete derivation of this numerical value. When $k$ grows with $n$, Proposition~\ref{th:energy} still gives $h \gg \min(\sqrt{\log n}, (\log n)/\log k)$, and \eqref{eq:joint} shows that the logarithms of the upper and lower bounds have the same order over a wide range of growth rates.

\medskip\noindent\textbf{The quantifier in P\'or and Wood's definition.}\
On page~35 of~\cite{PW}, the sentence defining $b_\ell$ uses the word ``every''. If one took the maximum of the required number of blockers over all configurations, then already choosing points in convex position yields superlinear growth by \eqref{eq:exact}. Following the identity $b_3 = b$ on the same page, the usage in Proposition~10 of~\cite{PW}, and the nature of the blocking problem itself, we adopt the reading that minimizes over configurations.

\clearpage
\part{Local Convex Position and Stationary Limits}\label{part:local}

In this part we allow external blocking points to have arbitrary collinearities. If collinear triples are sufficiently dense, can one always find $\Omega(R)$ designated endpoints in convex position inside a convex region containing only $O(R)$ ambient points? We use this local question to address open-segment blocking. The analytic inputs are drawn from Sarkar's recent preprint \cite{Sarkar}, especially its Section~9; below we state the exact forms used and give all adaptation steps, and the conclusions should be understood as a candidate proof conditional on those inputs.

\section{Reducing the Conjecture to a Local Point-Count Problem}\label{sec:application}

Let $P \subseteq V \subset \R^2$ be finite point sets, where $P$ consists of designated endpoints, $V$ consists of the endpoints together with all blocking points, and $N = |V|$. Assume that every line contains at most a fixed number $k \ge 2$ of endpoints from $P$, while no collinearity bound is imposed on $V \setminus P$. Let $c(S)$ denote the maximum size of a subset of $S$ in strictly convex position, with the convention $c(\varnothing) = 0$. Consider the condition
\begin{equation}\label{eq:lp}
  c(P \cap U) \le \psi(|V \cap U|)
  \qquad \text{for every convex region } U \text{ in the original plane},
\end{equation}
where $\psi \colon \Z_{\ge 0} \to [0,\infty)$ is a fixed function satisfying $\psi(s) = o(s)$. Passing to the monotone envelope $\max_{j \le s} \psi(j)$, which is still $o(s)$, we may assume that $\psi$ is nondecreasing. Even if a point is discarded as a vertex of collinear triples, it is still counted in $|V \cap U|$.

\begin{theorem}[Local theorem, conditional on the input of Section~\ref{sec:rigid}]\label{th:local}
If \eqref{eq:lp} holds, then
\[
  \#\{L : |P \cap L| \ge 2,\ |V \cap L| \ge 3\} = o_{k,\psi}(N^2).
\]
Here the count is over distinct supporting lines. The third point need not lie between the two endpoints, and may also belong to $P$.
\end{theorem}

\begin{corollary}[Open-segment blocking]\label{th:vis}
Under the external input of Theorem~\ref{th:local}, fix integers $k, r \ge 2$ and a real constant $C \ge 0$. If $n = |P|$ is sufficiently large and $|V \setminus P| \le Cn$, then $P$ contains $r$ points that are pairwise visible in $V$. In particular, writing
\[
  b_{[k]}(n) = \min_{\substack{|P| = n,\, \max_L |L \cap P| \le k \\
    P \cap B = \varnothing,\ (p,q) \cap B \ne \varnothing\ (\forall p \ne q \in P)}} |B|,
  \qquad
  \lim_{n \to \infty} \frac{b_{[k]}(n)}{n} = \infty.
\]
\end{corollary}

\begin{remark}
This corollary corresponds to Conjectures~3 and~9 of the journal version of \cite{PW}. It is qualitative and does not provide a global $n \log n$ lower bound. The input from Section~\ref{sec:rigid} belongs to the proof body of the preprint \cite{Sarkar}; if one invokes only its main theorem as a black box, a fixed upper bound on the total collinearity of $P \cup B$ is still required.
\end{remark}

\medskip\noindent\textbf{Relation to earlier global-curve approaches.}\quad
The main argument of Part~\ref{part:local} does not need to stitch curves from different small regions into a single global curve; it suffices to count within a single region. This bypasses the short-arc count and multi-window gluing of \cite{Sarkar}. Sections~\ref{sec:global} and~\ref{sec:globalapps} give a strengthened version that incorporates short-arc counts in order to treat global density.

\subsection{Proof of the corollary and quantifiers}

\begin{proof}[Proof of Corollary~\ref{th:vis}]
Two points are visible to each other if the open line segment between them contains no point of $V$. Suppose for contradiction that $P$ contains no $r = t+1$ pairwise visible points. For any convex region $U$, take a subset $S \subset P \cap U$ in strictly convex position, and write $m = |S|$. In the cyclic order of $S$, assign weight $1/j$ to every chord whose shorter arc along $S$ has step length $j$. If a blocking point blocks several chords, let $j_0$ be the smallest step length among them. Each of the remaining blocked chords uses a distinct vertex on the open shorter arc of that minimal-step chord, so the total weight of chords blocked by this point is at most $1$. Since $U$ is convex, all of these blocking points are counted in $V \cap U$.

Let $a_j$ be the number of non-visible pairs at step distance $j$. The visibility graph of each contiguous block of $s$ points contains no $K_{t+1}$. Applying Tur\'an's theorem and summing over all contiguous blocks, we obtain for $t < s \le \lfloor m/2 \rfloor$ that
\[
  \sum_{j < s} (s - j) a_j \ge \tfrac{m}{2}(s^2 / t - s).
\]
Summing with weights $2/(s^3 - s)$, since $\sum_{s > j} 2(s - j)/(s^3 - s) = 1/j$, we obtain
\begin{equation}\label{eq:inside}
  |V \cap U| \ge \sum_j \frac{a_j}{j}
  \ge m \sum_{s = t+1}^{\lfloor m/2 \rfloor} \frac{s/t - 1}{s^2 - 1}
  \ge \frac{m}{t} \left( \log \frac{m}{2(t+1)} - 1 \right).
\end{equation}
If $m > \sqrt{|V \cap U|}$ we use the last inequality, and otherwise we use the direct bound; in either case \eqref{eq:lp} holds with $\psi(s) = C_t s / \log(2+s)$. This repeats the short argument from Part~\ref{part:ratios} so that Part~\ref{part:local} may be read independently.

On the other hand, Tur\'an's theorem yields at least $n^2/(2t) - n/2$ non-visible pairs in $P$. Each supporting line contributes at most $\binom{k}{2}$ such pairs and must contain a third point of $V$. Since $N \le (1+C)n$, this contradicts Theorem~\ref{th:local}. Taking $r = 2$ yields the blocking assertion, because when $B = V \setminus P$ blocks all open segments there is no visible pair of endpoints.
\end{proof}

\subsection{How to read the proof}
\begin{enumerate}
\item Sections~\ref{sec:merging} to~\ref{sec:unit} build a finite combinatorial quantity carrying endpoint identity. It must be small inside small convex regions, yet large under several types of algebraic labelings.
\item Sections~\ref{sec:cut} to~\ref{sec:recover} give two ways to locate small convex regions: first by random sampling in the dual diagram to rule out projective collapse, and then by scanning with all relevant ambient points to obtain a stationary limit and a samplewise local upper bound.
\item Sections~\ref{sec:thin} to~\ref{sec:transition} state the stationary rigidity input and convert finite windows into labelings. Uniformity of the number field is handled by counting heterochromatic pairs.
\item Section~\ref{sec:global} replaces the local upper bound in both places by a short-arc count, and Section~\ref{sec:globalapps} gives strengthened bounds for visibility-clique counts and ratio records. Section~\ref{sec:audit} lists the main verification checkpoints.
\end{enumerate}

\section{Merging Only Endpoints While Keeping Full Grid Edges}\label{sec:merging}

From now on, a tripartite pattern $\FF \subset X \times Y \times Z$ has three pairwise disjoint parts, and every pair of vertices occurs together in at most one edge. Here $X$ and $Y$ are the endpoint parts, while $Z$ is the free part. A geometric realization sends the vertices to distinct real projective points such that every line contains at most $k$ endpoints, every edge corresponds to three collinear points, and distinct edges have distinct supporting lines. The geometric order of the parts may be permuted arbitrarily, with endpoint identity preserved accordingly. Set $h = \max(k, 5)$. A \emph{grid} consists of three sequences $A_i, B_j, C_l$ indexed by $[-h, h] \cap \Z$, each sequence consisting of distinct vertices from its part, such that for all $i + j + l = 0$ the triple $(A_i, B_j, C_l)$ is a selected edge (up to permutation of the three parts). The combinatorial definitions below also apply to tripartite patterns for which geometric coordinates have not yet been specified, always recording which two parts consist of endpoints.

\begin{lemma}[Endpoint curve of a grid]\label{lem:gridcarrier}
In any geometric realization as above, all vertices of a grid lie on a single cubic curve. All endpoints of the grid lie on a unique geometrically irreducible conic or cubic curve $C$. If $C$ is a cubic, then the vertices of the third part also lie on $C$. If $C$ is a conic, then the vertices of the third part are collinear.
\end{lemma}
\begin{proof}
The first assertion is the nine-point argument from the first half of \cite[Lemma~2.1]{Sarkar}, which uses only that distinct edges have distinct supporting lines. Specifically, by the Cayley--Bacharach nine-point theorem, whenever $a + b + c = 0$ and all three indices lie in the interior layer, consider the array
\[
  \begin{matrix}
    A_{a-1} & B_b & C_{c+1} \\
    C_c & A_{a+1} & B_{b-1} \\
    B_{b+1} & C_{c-1} & A_a
  \end{matrix}.
\]
The three rows and three columns correspond to six distinct lines, and their nine row--column intersections are the nine vertices. Any cubic passing through eight of them must pass through the ninth. Choose a cubic passing through any eight points of the central array together with $A_2$, and successively shift the center to
\[
  (1,-1,0),\ (1,0,-1),\ (0,1,-1),\ (0,-1,1),\ (-1,1,0)
\]
to complete the second layer. Using $(s-1,-1,2-s)$ together with its permutations and negations completes the $s$-th layer.

If the cubic polynomial is reducible, then since it has real coefficients and odd degree it has a real linear factor. Three complex lines can cover at most $3k$ endpoints, which is fewer than $4h + 2$. Hence it remains only to treat $L \cup C$, where $L$ is a real line and $C$ is an irreducible conic. Among the three vertices of each grid edge, at least one lies on $L$. Any vertex of the third part belongs to at least $h + 1$ edges, and distinct edges are disjoint outside that vertex. If such a vertex did not lie on $L$, then $L$ would have to contain at least $h + 1 > k$ endpoints, a contradiction. Therefore all vertices of the third part lie on $L$. If any endpoint also lay on $L$, then every grid edge through that endpoint would have $L$ as its supporting line, again a contradiction. Thus all endpoints lie on $C$. Since there are more than nine endpoints, uniqueness follows from B\'ezout's theorem.
\end{proof}

\medskip\noindent\textbf{The combinatorial quantity.}\quad
Starting from the endpoint set of every grid, repeatedly merge any two sets that share at least ten endpoints until no further merges are possible. Denote the resulting family of maximal sets by $\CC(\FF)$. Merging in any order yields the same family, because in any terminal outcome an induction shows that every merged set is contained in some terminal set. Define
\[
  \FF[D] = \{(x,y,z) \in \FF : x, y \in D\}, \qquad
  \fmark(\FF) = \max_{D \in \CC(\FF)} |\FF[D]|,
\]
taking $\fmark(\FF) = 0$ if $\CC(\FF)$ is empty. Distinct sets $D \in \CC(\FF)$ intersect in at most nine endpoints, and $\fmark$ is monotone under the addition of edges. In any geometric realization, each $D$ still lies on a single irreducible conic or cubic curve; it is not necessary for all $z$ appearing in $\FF[D]$ to lie on a single curve. Note that $\fmark$ is a function of the finite part-labeled pattern alone, so there is no need to identify the original curves in a limiting configuration.

\subsection{Upper bound from small regions}

\begin{lemma}\label{lem:patch}
Suppose a pattern $\FF$ is realized in the original configuration with its endpoints in $P$, and all used endpoints are contained in at most $C$ convex regions, each containing at most $CR$ points of $V$. Then under \eqref{eq:lp},
\begin{equation}\label{eq:small}
  \fmark(\FF) \le C^2 C_0^2 \, \psi(\lceil CR \rceil)^2 = o_{C,\psi}(R^2),
\end{equation}
where $C_0$ is an absolute constant. In particular, if there is no $r$-point visibility clique, the right-hand side may be taken to be $O_{C,r}(R^2 / \log^2(2R))$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:gridcarrier} to a merged set $D$. In the original affine chart, each such curve can be decomposed into at most $C_0$ pieces such that every finite subset of each piece is in strictly convex position. To see this, place the irreducible curve $F(x,y) = 0$ in generic coordinates so that the leading $y$-term has a nonzero constant coefficient. Remove the vertical fibers corresponding to the intersections of the curve with $F_y = 0$ and with
\[
  F_{xx} F_y^2 - 2 F_{xy} F_x F_y + F_{yy} F_x^2 = 0.
\]
The first equation includes all singular points and vertical tangencies, while the second is the condition for the second derivative of the implicit function to vanish. If the second expression vanishes identically on the curve while a real smooth arc exists, then the curve has a linear branch; if no real smooth arc exists, then all real points are singular. By B\'ezout's theorem, the numbers of removed fibers and isolated points are bounded by absolute constants. Over each remaining interval of the horizontal coordinate, there are at most three graphs, each with nonvanishing second derivative of constant sign. Every point therefore admits a supporting tangent line touching that graph uniquely, which proves the decomposition claim. Applying \eqref{eq:lp} to each intersection piece yields $|D| \le C C_0 \psi(\lceil CR \rceil)$. Since two endpoints determine at most one edge, \eqref{eq:small} follows.
\end{proof}

\medskip\noindent\textbf{Rule for changing charts.}\quad
If after a projective transformation we know only that the endpoints lie in a single convex region in the new chart, we split that region into two pieces according to the sign of the denominator of the inverse transformation. The preimage of each piece remains convex, because on a domain of constant sign segments map to segments. To apply Lemma~\ref{lem:patch}, one must count all original points of $V$ in these two pieces; counting only the retained pattern vertices could severely undercount. Every strip constructed below will make this explicit.

\medskip\noindent\textbf{Why endpoint identity is recorded.}\quad
In a reducible grid, the third part lies entirely on a single line. Even if two grids share many vertices from that third part, they need not share the same conic. Under the original uncolored merging rule, one could not guarantee that the merged endpoints lie on a single curve. Therefore we insist from here on upon the rule of sharing at least ten endpoints.

\section{From Additive Labelings to Endpoint Grids}\label{sec:glue}

This section and the next two are finite-pattern arguments. Here $N$ simply denotes an upper bound on the sizes of the three parts, and $\delta > 0$ is fixed. The labelings need not come from a geometric realization. To parallel \cite[Sections~4--6]{Sarkar}, we use algebraic labelings to produce grids, while preserving the identities of the two endpoint parts throughout all aggregations.

\begin{lemma}\label{lem:add}
Suppose a pattern has at least $\delta N^2$ edges, and that either of the following holds with every label having multiplicity at most $B$ within each part:
\begin{enumerate}
\item The three parts carry real labels that sum to zero on every edge.
\item Two outer parts carry real labels $u, v$, while the middle part carries labels that are decreasing affine functions $f$, such that $v = f(u)$ on every edge; the three parts may be permuted arbitrarily.
\end{enumerate}
Then for sufficiently large $N$ we have $\fmark \gg_{\delta,B,k} N^2$.
\end{lemma}
\begin{proof}
For each label in each part, retain one vertex independently and uniformly at random; in expectation at least a $B^{-3}$ fraction of the edges survive. Adjusting $\delta$ accordingly, we may assume that the labeling is injective on each part.

We first prove~(1). Let $A, B'$ be the label sets of the two endpoint parts, and let $C$ be the set of negated labels of the third part. Plot each edge at $(a,b)$, whose sum $a + b$ lies in $C$. Below we reduce to an integer grid; to make the role of endpoint identity transparent, we give the full details.

\medskip\noindent\textbf{Dense restriction.}\quad
Discard left vertices of degree less than $\delta N / 2$, and pad the right part with dummy vertices up to size $N$. Set $\epsilon = \delta^2 / 256$. Call a pair of left vertices \emph{bad} if they have fewer than $\tau N$ common neighbors, where $\tau > 0$ is a sufficiently small fixed constant. A uniformly random right vertex has expected degree at least $\delta N / 2$, and the expected number of bad pairs inside its neighborhood is at most $\tau N^2$. Hence there exists a neighborhood of size at least $\delta N / 4$ containing at most $8 \tau N^2 / \delta$ bad pairs. Deleting from this neighborhood all vertices that have more than $\epsilon N$ bad partners yields a set $A_0$ of size at least $\delta N / 8$. Let $B_0$ be the set of right vertices having at least $2 \epsilon N$ neighbors in $A_0$. Between $A_0$ and $B_0$ there remain $\gg_\delta N^2$ edges.

For every $(a,b) \in A_0 \times B_0$, there are at least $\epsilon N$ neighbors $a_1$ of $b$ such that $(a,a_1)$ is a good pair, and for each such $a_1$ we choose a common neighbor $b_1$ of $a$ and $a_1$. Thus $a + b$ has at least $\epsilon \tau N^2$ representations $(a + b_1, a_1 + b_1, a_1 + b)$ in $C - C + C$, because once $a, b$ are fixed one recovers $b_1$ and $a_1$ uniquely from the triple. Therefore $|A_0 + B_0| = O_\delta(N)$.

\medskip\noindent\textbf{Integer embedding preserving equal differences.}\quad
Set $D = A_0 \cup B_0$; then $|2D - 2D| = O_\delta(N)$. Let us briefly justify this. For finite sets $A, F$, choose a nonempty subset $T \subseteq A$ minimizing $\kappa = |T + F| / |T|$. Adding translates $T + u$ ($u \in F$) sequentially, if the overlap at a step has preimage $T' \subset T$, then adding $T + F + u$ contributes at least $|T' + F| \ge \kappa |T'|$ fewer new elements, so $|T + 2F| \le \kappa^2 |T|$. Applying this to $(A, F) = (A_0, B_0)$ and its swap first gives $|2D| = O_\delta(N)$; then taking $A = F = D$ and using $|2D - 2D| |T| \le |T + 2D|^2$ gives the claim. The last inequality follows by fixing one representation for each difference and adding an element of $T$ to both terms, producing an invertible ordered pair.

Set $M = 10 |2D - 2D|$. Choosing $\xi$ uniformly at random in a sufficiently long real interval, we can simultaneously ensure $\|\xi z\|_{\R/\Z} > 2/M$ for all nonzero $z \in 2D - 2D$, because the probability of each bad event tends to $4/M$. Then $a \mapsto \lfloor M \{\xi a\} \rfloor$ is injective on $D$, and equality of two integer differences implies equality of the original real differences, since otherwise the four rounding errors would produce an excluded element $z \in 2D - 2D$.

\medskip\noindent\textbf{Grids must share endpoint sequences.}\quad
The resulting integer square contains a positive density of selected pairs. Partition the square into sub-squares of a fixed large side length; ignoring boundary leftovers, there remain $\gg_\delta N^2$ small squares in which the density has a fixed positive lower bound (with implicit constant depending also on the chosen side length). By the multidimensional Szemer\'edi theorem, each such small square contains a positive integer homothetic translate of $[-h, h]^2$, where the side length depends only on $\delta$ and $h$. Fixing the most frequent step size and returning to the real labels, all resulting grids have the same nonzero step $t$ along both axes and across all grids. The grid centered at $(a,b)$ has the three sequences
\[
  a + it, \qquad b + jt, \qquad -a - b + lt.
\]
Whenever $i + j + l = 0$, the first two entries form a selected pair, and the third is uniquely determined by injectivity. All centers form a bipartite graph with $\gg N^2$ edges. Two centers sharing an endpoint share $2h + 1 \ge 11$ endpoints, so each connected component merges into a single terminal set $D' \in \CC(\FF)$. If the $i$-th component has part sizes $a_i, b_i$ and $e_i$ edges, then $\sum \sqrt{e_i} \le \sum \sqrt{a_i b_i} \le N$, so some component has $\gg N^2$ center edges.

For~(2), a fixed positive proportion of the affine functions each carry $\gg N$ pairs. Applying \cite[Theorem~2.3]{PRRW} on the Cartesian square of the union of the two real label sets, we extract $\gg N$ function graphs that are either pairwise parallel or concurrent at a single point. When they are parallel, the slope is constant, which reduces directly to a zero-sum labeling. When they are concurrent at $(s, t_0)$, remove that single pair and use
\[
  \log |v - t_0| = \log |u - s| + \log |f'|.
\]
The negative slopes are distinct, and each of the two real labelings has multiplicity at most $2$. Reordering the parts according to endpoint identity and applying~(1) completes the proof.
\end{proof}

\section{Merging When the Middle Part Also Consists of Endpoints}\label{sec:heavy}

This section treats labelings of completely arbitrary multiplicity. When one of the endpoint parts is the middle part, one cannot directly reuse the proof that relies on curve-overlap bounds for both outer parts. Counting light labels first in the plane of cell centers reduces the problem back to pairwise disjoint fiber decompositions of the two endpoint parts.

Given fibers $U_u, V_v$ of the two outer parts (all vertices sharing the same label), let $Y_{uv}$ denote the set of all vertices in the middle part whose label satisfies $f(u) = v$. The \emph{cell} $(u,v)$ consists of these three vertex sets together with all edges among them. Let $M_{uv}$ denote the maximum of the three part sizes in the cell $(u,v)$. Distinct cells have disjoint edge sets, although their middle parts may overlap.

\begin{lemma}[Replacing {\cite[Lemma~5.2]{Sarkar}}]\label{lem:heavy}
Suppose a collection of cells contains altogether at least $\delta N^2$ edges. If for every cell in this collection with $M = M_{uv} \ge M_0$, the subpattern $E_{uv}$ of that cell satisfies $\fmark(E_{uv}) \ge \beta M^2$, then $\fmark(E) \gg_{\delta,\beta,M_0,k} N^2$.
\end{lemma}
\begin{proof}
We may increase $M_0$ to any fixed constant depending on $\beta$ and $\delta$. If the small cells ($M_{uv} < M_0$) contribute at least $\delta N^2 / 2$ edges, then in the union of the small cells all three parts have bounded label multiplicities, because all copies of any middle function appearing in a small cell $(u,v)$ lie inside the corresponding $Y_{uv}$; hence Lemma~\ref{lem:add} applies.

Assume henceforth that the large cells contribute at least $\delta N^2 / 2$ edges. In each large cell, pick a terminal set $D$ covering at least $\beta M^2$ edges of that cell; by monotonicity we regard it as part of a global terminal set, still denoted by $D$, and call these edges the edges \emph{assigned} to $D$. Each cell has at most $M^2$ edges, so the total number of assigned edges is at least $\beta \delta N^2 / 2$. In every large cell, all three part sizes lie in $[\beta M, M]$.

\medskip\noindent\textbf{Upper bound on fiber overlap.}\quad
If an endpoint fiber $A$ has at least $\gamma |A|$ points in $D$, then once $|A|$ is sufficiently large there are at most $2 / \gamma$ terminal sets $D$ satisfying this condition. Otherwise, taking $j = \lfloor 2 / \gamma \rfloor + 1$ such sets, their union inside $A$ would contain at least $j \gamma |A| - 9 \binom{j}{2} > |A|$ points. When both outer parts are endpoint parts, we simply apply this bound with $\gamma = \beta$ to their entire fibers and proceed directly to the final aggregation step.

\medskip\noindent\textbf{When the middle part consists of endpoints.}\quad
Suppose $U$ is an endpoint part and $V$ is the free part. Let $w_f$ denote the global multiplicity of an affine function label $f$ in the middle part. Partition the large cells into dyadic scales $s \le M < 2s$. Fix a small constant $\theta > 0$, and call a label $f$ \emph{light} if $w_f < \theta s$. Call a cell $(u,v)$ \emph{exceptional} if
\[
  \sum_{f(u) = v,\ w_f < \theta s} w_f \ge \beta s / 2.
\]
Let $p_s$ be the number of exceptional cells at scale $s$. Applying the Szemer\'edi--Trotter theorem to these cell centers and the distinct lines represented by light labels gives
\begin{equation}\label{eq:weighted}
  \tfrac{1}{2} \beta s p_s \ll p_s^{2/3} N^{2/3} (\theta s)^{1/3} + \theta s p_s + N.
\end{equation}
Specifically, apply the unweighted incidence bound to the light lines of weight at least $t$ and integrate from $0$ to $\theta s$: the integral of the line-count function $l(t)$ is at most $N$, and $\int_0^{\theta s} l(t)^{2/3} \dd t \le (\theta s)^{1/3} N^{2/3}$. The unweighted bound can also be obtained directly from the crossing-number inequality used in \cite[Section~3]{Sarkar}, by connecting consecutive cell centers along each line.

Choosing $\theta$ sufficiently small to absorb the middle term yields
\begin{equation}\label{eq:bad}
  s \sqrt{p_s} \ll_\beta \sqrt{\theta}\, N + \sqrt{s N}.
\end{equation}
Let $a_s, b_s$ be the total numbers of vertices in the two outer parts belonging to fibers of size in $[\beta s, 2s]$. Since $p_s \le a_s b_s / (\beta s)^2$ and each fiber falls into $O_\beta(1)$ dyadic scales,
\begin{equation}\label{eq:scales}
  \sum_s s \sqrt{p_s} \le \beta^{-1} \sum_s \sqrt{a_s b_s} \ll_\beta N.
\end{equation}
If some cell has $M \ge \lambda N$, the conclusion follows immediately from that cell. Otherwise, by \eqref{eq:bad} and \eqref{eq:scales},
\[
  \sum_s 4 s^2 p_s
  \le 4 \max_s (s \sqrt{p_s}) \sum_s s \sqrt{p_s}
  \ll_\beta (\sqrt{\theta} + \sqrt{\lambda}) N^2.
\]
Choosing $\theta$ and $\lambda$ sufficiently small depending on $\delta$ and $\beta$, discarding all exceptional cells loses at most $\beta \delta N^2 / 4$ assigned edges. (One cannot bound each scale separately by $\theta N^2$ and then sum over scales.)

In each remaining cell, the light labels participate in fewer than $(\beta s / 2) M \le \beta M^2 / 2$ assigned edges, because a fixed middle vertex participates in at most $M$ edges. There are at most $2 / \theta$ heavy labels in the cell, so some single heavy label $f$ contributes at least $\beta \theta M^2 / 4$ assigned edges. Keeping only these edges leaves $\gg_{\beta,\delta} N^2$ edges. Every used function fiber $Y_f$ has size in $[\theta s, M]$ and contains at least $\beta \theta M / 4$ endpoints in $D$; the same lower bound holds for $U_u$. Applying the overlap bound above with $\gamma = \beta \theta / 4$ separately to these two pairwise disjoint fiber partitions (taking $M_0$ sufficiently large to meet the size requirement) controls the overlaps.

\medskip\noindent\textbf{Aggregation.}\quad
For each $D$, let $l_D, r_D$ denote the sizes of the unions of the fibers used by the retained edges assigned to $D$ in the two endpoint parts respectively, and let $e_D$ be the number of those edges. By the overlap bound, $\sum_D l_D \ll N$ and $\sum_D r_D \ll N$. Since each pair of endpoints determines at most one edge,
\[
  \sum_D \sqrt{e_D} \le \sum_D \sqrt{l_D r_D} \ll N,
  \qquad \sum_D e_D \gg N^2.
\]
Hence $e_D \gg N^2$ for some $D$, completing the proof.
\end{proof}

\addtocontents{toc}{\protect\continuedcontents}
\section{Collapse of a Fixed Pattern Under Projection}\label{sec:collapse}

\subsection{Total cell weight and stability}

For a nonempty pattern $E$ with part sizes $a, b, c$, set
\[
  M = \max(a, b, c), \qquad W = (abc)^{2/3}, \qquad d_E = |E| / W.
\]
Pair uniqueness gives $d_E \le 1$ and $\min(a, b, c) \ge d_E^3 M$: assuming $a \le b \le c$, this follows from $|E| \le ab$. We keep this notation inside each cell. Let $p_u, r_v$ be the proportions of the outer fibers, let $f$ be the function label of a uniformly random vertex in the middle part, and set $t_{uv} = \Pr(f(u) = v)$. Then
\begin{equation}\label{eq:cell}
  W^{-1} \sum_{u,v} W_{uv} = \sum_{u,v} (p_u r_v t_{uv})^{2/3} \le 1.
\end{equation}
If no pair $(u,v)$ simultaneously satisfies $p_u, r_v, t_{uv} \ge 1 - \eta$, then the sum is at most $1 - \gamma(\eta)$ for some $\gamma(\eta) > 0$. This is \cite[Lemma~5.1]{Sarkar}, which requires no geometric realization hypothesis.

To explain why the stability needed here is unaffected by multiplicities, set $P_{uv} = p_u r_v$, $Q_{uv} = p_u t_{uv}$, and $H_{uv} = r_v t_{uv}$. Each of these three arrays has total sum at most $1$. Applying the AM--GM inequality termwise yields \eqref{eq:cell}. If the right-hand side tends to $1$, then all three total sums tend to $1$ and their pairwise $\ell^1$ distances tend to $0$; this follows from $(\sqrt{P} - \sqrt{Q})^2 \le P + Q + H - 3(PQH)^{1/3}$ together with Cauchy--Schwarz. Consequently $\E \|f_* p - r\|_1 = 2 - 2 \sum \min(Q, H) = o(1)$. For any downward ray $I$ and upward ray $J$, the sets $I$ and $f^{-1}(J)$ are nested. Since $Q$ is close to $P$, the probability of the event $\{u \in I,\ f(u) \in J\}$ equals both
\[
  p(I) r(J) + o(1) \qquad \text{and} \qquad \min\{p(I), r(J)\} + o(1),
\]
with uniform error. If the maximum atoms of neither distribution tend to $1$, then along a subsequence we can pick rays whose masses remain bounded away from $0$ and $1$, a contradiction. Moreover, the difference between the two maximum atom masses tends to $0$, so both maximum atoms tend to $1$; proximity of $P$ and $Q$ then gives $t_{uv} \to 1$ for the corresponding pair.

\medskip\noindent\textbf{Reduction to cells.}\quad
In particular, if $|E| \ge d N^2$, then the cells with $d_{E_{uv}} \ge d/2$ together contain at least $d N^2 / 2$ edges, and each such cell has $\gg_d M_{uv}^2$ edges. Whenever we have a uniform quadratic lower bound on $\fmark$ for sufficiently large cells among them, Lemma~\ref{lem:heavy} lifts it to the full pattern. For a zero-sum labeling we may take $f(u) = -u - y$, where $y$ is the middle label; in this case each nonempty cell consists of a complete fiber from each of the three parts.

\subsection{Contraction at both ends}

\begin{proposition}\label{lem:bare}
Suppose a fixed finite pattern $E$ admits a sequence of geometric realizations such that, under some ordering of the three parts, the horizontal coordinates of every edge $(p, q, r)$ satisfy
\[
  x_p \to 0, \qquad x_q \to z_q \in (0, 1), \qquad x_r \to 1.
\]
If each part has size at most $N$ and $|E| \ge d N^2$, then for sufficiently large $N$ we have $\fmark(E) \gg_{d,k} N^2$, with an implicit constant independent of the specific values of $z_q$.
\end{proposition}
\begin{proof}
We follow the density-increment argument of \cite[Proposition~5.3]{Sarkar}. If the conclusion fails, then among sequences of such patterns with $M \to \infty$ and $\fmark = o(M^2)$, the supremum $D$ of the limiting densities satisfies $D \ge d$. A diagonal extraction produces a sequence whose density tends to $D$. Hence for every $\tau > 0$ there exist $\beta > 0$ and $M_0$ such that every pattern admitting the same type of collapsing realizations, with $M \ge M_0$ and density at least $D + \tau$, satisfies $\fmark \ge \beta M^2$.

For each pattern in the sequence, pass to a subpattern maximizing $|E| / (abc)^{1/3}$. Since $d_E \le 1$, the new volume remains a positive proportion of the original and the new density does not decrease, so it still tends to $D$. Comparing with the deletion of a single vertex shows that the minimum degree is at least $|E| / (3M) \gg_D M$. Fix such a pattern. In each realization, subtract the affine function passing through one fixed vertex from each of the two outer parts, and normalize the maximum absolute residual over the two outer parts to $1$. Here \emph{at least one outer part is an endpoint part}, and its size exceeds $k$, so this normalization is well-defined. Passing to a subsequence, the vertical coordinates of the two outer parts converge to limits $U_p, V_r$, with each outer part having a zero and at least one outer part splitting. Linear interpolation gives every middle vertex a limit $H_q$ satisfying
\[
  V_r = f_q(U_p), \qquad f_q(u) = (H_q - (1 - z_q) u) / z_q.
\]
If some cell simultaneously covered a $(1 - \eta)$-fraction of each of the three parts, pick a vertex outside that cell. Since any edge with two vertices in the cell forces its third vertex into the cell as well, every edge incident to that outside vertex must use another vertex outside the cell, giving degree at most $2 \eta M$---a contradiction for sufficiently small $\eta$. By the stability of \eqref{eq:cell}, the total cell weight is at most $(1 - \gamma) W$. Taking $(D + \tau)(1 - \gamma) < D$, the cells of density at least $D + \tau$ together contain $\gg_D M^2$ edges. They inherit the original collapsing realizations. Applying the uniform lower bound from the definition of $D$ together with Lemma~\ref{lem:heavy} yields a contradiction.
\end{proof}

\subsection{Three relative scales}

\begin{lemma}[Scale comparison, {\cite[Lemma~5.4]{Sarkar}}]\label{lem:scale}
Over a field equipped with an absolute value, suppose each part consists of at most $N$ distinct points, there are at least $d N^2$ edges with distinct supporting lines, and every edge $(p, q, r)$ satisfies
\[
  0 < |x_p| \le |x_q| / 100, \qquad |x_q| \le |x_r| / 100.
\]
Then for sufficiently large $N$ one can retain $\gg_d N^2$ edges such that the outer parts carry real labels $A_p, B_r$ satisfying $A_p - \log |x_q| - B_r = O(1)$, with an absolutely bounded error.
\end{lemma}
\begin{proof}
For auditability, we write out the three-slope calculation of \cite{Sarkar}. Fix a middle point $q$, and choose any three selected lines through $q$; their slopes are distinct. Let $t_j, t_l$ be the closest pair among the three slopes, so that the ratio of the distances from the third slope $t_i$ to $t_j$ and to $t_l$ lies in $[1/2, 2]$. Take the line $L$ joining the corresponding points $p_j$ and $r_l$ as a baseline, and set
\[
  w = x / (x - x_q), \qquad T(w) = (L(x) - y_q) / (x - x_q).
\]
Then $T$ is affine in $w$. Every left point has $|w| < 1/50$, every right point has $|w - 1| < 1/50$, and $T(w_{p_j}) = t_j$, $T(w_{r_l}) = t_l$. By two-point interpolation, $T(w_{p_i})$ lies within $|t_j - t_l| / 10$ of $t_j$, and $T(w_{r_i})$ lies within $|t_j - t_l| / 10$ of $t_l$. Hence, writing $H_v = y_v - L(x_v)$, we have
\[
  |H_{p_i}| / |x_q| \asymp |t_i - t_j| \asymp |t_i - t_l| \asymp |H_{r_i}| / |x_{r_i}|.
\]
Only the triangle inequality for the absolute value is used throughout. Since $\sum_q \binom{\deg q}{3} \gg_d N^4$, we may fix $(p_j, r_l)$ to obtain $\gg_d N^2$ witnesses. Given $q$ and the witnessed edge, the other two edges are uniquely recovered by pair uniqueness. Thus the witnessed edges are distinct, and setting $A_p = \log |H_p|$ and $B_r = \log |H_r / x_r|$ finishes the proof.
\end{proof}

\begin{proposition}\label{lem:collapse}
Proposition~\ref{lem:bare} remains valid for the three intervals (whose parameters may vary with the realization)
\[
  [-a, 0],\quad [u, v],\quad [1, 1 + c],
  \qquad 0 < u \le v < 1,\quad a \le \alpha u,\quad c \le \alpha(1 - v),\quad \alpha \to 0^+.
\]
\end{proposition}
\begin{proof}
Change the horizontal coordinate to $w = (x + 2 \alpha u) / (1 + 2 \alpha (1 - v) - x)$, dividing the vertical coordinate by the same denominator. On the three intervals we have $w > 0$ and $w_p / w_q, \, w_q / w_r \le 2 \alpha$. By Lemma~\ref{lem:scale}, passing to a subsequence (since the pattern is finite), on a fixed set of $\gg_d N^2$ edges the sequences $A_p, -\log w_q, -B_r$ sum to zero in the quotient of real sequences modulo bounded sequences. Injectively linearly encoding the finite-dimensional $\Q$-span of these labels into $\R$ yields an exact zero-sum real labeling.

For each dense cell, fix one middle vertex $q_0$. All middle vertices in the same cell have $\log(w_q / w_{q_0})$ bounded. In the coordinate $w / (w + w_{q_0})$, the two outer parts tend to $0$ and $1$, while after passing to a subsequence the middle part has limits strictly between $0$ and $1$. Proposition~\ref{lem:bare} and the reduction to cells therefore apply. Note that this requires only that each fixed finite pattern individually admits a sequence of approaching realizations, without needing any prior relation between the pattern size and the rate of coordinate change.
\end{proof}

\section{Labelings Over a Fixed Number Field}\label{sec:unit}

\begin{proposition}\label{lem:unit}
Fix a finite extension $K / \Q$ embedded in $\R$ and a finite set of places $S$ of $K$. Let a tripartite pattern have at most $N$ vertices in each part and at least $d N^2$ edges. Suppose each vertex is represented by a nonzero vector $v_i$ over $K$ such that the corresponding projective points are distinct, the projective lines of distinct edges are distinct, and
\[
  \sum_{i \in e} a_{e,i} v_i = 0, \qquad a_{e,i} \in \Gamma = \mathcal{O}_{K,S}^\times,
\]
where $\Gamma$ denotes the group of elements having valuation zero at all finite places outside $S$. Then for sufficiently large $N$ we have $\fmark \gg_{d,k,K,S} N^2$. These vectors are not required to satisfy any collinearity upper bound.
\end{proposition}
\begin{proof}
This is the endpoint-preserving version of \cite[Theorem~6.1]{Sarkar}. Both the geometric and arithmetic choices use only that the projective points and selected lines are distinct. To verify when labelings permit part permutations, we write out all adapted steps in full.

Apply a generic linear projection to $K^3$, preserving distinctness of the projective points and selected lines and making all horizontal coordinates distinct; this avoids only finitely many proper algebraic conditions, and $K$ is infinite. Write each projected vector as $d_i (1, x_i, y_i)$. Then
\begin{equation}\label{eq:relation}
  (a_{e,p} d_p : a_{e,q} d_q : a_{e,r} d_r)
  = (x_q - x_r : x_r - x_p : x_p - x_q).
\end{equation}

\medskip\noindent\textbf{One absolute value at a time.}\quad
Treat each place in $S$ and every infinite place separately, using the usual modulus at complex places. At each place we retain a positive proportion of edges and construct three real zero-sum labelings such that within every nonempty cell there exist vertex-dependent quantities $h_i$ for which the three numbers $\log |a_{e,i}| - h_i$ ($i \in e$) differ from one another by $O(1)$. Set $\rho = 1/100$. Fix the pair of parts attaining the shortest distance $D = |x_p - x_q|$. Choose whichever of the following cases accounts for a positive proportion of edges:
\begin{enumerate}
\item If the longest distance is at most $\rho^{-2} D$, take identically zero labelings and set $h_i = -\log |d_i|$.
\item Otherwise, after translating the horizontal coordinate we may assume on a positive proportion of edges that
\[
  0 < |x_p| \le |x_q|, \qquad D / 2 \le |x_q| \le 2 D, \qquad |x_r| \ge (\rho^{-2} - 2) D.
\]
Indeed, for each $p$ with $s_p$ partners $q$, at least $s_p^2 / 2$ ordered pairs of partners have the first partner no farther from $p$ than the second. Since $\sum s_p^2 \gg N^3$, the horizontal coordinate of some fixed first partner may be chosen as the origin; discard the $O(N)$ edges incident to the origin, and swap the first two parts if necessary. If $|x_p| \ge \rho |x_q|$, then multiplying the absolute values of the three entries on the right-hand side of \eqref{eq:relation} by the respective $|x_i|$ makes all three comparable to $|x_q x_r|$; we again take zero labelings and set $h_i = -\log |d_i x_i|$.
\item In the remaining case, apply Lemma~\ref{lem:scale}. Taking floors of $A_p, -\log |x_q|, -B_r$, their sum assumes only boundedly many integer values; retain one value and shift the first term so that the sum vanishes. Within each cell, $\log |x_q| = t + O(1)$, so by \eqref{eq:relation} it suffices to take
\[
  h_p = -\log |d_p|, \qquad h_q = -\log |d_q|, \qquad h_r = t - \log |d_r x_r|.
\]
\end{enumerate}
Different absolute values may use different permutations of the three parts. Combine the labelings over all places into vectors indexed by the original vertices, and choose a real linear functional injective on the finite set of occurring values to obtain a single zero-sum real labeling. The full three-part fibers simultaneously refine the fibers at every place, so all $h_i$ apply simultaneously.

\medskip\noindent\textbf{Unifying coefficients inside a dense large cell.}\quad
Write $\Lambda(g) = (\log |g|_v)_v$ over the places considered above. By the conclusions at each place, the combined vectors $H_i$ satisfy
\[
  \Lambda(a_{e,i} / a_{e,j}) = H_i - H_j + O_{K,S}(1).
\]
Orthogonally projecting each $H_i$ onto the real span of $\Lambda(\Gamma)$ preserves the error bound. Fix a basis selected from $\Lambda(\Gamma)$ and round the coordinates to the nearest integers; then $H_i$ can be replaced by $\Lambda(\gamma_i)$ with $\gamma_i \in \Gamma$, increasing the error by only a fixed amount. The map $\Lambda$ on $\Gamma$ pulls back bounded sets to finite sets, because the finite-place bounds allow clearing denominators uniformly, after which the infinite-place bounds restrict all conjugates of an algebraic integer and hence its minimal polynomial.

Consequently, the projective ratios $(a_{e,i} / \gamma_i)_{i \in e}$ take only a fixed finite number of values. Retain the most frequent ratio $(c_1 : c_2 : c_3)$, and replace the vertex vectors in the three parts by $c_j \gamma_i v_i$, so that the vectors sum to zero on every retained edge. The points remain distinct, so projecting to a real line yields an injective zero-sum labeling. Lemma~\ref{lem:add} gives a uniform quadratic lower bound inside each cell, and Lemma~\ref{lem:heavy} together with the reduction following \eqref{eq:cell} yields the conclusion for the entire pattern. Here the fixedness of $K$ and $S$ directly governs the final proportion of retained edges.
\end{proof}

\section{Controlling All Ambient Points by Random Sampling}\label{sec:cut}

Suppose for contradiction that Theorem~\ref{th:local} fails. Along a sequence of configurations with $N \to \infty$, there are at least $d N^2$ lines on each of which we may choose two endpoints and a third distinct point to form an edge. First discard all selected lines containing more than $K$ points of $V$; this loses at most $\binom{N}{2} / \binom{K+1}{2}$ lines, where $K$ is chosen as a sufficiently large constant. Color $V$ independently at random with three colors, and keep only those edges whose two endpoints receive colors $1$ and $2$ and whose third point receives color $3$; in expectation a $2/27$ fraction survives. Fix a good coloring to obtain $\gg_d N^2$ edges with fixed part identities. Unused points of $V$ are still retained. Distinct edges have distinct supporting lines, and only the selected lines are guaranteed to have at most $K$ points of $V$ in total.

\begin{lemma}[Dual localization]\label{lem:trapezoid}
Take any subset of at least $d' N^2$ of these selected lines. For every sufficiently large fixed integer $R$, whenever $N$ is sufficiently large there exist $\gg_{d'} R^2$ of these lines such that all vertices of their chosen triples lie in a union of at most a constant number of convex regions, with the union containing only $O(R)$ points of $V$ in total. The implicit constants are independent of $N$ and $R$.
\end{lemma}
\begin{proof}
Choose generic coordinates in the original affine chart so that all points have distinct horizontal coordinates. Dualize each point $(x,y) \in V$ to the line $t = y - sx$; the selected lines correspond to distinct intersection points $q$, with the number $d_q$ of dual lines passing through $q$ satisfying $d_q \le K$. Choose a generic vertical direction in the dual plane so that no dual line is vertical and all distinct intersection points have distinct horizontal projections. Enclose all intersection points strictly inside a sufficiently large rectangle whose boundary is in general position.

Sample $m = \lfloor N / R \rfloor$ dual lines uniformly without replacement. Form their arrangement inside the rectangle, and from every vertex extend vertical segments upward and downward until meeting the first edge, obtaining $O((m+1)^2)$ open trapezoids (triangles allowed); a concurrency of multiple lines still counts as a single vertex. For any selected point $q$, the probability that the sample contains none of the lines through $q$ is at least $1 - K m / N$. On this event, $q$ does not lie on any vertical wall and therefore belongs to a unique open trapezoid $Q(q)$.

\medskip\noindent\textbf{Backwards analysis.}\quad
Conditioned on the above event, the sample is uniform among the remaining $N - d_q$ lines. Let $X$ denote the number of unsampled lines among them that cross the interior of $Q(q)$. Then
\begin{equation}\label{eq:back}
  \E X \le \frac{4(N - d_q - m)}{m + 1}.
\end{equation}
Sample one additional line and then delete one line uniformly at random. The trapezoid containing $q$ is determined by the two supporting lines directly above and below $q$ together with its left and right termination positions. For each termination position that does not lie on a vertical side of the enclosing rectangle, it suffices to choose one line intersecting the top or bottom supporting line there and terminating that side. Thus at most four sampled lines need to be retained; deleting any other line leaves the original trapezoid unchanged (treating the fixed sides of the rectangle as permanent supporting lines). Even if several lines meet at the same vertex, retaining a single witness that terminates the corresponding side is enough. Equivalently, dividing the lines along the vertical line through $q$ into upper and lower groups, the top edge is the lower envelope of the upper group and the bottom edge is the upper envelope of the lower group; the common interval on which the two current supporting lines remain active is bounded at each end by the tightest single inequality. If the deleted line crosses the interior of the trapezoid formed after deletion, then the trapezoid must have changed; the probability of such a deletion is at most $4 / (m + 1)$. Conversely, sampling $m$ lines and adding one uniformly at random gives the same event with probability $\E X / (N - d_q - m)$, proving \eqref{eq:back}.

Take $R \ge 4 K$. By Markov's inequality, with at least a fixed positive probability $q$ lies inside an open trapezoid whose interior is crossed by at most $K + 16 R$ dual lines in total, including those passing through $q$. By linearity of expectation and averaging, there exists a sample and one such trapezoid $Q$ containing $\gg_{d'} R^2$ selected points $q$.

\medskip\noindent\textbf{Returning to the primal plane.}\quad
Return to the dual coordinates $(s, t)$. The dual line of a primal point $(x, y)$ crosses the interior of $Q$ if and only if
\begin{equation}\label{eq:open}
  \min_{(s,t) \in \overline{Q}} (s x + t) < y < \max_{(s,t) \in \overline{Q}} (s x + t).
\end{equation}
Both endpoints are envelopes of at most four affine functions. Splitting the horizontal axis at their intersection points, taking on each segment the region between the two affine bounds, and retaining the vertical cross-sections at the intersection abscissas yields an absolutely bounded number of convex regions whose union contains precisely those points of $V$ whose dual lines intersect the open trapezoid $Q$. Every counted $q$ lies in the interior, so all three vertices of its triple are included. Had we used the closed trapezoid instead, arbitrarily many unselected lines passing through a vertex of $\overline{Q}$ would have been erroneously counted, which is precisely the phenomenon we needed to avoid.
\end{proof}

\subsection{Ruling out simultaneous three-interval collapse}

For disjoint intervals $I = [a, b]$ and $J = [c, e]$ with $b < c$, define
\[
  \chi(I, J) = \frac{(b - a)(e - c)}{(c - a)(e - b)}.
\]
It is nondecreasing as the intervals enlarge, and invariant under projective chart changes that are finite on both intervals. If three disjoint intervals satisfy $\chi \to 0$ pairwise, then the total number of selected edges taking one vertex from each interval is $o(N^2)$. Indeed, suppose a positive proportion of edges do so; fix a permutation of the three parts, and slightly enlarge the intervals if necessary so that they are nondegenerate.

To see that Proposition~\ref{lem:collapse} applies, follow the interval normalization in \cite[Lemma~7.1]{Sarkar}: map one interior point of each of the three intervals to three equally spaced points on the projective circle, and pass to a subsequence along which the arc endpoints converge. Each arc has length at most two-thirds of the full circle. If two intervals did not contract, then the determinants of their endpoints in unit representatives would stay bounded away from zero, while the denominator factors of the cross-ratio are at most $1$, a contradiction. Choose an affine chart placing the possibly non-contracting interval in the middle and the pole bounded away from all three intervals. Sending the inner endpoints of the two outer intervals to $0$ and $1$ gives the notation of Proposition~\ref{lem:collapse}, with $a, c \to 0$. If $u \to 0$, the fixed interior point in the middle interval keeps $v$ bounded away from $0$, while $\chi = \frac{a}{a + u} \frac{v - u}{v} \to 0$, whence $a / u \to 0$; if $u$ stays bounded away from $0$, then $a / u \to 0$ holds directly. The right end is analogous.

Now fix a sufficiently large $R$, and apply Lemma~\ref{lem:trapezoid} to extract a pattern with $O(R)$ vertices and $\gg R^2$ edges. The sampling is carried out in the original affine chart, while the collapse supplies another sequence of realizations of these patterns. For fixed $R$ there are only finitely many finite part-labeled patterns of this size, so passing to an infinite subsequence fixes the pattern. Proposition~\ref{lem:collapse} then gives $\fmark \gg R^2$, whereas Lemma~\ref{lem:patch} in the original chart gives $\fmark = o(R^2)$. Fixing $R$ first, passing to a subsequence, and finally using the uniformity of the two bounds in $R$ yields a contradiction.

\section{Separating the Three Parts Horizontally and Keeping Background Points}\label{sec:separate}

\begin{lemma}\label{lem:split}
After passing to a subsequence, choosing a projective chart, and retaining $\gg N^2$ edges, one can arrange that every retained edge has one point in each of three fixed compact intervals $I_1 < I_2 < I_3 \subset [0, 1]$ separated by at least $\delta > 0$, with the assignment of parts to intervals fixed.
\end{lemma}
\begin{proof}
This step uses the quantile argument of \cite[Lemma~7.2]{Sarkar}, whose inputs are pair uniqueness and the exclusion at the end of the preceding section. Here we record the quantifiers, especially how to select a single chart valid for many edges simultaneously.

Sort all points by their original horizontal coordinate. Place mass $1 / N^2$ at $(i, j, l) / N$ for each selected triple with ranks $i < j < l$. Along a subsequence we obtain a nonzero weak limit $\tau$ whose two-coordinate marginals are each dominated by two-dimensional Lebesgue measure, because every pair is used at most once. Write $Q_N(s)$ for the $\lceil N s \rceil$-th horizontal coordinate. Pass to a further subsequence so that all ratios of positive rational quantile differences converge in the extended reals. For $\tau$-almost every triple in the support, there must exist two of its ranks $p < q$ such that any two disjoint rational neighborhoods enclosing $p$ and $q$ cut out horizontal intervals with a positive limiting cross-ratio; otherwise we could shrink all three neighborhoods simultaneously so that all three pairwise cross-ratios tend to $0$, giving a rank box of positive mass and contradicting the preceding section.

Choose a rational $t$ strictly between $p$ and $q$, and set $D_N(s) = |Q_N(s) - Q_N(t)|$. Partition the rationals $s \ne t$ into equivalence classes according to whether the limiting ratio of $D_N$ lies in $(0, \infty)$, embed the classes monotonically into $(0, 1)$ by their asymptotic order, and extend monotonically on each side of $t$ to real-valued functions. We may simultaneously avoid the countably many discontinuities of all these functions. If $a < p < c < t < b < q < e$, then a positive lower bound on the cross-ratio forces $D_N(a) \gg D_N(b)$ and $D_N(e) \gg D_N(c)$. Shrinking the rational neighborhoods shows that $p$ and $q$ take the same value under the two monotone functions. By marginal domination, almost everywhere such an equality can occur only at a common atom of the two monotone functions. Omitting the endpoints of constant intervals, we may therefore pick four rational endpoints for which all four distances $D_N$ are comparable.

Normalize the horizontal coordinates of the two outermost of these quantiles to $0$ and $1$. For every such rational normalization, extend the limiting values of rational quantiles to an extended-real-valued monotone function, again avoiding its discontinuities and the endpoints of its constant intervals. The values at $p$ and $q$ are finite and separated, and neither lies in the interior of a constant interval (otherwise shrinking a rational neighborhood inside that interval would force the cross-ratio to tend to $0$). Hence the limiting value at the third rank is distinct from both of these values (possibly infinite). In a projective chart finite near all three values, continuity yields three fixed disjoint rank neighborhoods whose images for all sufficiently large $N$ lie in three disjoint compact intervals. This rank box still has positive mass. Rescaling affinely and retaining one of the at most six part permutations completes the proof.
\end{proof}

\medskip\noindent\textbf{Which points remain in the scan.}\quad
Apply the global chart change $x' = (a x + b) / (c x + d)$, $y' = y / (c x + d)$, shifting the pole slightly if necessary to avoid all ambient points. Leave a margin to enlarge $[0, 1]$ and rescale back so that the three selected intervals lie in its interior. Discard only the points with $x' \notin [0, 1]$; all remaining points of $V$ participate in the scan, including points lying between the three intervals and points incident to no selected edge. There remain $\gg N^2$ selected edges. We omit the primes henceforth. If we find inside $0 \le x \le 1$ in this chart a convex strip containing only $O(R)$ scanned points, then after splitting according to the sign of the inverse denominator, each piece in the original chart likewise contains at most $O(R)$ ambient points.

\section{Constructing a Stationary Process Using All Background Points}\label{sec:scan}

Using the rank coordinates of \cite[Section~8]{Sarkar}, the position of a line is determined by the number of points below it together with the sum of their horizontal coordinates. The difference from the original hypothesis of \cite{Sarkar} is that an arbitrary unselected pair line may contain unboundedly many points. Below we separate the data used to construct the scan diagram from the realizations of the exact edges.

\subsection{Perturbing only when drawing the scan diagram}

Throughout, $N$ still denotes the original total number of points. After passing from the original chart to the chart of Section~\ref{sec:separate}, we refer to the unperturbed data in this chart as the \emph{exact data}. We ensure that all horizontal coordinates are distinct; choosing a generic direction guarantees this already before the chart change.

\begin{lemma}[Preserving markers of selected lines]\label{lem:perturb}
There exists an arbitrarily small perturbation of the vertical coordinates $\widetilde{y}_i = y_i + \epsilon_i$ such that no three perturbed points are collinear, together with an assignment of a marker to every pair of points, satisfying the following three properties (where $e_i = (1, x_i)$):
\begin{enumerate}
\item For every selected triple, its three pairs receive the same marker. The marker of every pair lies at distance $O(K)$ from its parallelogram in the perturbed scan.
\item For the marker of a selected triple, one may use the original exact line as a cutting line: the strictly lower weighted prefix sum of this line over the perturbed point set differs from the piecewise-affine scan function evaluated at the marker by at most $O(K \|f\|_\infty)$, where each point carries weight $f(x_i)$. For all other pairs, using the perturbed pair line satisfies the same error bound.
\item Letting $\sigma_N$ denote the minimum positive distance between the coefficient vectors $(a, b)$ of distinct original selected lines written as $y = a + b x$, we may simultaneously require that the change in the coefficient vector of every pair line as well as every $|\epsilon_i|$ be smaller than $\min(1, \sigma_N) / N$.
\end{enumerate}
\end{lemma}
\begin{proof}
For fixed $N$, the coefficients of all pair lines are continuous functions of the vertical coordinates. For each selected line and each of its three designated pairs, require that every point originally not on that line remains on the same side of the perturbed pair line and also keeps its side relative to the original line. These are finitely many strict inequalities; avoiding in addition the finitely many hyperplanes of collinear triples allows all three smallness requirements to be satisfied simultaneously.

Order the points in increasing order of $\widetilde{y}_i - s x_i$; as $s$ increases, adjacent points swap. Along a path, the $i$-th point contributes the vector $e_i$. Each swap produces a parallelogram, and these parallelograms have disjoint interiors and tile the zonotope $\sum_i [0, e_i]$. For an ordinary undesignated pair, take as its marker the sum of $e_i$ over all points strictly below the swap, namely the initial vertex of its tile. For a selected edge, place all three markers at
\[
  q_\ell = \sum_{y_i < a + b x_i} e_i,
\]
using the original points and the original line. The prefix of each corresponding tile differs from $q_\ell$ by at most the at most $K$ points lying on the original line. The points strictly below the original line still form a prefix of the perturbed order at slope $b$, because the perturbation can be chosen smaller than all nonzero residuals; hence $q_\ell$ is also a path vertex. No pair is designated by two distinct selected lines. The prefix function $F_f$ defined below takes at $q_\ell$ the weighted sum of that original prefix, which differs from the true prefix of the perturbed point set strictly below the original line only by terms originally on the line. This gives the stated estimate.
\end{proof}

\subsection{Functions, tiles, and the limit}

Let $Z_N = \sum_i [0, e_i]$ denote the zonotope above. Its area is $\sum_{x_i < x_j} (x_j - x_i) \asymp N^2$, with the lower bound coming from pairs separated by $\delta$ in the selected triples, and its perimeter is $O(N)$. Along every path, each vertex carries the $f$-weighted prefix sum, extended affinely across each parallelogram to define a continuous function $F_f$. This definition is consistent because at any fixed step number along a path, each change of prefix strictly increases the second coordinate. On a tile formed by points with horizontal coordinates $x < x'$, the gradient is
\begin{equation}\label{eq:grad}
  \nabla F_f = \frac{(x' f(x) - x f(x'),\ f(x') - f(x))}{x' - x}.
\end{equation}
Thus whenever $f$ is Lipschitz, $\|\nabla F_f\|$ is bounded solely in terms of $\|f\|_\infty + \operatorname{Lip} f$, independently of the minimum spacing. For any position $z$, we allow as a \emph{permissible cutting line} the perturbed pair line of any tile containing $z$, and at a marker we also allow the cutting line associated with that marker (with selected edges allowed to use their exact lines). Then
\begin{equation}\label{eq:counts}
  \left| F_f(z) - \sum_{\widetilde{y}_i < a + b x_i} f(x_i) \right| \ll_K \|f\|_\infty,
\end{equation}
where $y = a + b x$ is a permissible cutting line. This bound is stated first on the untranslated zonotope; taking differences below is unaffected by shifting by a constant.

Sample a point uniformly at random in $Z_N$ and translate it to the origin, subtracting from $F_f$ its value at the new origin. Simultaneously record all piecewise-linear functions $f$ with rational breakpoints and rational values, including $1$ and $x$. Record every pair marker $z_{ij}$, the selected edges together with their incidence to their three pairs, and attach independent continuous random identifiers to vertices and events, preserving vertex roles, horizontal coordinates, the slope ordering of cross-part incidences, and discrete equality relations. Here \emph{cross-part} refers to distinct designated parts among the three intervals, with equal slopes refined by a fixed tie-breaking order; for orderings it suffices to record the restrictions to each finite box. The signs of nonzero differences between exact slopes and perturbed slopes can be preserved by taking the perturbation sufficiently small. The three pairs of every selected edge always share the same location.

\medskip\noindent\textbf{Tightness and intensity.}\quad
There are $O(N^2)$ pairs, so the expected number of markers in any fixed box is uniformly bounded. If the horizontal separation is at least $\epsilon$, each tile has area at least $\epsilon$ and lies at distance $O_K(1)$ from its marker, giving a deterministic upper bound on the number of such markers in any fixed box. In particular, the number of selected edges in any fixed box is uniformly bounded, and at most $O_{K,\delta}(N)$ selected edges lie within a fixed distance of the boundary of $Z_N$. Thus the total selected-edge intensity remains positive in the limit. For closely spaced pairs we use only the expectation bound, allowing equal horizontal coordinates to appear in the limit.

Take a joint local weak limit over an increasing sequence of bounded boxes and the countable family of functions above. Under bounded counts there are only finitely many discrete structures, positions and identifiers lie in compact spaces, and the function family is locally equicontinuous by \eqref{eq:grad}. One can encode the limit via finite marked configurations on bounded boxes together with restriction maps, choosing boxes whose boundaries have zero mass in the limit. Retaining discrete equality relations prevents colocated events from being erroneously merged. Any fixed translation changes the sampling region by relative area $o(1)$, so the limit is stationary, with functions recentered to zero at the origin after translation. By Skorokhod representation, couple the sequence on a common probability space so that almost surely, in every fixed box, the discrete pattern eventually becomes constant, positions and horizontal coordinates converge, the functions converge locally uniformly, and the distance from the origin to the boundary tends to infinity. One may reconstruct the exact finite configuration from its conditional distribution given the recorded data. Finally, condition on the ergodic decomposition of the limiting process under translations, and select a typical ergodic component with positive selected-edge intensity. All subsequent finite subsequences for an individual sample are taken within this coupling.

\medskip\noindent\textbf{Convention on ergodic averages.}\quad
\emph{Intensity} means expected count per unit area, or the corresponding measure in the marked case. We apply the spatial ergodic theorem along rectangular dilations $R = 2^j \to \infty$. Point counts may first be smoothed over unit boxes and then sandwiched between slightly larger and slightly smaller boxes; finite expectation suffices. Below, we simultaneously take the full-measure event for countably many collections of markers and test functions.

\section{Recovering Cutting Lines from Rank Coordinates and Obtaining the Local Bound}\label{sec:recover}

We first explain how to retain arbitrarily many background points in the recovery argument of \cite{Sarkar}. Throughout, $R$ runs over powers of $2$, $\cutbox_R = [-R, R]^2$, and $\FF_R$ denotes the set of selected edges whose rank positions lie in $\cutbox_R$, excluding all other pairs. Below we always fix $R$ first and let $N \to \infty$ within the coupling, and then let $R \to \infty$.

\subsection{Three comparison directions from the determinant}

In a typical ergodic component, the limiting functions satisfy locally uniformly
\[
  F_f(R z) / R \longrightarrow G_f \cdot z.
\]
Indeed, stationary bounded gradients converge weakly after rescaling (when integrated over rectangles) to their mean; equicontinuity implies that every locally uniform limit has this constant gradient, and vanishing at the origin fixes the constant. Let $\Pi$ denote the pair-intensity measure ordered by $x \le x'$ (including equality), and let $\mathcal{T}$ denote the selected-edge intensity on triples of horizontal coordinates. Then
\begin{equation}\label{eq:det}
  \det(G_f, G_g) = \int \big( f(x) g(x') - f(x') g(x) \big) \dd \Pi.
\end{equation}
To prove this, \eqref{eq:grad} shows that the oriented area of each tile under the map $(F_f, F_g)$ is precisely the integrand. The integral over a square equals the boundary integral $\oint F_f \dd F_g$; counting by markers rather than whole tiles affects only a boundary strip of fixed width, losing $O_{f,g,K}(R)$. This is estimated by tile areas and does not use any deterministic upper bound on the number of closely spaced pairs. For fixed $R$ it passes to the limit via the local coupling, and dividing by the area gives the ergodic average. Both passages of the boundary integral are justified by uniform convergence, uniform boundedness of variation along the sides, and integration by parts.

Taking $g = x$ and $g = 1$, since $G_1 = (1, 0)$ and $G_x = (0, 1)$, we obtain a finite vector-valued measure $D$ such that $G_f = \int f \dd D$. Testing against products with disjoint supports reduces \eqref{eq:det} to
\[
  \mathrm{d}\Pi(x, x') = \det(\mathrm{d}D(x), \mathrm{d}D(x')) \qquad (x < x').
\]
Write $D = g \rho$, where $\rho$ is the total variation measure and $g$ is a unit-vector density. Select a triple of horizontal coordinates $X_1 < X_2 < X_3$ according to the normalized measure $\mathcal{T}$. Its two-coordinate marginals are dominated by $\Pi$. We may therefore fix a triple such that $(X_i, g_i)$ lies in the support of the graph measure of $g$ with respect to $\rho$ and $\det(g_i, g_j) > 0$ for $i < j$, where $g_i = g(X_i)$. Such a choice may be fixed once and for all within the ergodic component.

Write $g_2 = \alpha g_1 + \beta g_3$ with $\alpha, \beta > 0$, and define invertible linear coordinates $w = w(u, v)$ by $\alpha g_1 \cdot w = u$ and $\beta g_3 \cdot w = v$. Whenever $g_i \cdot (z' - z) > 0$, every neighborhood of $X_i$ admits a nonnegative piecewise-linear test function $f$ with $G_f \cdot (z' - z) > 0$; here we use the differentiation property at points of the graph support, taking each $X_i$ simultaneously to be a differentiation point of $g$ with respect to $\rho$. By \eqref{eq:counts}, for $R$ sufficiently large and then $N$ sufficiently large, any cutting line at $R z'$ lies strictly above any cutting line at $R z$ somewhere in that neighborhood. The same holds for sequences converging to those two positions.

\subsection{Coordinate recovery and choice of scale}

Subtract a single fixed central cutting line from all permissible cutting lines, leaving affine functions $\ell$. Set $\theta = (X_2 - X_1) / (X_3 - X_1)$, and at $R w(u, v)$ define
\[
  P = (1 - \theta) \ell(X_1), \qquad Q = \theta \ell(X_3), \qquad P + Q = \ell(X_2).
\]
The three strict limiting orders in $u$, $v$, and $u + v$ yield approximate orders in $P$, $Q$, and $P + Q$ respectively. Specifically, when $u$ strictly increases we have $\Delta P \ge -o(1)(|\Delta P| + |\Delta Q|)$, and analogously for the other two, because strict order holds at some point within $\epsilon$ of the corresponding $X_i$, and linear interpolation back to $X_i$ incurs an error of at most $O_\delta(\epsilon)(|\Delta P| + |\Delta Q|)$.

Define $D_{N,R}$ to be $\max(|P|, |Q|)$ for a cutting line chosen by a fixed rule at $(u, v) = (1, 1)$. A multivalued version of \cite[Lemma~8.2]{Sarkar} shows that $D_{N,R} > 0$ and that for every fixed $T$,
\begin{equation}\label{eq:rec}
  \lim_{R \to \infty} \limsup_{N \to \infty}
  \ \sup_{\substack{|z| \le T \\ \text{permissible } \ell \text{ at } R z}}
  \left\| \frac{\coef(\ell)}{D_{N,R}} - A^{-1} z \right\| = 0,
\end{equation}
where $A^{-1} w(u, v) = (a, b)$ is the solution of $(1 - \theta)(a + b X_1) = u$ and $\theta(a + b X_3) = v$. If the double limit failed, we could first pick a failing sequence $R_j$ and then $N_j$ sufficiently large so that the first $j$ test functions agree with their limits within $R_j / j$ on radius $j R_j$ while preserving the failure; the order comparisons of the previous paragraph then hold along this diagonal sequence.

\medskip\noindent\textbf{Justification of the multivalued order lemma.}\quad
On a closed disk containing the origin and $(1, 1)$ in its interior, first divide all values by the supremum of their maximum norms. This supremum is nonzero because there is a strict comparison between the central cutting line and the cutting line at $(1, 1)$. Pass to limits on a countable dense set of positions, simultaneously extracting a sequence approaching the supremum and any candidate bad sequence. Squeezing via the three order relations yields $p(u)$, $q(v)$, and $s(u + v)$ at the continuity points of the respective monotone functions. A monotone function has at most countably many jumps, so $p(u) + q(v) = s(u + v)$ almost everywhere in the interior of the disk. Taking the mixed distributional derivative gives $s'' = 0$, so all three functions are affine with the same slope. Squeezing extends this to all interior points, and the origin forces zero intercept. At the boundary, at most one of the three coordinates attains an extremum, so the other two still enjoy two-sided squeezing. The sequence approaching the supremum forces the slope to be strictly positive. Renormalizing at $(1, 1)$ then gives the identity map, ruling out every bad sequence.

Comparing the same position $2 R w(1, 1)$ at consecutive scales gives $D_{N,2R} / D_{N,R} = 2 + o(1)$, with the error taken in the same order of limits as \eqref{eq:rec}. Fix a sufficiently large initial scale $R_0$ so that at every subsequent fixed scale $R$, for all sufficiently large $N$, this ratio lies in $[3/2, 5/2]$. By positive intensity and the ergodic average, we may ensure that $\cutbox_{R_0}$ contains at least two distinct selected edges. Their exact cutting lines are both permissible in \eqref{eq:rec}, whence
\begin{equation}\label{eq:sigma}
  \sigma_N \ll D_{N,R_0}, \qquad
  \frac{\max_i |\epsilon_i|}{D_{N,R_0}} \ll \frac{1}{N},
\end{equation}
where the implicit constants may depend on the sample. This resolves a scaling issue: a perturbation that is small in absolute terms could become large after vertical rescaling, and \eqref{eq:sigma} is what guarantees that it remains negligible.

\subsection{Counting all points simultaneously via a sandwiched height strip}

After subtracting the central cutting line and dividing by $D_{N,R}$, denote the rescaled height by $y^*$. For fixed $T$, take cutting lines at the rank positions $R A(\pm (2T + 2), 0)$. By \eqref{eq:rec}, they sandwich $[-T - 1, T + 1]$ everywhere on $[0, 1]$, while by the first coordinate and \eqref{eq:counts} their strict prefixes differ by $O_T(R)$ points. Using the margin left by \eqref{eq:sigma}, we obtain
\begin{equation}\label{eq:strip}
  \#\{i \text{ an exact scanned point} : |y_i^*| \le T\} \ll_T R.
\end{equation}
Conversely, the marker of any pair line whose normalized coefficients are bounded lies within $O_T(R)$ of the origin. More precisely, taking wider sandwiching lines, the strict prefixes are nested by inclusion; both outer prefix vectors lie at distance $O_T(R)$ from the rank center, the intermediate vector differs from them by at most $O_T(R)$ steps of bounded length, and we add the $O(K)$ marker error. The coefficient perturbations of all pair lines also satisfy the smallness bound of \eqref{eq:sigma}.

For fixed large $R$, all vertices of $\FF_R$ appear in the finite diagrams on the corresponding edges inside $\cutbox_{2R}$. By \eqref{eq:rec}, the normalized coefficients of the exact selected lines are bounded, so all of their vertices lie in a fixed-width strip of the form \eqref{eq:strip}. This strip is convex in the new coordinates. By the rule at the end of Section~\ref{sec:separate}, splitting it according to the sign of the inverse denominator produces at most two convex regions in the original chart. Applying Lemma~\ref{lem:patch} gives
\begin{equation}\label{eq:smalllimit}
  \fmark(\FF_R) \le C_\omega \psi(\lceil C_\omega R \rceil)^2 = o_\omega(R^2)
  \qquad \text{almost surely},
\end{equation}
where $C_\omega$ depends only on the sample and the fixed parameters. Here we use the exact realization in the original chart, never claiming that perturbed triples are collinear and never treating limiting coordinates as a point set in the original plane. Bound \eqref{eq:smalllimit} directly replaces the global multi-window estimate of \cite[Section~8.4]{Sarkar}.

\subsection{Height witnesses and atomlessness of two-coordinate marginals}

On each sample, pass to a diagonal subsequence along which $D_{N,R} / D_{N,R_0} \to D_R$, with $D_R \to \infty$ and $D_{2R} / D_R \to 2$. Every label appearing in a selected edge lies on a permissible cutting line in some fixed large box, so its height measured in units of $D_{N,R_0}$ is bounded. Passing to limits coordinatewise yields limiting heights $h_i$. (If a measurable selection is desired, one may bisect successively in the compactified product of countably many coordinates, choosing the first nested box containing infinitely many terms and then extracting increasing indices.) These heights need not be stationary; exact triples still satisfy the collinearity equations.

Retain only the labels appearing in selected edges together with their pairs having distinct horizontal coordinates. For any two fixed such labels, their limiting horizontal coordinates are distinct, so the line joining them has finite coefficients at some fixed large scale. By the converse to the sandwiching bound, the corresponding pair marker lies in a finite box and is therefore recorded. For any fixed $T$, passing to the limit via a finite list and a slightly larger constant yields Property~(i) of \cite[Section~8]{Sarkar}. Specifically,
\begin{equation}\label{eq:chart}
  \begin{gathered}
    \#\{i : |h_i| \le T D_R\} = O_T(R), \\
    (a_{ij}, b_{ij}) = A^{-1} z_{ij} / R + o(1)
    \qquad \text{uniformly for } |z_{ij}| \le T R,
  \end{gathered}
\end{equation}
where $(a_{ij}, b_{ij})$ are the intercept and slope of the pair line at heights $h_i / D_R$. Conversely, boundedness of the coefficients implies $|z_{ij}| = O(R)$. Uniformity comes from the fact that \eqref{eq:rec} already takes the supremum over the entire finite box, and the converse uses the same constant for every finite list. The original incidence order is preserved.

If any two-coordinate horizontal marginal of the selected-edge intensity had an atom, then the ergodic average would produce $\gg R^2$ edges having two fixed horizontal coordinates and third coordinate lying in another separated interval. Applying a one-dimensional projective chart change sending the two fixed values to $0$ and $1$ while placing the third interval strictly between them, the exact finite patterns from the original coupling provide for each fixed $R$ a sequence of realizations as required by Proposition~\ref{lem:bare}. By \eqref{eq:chart} only $O(R)$ labels are used, so $\fmark(\FF_R) \gg R^2$, contradicting \eqref{eq:smalllimit}. This establishes Property~(iii) of \cite{Sarkar}. Single-coordinate marginals may still have atoms.

\section{Uniform Height Distribution and Positive Degree}\label{sec:thin}

We adopt the three stationarity conditions of \cite{Sarkar}. We already have coordinate recovery~(i) and absence of double atoms~(iii). In this section we show that, after deleting a subset of labels, we also obtain positive degree in slope intervals~(ii). Henceforth $i$ indexes labels, $y_i = h_i / D_R$ is used only at the stated scale, and $\lambda = |\det A|$. Every pair of labels with distinct $x$-coordinates has a rank position, and the local counts are finite. If we count only pairs with $x_j - x_i \ge \zeta > 0$, then we have the stronger deterministic bound
\begin{equation}\label{eq:area}
   \#\{(i,j) : z_{ij} \in z + \cutbox_L,\ x_j - x_i \ge \zeta\}
   \ll_{K,\zeta} (1 + L)^2
   \qquad (z \in \R^2).
\end{equation}
This follows from the fact that each tile in the finite diagram has area at least $\zeta / 2$; one passes to the limit first on slightly larger rational boxes. Deleting labels, adding marks, or passing to an ergodic component preserves this bound.

\subsection{Stationarily marked points and pairs}
Include $x_i$ in any jointly stationary ergodic compact-space mark $U_i$. There exists a finite measure $\mu$, assigning positive mass to each of the three parts, such that almost surely we have the local weak convergence
\begin{align}
 R^{-1} \sum_i \delta_{(U_i,y_i)} &\longrightarrow \mu(dU)\,dy,\label{eq:emp}\\
 d\Pi_U(U,U') &= \lambda^{-1}(x' - x)\,d\mu(U)\,d\mu(U')
   \qquad (x < x').\label{eq:pair}
\end{align}
This is \cite[Lemma~8.1]{Sarkar}. The proof is short. Let $\rho$ be any local weak accumulation point of the left-hand side of \eqref{eq:emp}. For compactly supported test functions bounded away from $x' - x = 0$, the pair coefficients and height variables can be substituted for each other in both directions by \eqref{eq:chart}. Scaling rank positions by $R$ and dividing pair counts by $R^2$, the ergodic average yields intensity times area. Since all pairs with distinct $x$-coordinates are retained, on $x < x'$ we obtain
\[
  \rho \otimes \rho = \lambda\,d\Pi_U\,da\,db
    = \frac{\lambda}{x' - x}\,d\Pi_U\,dy\,dy',
  \qquad y = a + bx,\quad y' = a + bx'.
\]
Each product between two distinct parts is nonzero. Integrating over the height of another part on a unit interval shows that each part has a Lebesgue factor in the height direction. The total masses of the three parts are uniquely determined by their three pairwise products, and the mark restrictions are then uniquely determined as well. Hence no subsequence need be extracted. If $A$ was previously allowed to depend on the sample, one may fix the same triple of directions for a given ergodic component in Section~\ref{sec:recover}, so that $A$ is fixed on that component.

\subsection{Deleting low-frequency labels}
For the surviving labels, we require that for every bounded nonempty rational open interval $J$ and every fixed $T > 0$,
\begin{equation}\label{eq:degree}
  \#\{e \ni i : \text{the normalized slope of } e \text{ lies in } J\} \gg_{J,T} R
  \quad \text{for all but } o(R) \text{ labels with } |y_i| \le T.
\end{equation}
We also require every fixed label to satisfy the corresponding conclusion eventually. Here we take $T > 0$, so every fixed height eventually falls within this range.

Following \cite[Section~8.5]{Sarkar}, we first treat each end of every cross-part pair as an ordered incidence, ordered by the slope at that endpoint, breaking ties in the limit using the retained order. For any label with $|y_i| \le T$, the incidences falling in $J$ number $\asymp_{T,J} R$ and have positions inside an $O_{T,J}(R)$ box. The upper bound follows from \eqref{eq:chart}, and the lower bound from \eqref{eq:emp}, because for any $x$-coordinate in another part the corresponding partner height interval has length at least $\delta |J|$. If the lower bound failed to be uniform, extracting a convergent subsequence of violating pairs $(x_i, y_i)$ and testing against a slightly smaller open set inside the limiting interval yields a contradiction. Hence the incidence list of a fixed point is locally finite and infinite in both directions.

Let $I$ be the intensity of ordered incidences. We use the Palm probability, defined by recentering the origin at the position of each incidence in the unit square, taking the expectation of the sum of test values, and dividing by $I$. Moving to the next entry along the list of the same base vertex and recentering the origin is a measure-preserving transformation: every entry has a unique predecessor and successor, and grouping by the integer unit squares of the source and target, stationarity makes the expected outgoing mass equal the expected incoming mass. Even when two entries coincide in position, they retain their distinct identities.

At each vertex of each selected edge, mark only that one of its two incidences whose partner has the smaller $x$-coordinate. By Birkhoff's ergodic theorem, the forward and backward mark frequencies along the original list share the same limit, equal to the conditional expectation given the successor-invariant $\sigma$-algebra. A Palm-null event has zero expected count in every integer unit square, so the conclusion holds simultaneously for all incidences almost surely.

Delete all labels whose frequency is less than $\epsilon$, together with their incident edges, while keeping the original lists, erasing the marks of lost edges, and iterating. Every edge lost in a given round loses at least one mark belonging to a base vertex newly deleted in that round; since the event of being newly deleted is invariant along the list, the intensity of edges lost in that round is at most $\epsilon$ times the intensity of newly deleted incidences. Hence the total loss of intensity is at most $\epsilon I$. Taking $\epsilon$ sufficiently small leaves positive intensity. Conditional monotone convergence shows that the final frequency along every surviving list is at least $\epsilon$.

Call an incidence of a surviving base vertex \emph{exceptional} if, starting from it in either direction, there is a prefix of length at least $m$ whose mark frequency deviates from its limit by more than $\epsilon / 2$. The intensity of exceptional incidences tends to $0$ as $m \to \infty$. For $m = \lfloor\sqrt{R}\rfloor$, the total number of exceptional incidences in an $O(R)$ box is $o(R^2)$, as seen by applying the ergodic upper bound for a fixed $m_0$ and then letting $m_0 \to \infty$. The segment of a list falling in $J$ has $\gg R$ entries. If at least one entry is non-exceptional, counting outward in both directions loses at most $O(\sqrt{R})$ short-tail entries and still leaves $\gg R$ marks. Only $o(R)$ lists can consist entirely of exceptional entries. For a fixed base vertex, starting from a fixed entry, the indices of both ends of the $J$-segment are $O(R)$; taking the difference of the two frequency limits yields an error of $o(R)$. Thus \eqref{eq:degree} holds. Retaining all pairs with distinct $x$-coordinates and all surviving edges among the surviving labels, \eqref{eq:smalllimit} continues to hold by monotonicity.

\section{Projective Rigidity on Finite Windows}\label{sec:rigid}

\begin{remark}
This section states the rigidity input needed for the proof. The conclusion corresponds to \cite[Theorem~9.5 and Proposition~9.6]{Sarkar}. One may take this input as a standalone hypothesis when reading the subsequent sections. Below we also provide a derivation under \eqref{eq:area}, using uniform approximation on small windows and double averaging to handle velocity fields chosen a posteriori, so that this recent preprint method can be checked step by step.
\end{remark}

\subsection{Scalar lifts and windows}
For a triple with $x_i < x_j < x_l$, the scalar lift equation is
\begin{equation}\label{eq:lift}
 u_j = (1 - \theta) u_i + \theta u_l, \qquad
 \theta = \frac{x_j - x_i}{x_l - x_i}.
\end{equation}
Both coefficients are at least $\delta$. Let $\mathcal K$ be the space of all bounded solutions; it contains $1$ and $x$. The height $h$ is also a solution, though possibly unbounded. Fix $0 < \eta < \delta / 100$, and take the window to consist of $|y_i| \le 1$ in the two outer parts and $|y_i| \le 1 - \eta$ in the middle part. Removing $o(R)$ exceptional labels by \eqref{eq:degree} yields $W_R$, into which every fixed label eventually enters. Every retained label has $\gg R$ edges lying entirely in $W_R$ within each of two bounded slope intervals separated by a fixed distance, for the following reasons:
\begin{itemize}
\item For an outer-part point with $|y_i| \ge 1/2$, take two small rational intervals of absolute values in $(1/8, 1/4)$, with sign oriented inward. Both partners have height strictly smaller in absolute value by at least $\delta / 8$. In particular, when $|y_i| \ge 1 - 3\eta$, both partners lie in $|y| \le 1 - 2\eta$.
\item For the remaining outer-part points and all middle-part points, take two separated small intervals in $(0, \eta / 2)$; the partners remain inside their respective windows. Each deleted point causes a given label to lose at most one edge.
\end{itemize}

Normalize the columns of the matrix of lift equations in the window to unit length. Each column originally had $\gg R$ entries of absolute value at least $\delta$, and any two columns meet in at most one row. There are $O(R)$ columns, so the squared Frobenius norm of the difference between the Gram matrix and the identity is $O(1)$; hence the nullspace has bounded dimension. Any finite set of linearly independent global solutions already witnesses independence on some finite table of labels, so $\dim \mathcal K < \infty$.

Indicator functions of connected components of selected edges belong to $\mathcal K$, so there are finitely many connected components. Mark one component uniformly at random, pass to a jointly ergodic component, and retain only that connected component. The projection to the original process still has the original ergodic law, because the average of the conditional stationary laws is an extreme point. The chosen component is nonempty, has positive edge intensity, and inherits the three stationarity properties, \eqref{eq:area}, and \eqref{eq:smalllimit}. On this component write $s = \dim \mathcal K \ge 2$. Neither the base marks nor any subsequent stationary choices depend on the height origin.

\medskip\noindent\textbf{A measurable stationary basis.}\ Draw $s - 2$ solutions independently from the supremum unit ball of $\mathcal K$ according to normalized volume, forming a basis together with $1, x$; denote the value vector at each point by $U_i = (1, x_i, \dots) \in \R^s$. The unit ball is compact in the coordinate product space, and its projection onto any finite set of coordinates is the decreasing intersection of the compact convex projections obtained from finite truncations of the equations. Define volume via the first full-rank coordinate projection in a measurable enumeration; changing coordinates multiplies volume only by a constant, so after normalization the measure is independent of the enumeration. The probability of drawing a linearly dependent tuple is zero. Pass again to a typical ergodic component carrying this mark, denote its measure from \eqref{eq:emp} by $\mu$, and set $\mathcal S = \supp \mu$.

Every label lies in $\mathcal S$, since it participates in cross-part pairs and \eqref{eq:pair} rules out null sets. The set $\mathcal S$ spans $\R^s$, as otherwise the independence of the basis would be violated. Deleting the countably many atoms of the $x$-coordinate marginal, the support of the remaining measure $\mu_*$ also spans $\R^s$. Indeed, every selected edge almost surely has at least two labels from this support, since otherwise a pair of $x$-coordinates would lie among countably many atom pairs, contradicting~(iii) or \eqref{eq:pair}; the third vector is then determined by \eqref{eq:lift}.

\medskip\noindent\textbf{Identities of fixed degree.}\ For any fixed degree, the polynomial identities satisfied by $(U_i, h_i)$ on sufficiently large windows $W_R$ are precisely those holding on $\mathcal S \times \R$. Replacing $h_i$ first by $y_i$, \eqref{eq:emp} implies that the normalized Gram matrix of the monomials converges, since boundary heights have zero measure and only $o(R)$ labels are deleted. Any polynomial in the limiting kernel vanishes on an open height interval for almost every $U$, hence at all heights, and by continuity on all of $\mathcal S \times \R$. Such polynomials already lie in the kernel on each individual window, and the limit is positive definite on a fixed complementary subspace, so no extra kernel arises. Rescaling the height does not change this statement. Consequently, the coefficients of an identity may be chosen after seeing the window.

\begin{proposition}[Rigidity input]\label{prop:rigidity}
In the connected component above, set $V_i = (U_i, h_i) \in \R^{s+1}$. Almost surely, every sufficiently large window $W_R$ simultaneously satisfies:
\begin{enumerate}
\item The vectors $V_i$ span $\R^{s+1}$. Every velocity preserving the collinearity of all selected triples in the window to first order is of the form $L V_i + t_i V_i$, where $L$ is a single linear operator and $t_i \in \R$ are individual scalars.
\item Any linear operator preserving the one-dimensional subspace spanned by every point in the window must be a scalar multiple of the identity. Every scalar lift on the window is a linear form in $V_i$, and restriction from the space of global solutions to the window is an isomorphism.
\end{enumerate}
\end{proposition}
Here ``to first order'' means that the derivatives of all $3 \times 3$ minors of the three-column matrix vanish. The next two sections give the derivation. Readers interested only in the finite reduction may proceed directly to Section~\ref{sec:types}.

\section{Double Averaging Independent of the Choice of Velocity Field}\label{sec:averaging}

This section addresses the need for a posteriori markings in \cite[Lemma~9.1 and Proposition~9.3]{Sarkar}. Here we do not construct a second infinite stationary process carrying velocities. Instead, we first approximate all velocities on fixed small windows, and then take a spatial average solely over pairs without velocities. The key input is \eqref{eq:area}, which gives a deterministic upper bound for pairs whose $x$-separation is bounded away from zero.

\subsection{Uniformity of local approximation}
Let $\mathcal V_L(z)$ denote the set of labels appearing in pairs with distinct $x$-coordinates in $z + \cutbox_L$, and let $\mathcal E_L(z)$ denote the selected edges counted by position in $z + \cutbox_L$. Both are almost surely finite. Fix $B > 0$. For any fixed $L \ge 1$ and $\epsilon > 0$, there exists a constant $C = C(B, \mu)$ such that the following event has probability tending to $1$ as the integer $M \to \infty$:
\begin{quote}\small
For every real tuple $(u_i)_{i \in \mathcal V_M(0)}$ satisfying $|u_i| \le B$ such that every lift equation in $\mathcal E_M(0)$ holds with absolute error at most $1/M$, there exists $c \in \R^s$ with $\|c\| \le C$ such that $\max_{i \in \mathcal V_L(0)} |u_i - c \cdot U_i| \le \epsilon$.
\end{quote}
Indeed, every global bounded exact lift is of the form $c \cdot U_i$. If its absolute value is at most $B$, then by \eqref{eq:emp},
\[
  c^\top \left(\int U U^\top \,d\mu\right) c \le B^2 \mu(\mathcal S).
\]
The matrix in the middle is positive definite, so $C$ can be fixed on the entire ergodic component. If there were infinitely many counterexamples on a good sample, extracting a pointwise convergent subsequence on the countable set of labels would yield a global bounded exact lift, with uniform convergence on the finite set $\mathcal V_L(0)$, a contradiction. The event is measurable because checking each box involves only continuous constraints on finitely many real variables. The bad event in this step does not depend on any velocity chosen afterward.

\subsection{The normal component of planar motions}
Let $\|\sigma_R\| \le 1$ and set $y_i' = (h_i - \sigma_R \cdot U_i) / D_R$. This does not alter the collinearity of selected triples and changes heights and cross-part slopes uniformly by $o(1)$. On the planar points $(x_i, y_i')$ for $i \in W_R$, take any velocities $(F_i, G_i)$ preserving the collinearity of selected triples to first order with $\max_i \max(|F_i|, |G_i|) \le 1$. Differentiating the three-point determinant shows that along an edge of slope $b'_e$, the quantities $G_i - b'_e F_i$ satisfy \eqref{eq:lift}.

Let $\mathcal O$ be the open convex set of all $(a,b)$ such that the line $y = a + bx$ lies strictly in the interior of the respective windows across all three parts. Take any compact rectangle $J \Subset \mathcal O$ with nonempty interior. In the pair-position plane, take centers
\[
  z = RA(a,b), \qquad (a,b) \in J.
\]
Set $B = 1 + \max_J |b|$. For fixed $M$, by \eqref{eq:chart}, every label in $\mathcal V_M(z)$ satisfies $y_i = a + bx_i + o(1)$, and every edge in $\mathcal E_M(z)$ has slope $b + o(1)$, with error uniform over $J$. Whenever no deleted label is encountered, $u_i = G_i - bF_i$ satisfies the approximate equations of the preceding subsection. The parameter area where a deleted label is encountered is $o(1)$, because each of the $o(R)$ deleted labels pairs with at most $O_J(R)$ partners of bounded height, and each such pair excludes at most $O_M(R^{-2})$ of parameter area.

\begin{lemma}\label{lem:dob}
Under any choice of velocities and projections as above, along any subsequence along which the empirical measure converges, let $\Lambda_{U,y}$ denote the conditional law of the velocity inside the window, so that in the interior of the height interval of each part,
\[
  R^{-1} \sum_{i \in W_R} \delta_{(U_i, y_i, F_i, G_i)}
  \longrightarrow \mu(dU)\,dy\,\Lambda_{U,y}(dF\,dG).
\]
Let $L_{U,y,b}$ denote the distribution of $G - bF$ under $\Lambda_{U,y}$. Then for almost every $(a,b) \in J$, there exists a probability distribution $\kappa_{a,b}$ supported on a fixed bounded ball such that for $\mu \otimes \mu$-almost every $(U,U')$ with $x \ne x'$,
\begin{equation}\label{eq:dob}
  L_{U,a+bx,b} \otimes L_{U',a+bx',b}
  = \operatorname{Law}_{c \sim \kappa_{a,b}}(c \cdot U, c \cdot U').
\end{equation}
\end{lemma}
\begin{proof}
The sequence of projections and velocities may depend on the sample. The velocity-free marginal of the empirical measure is determined by \eqref{eq:emp}, and boundedness of velocities guarantees the existence of a convergent subsequence; we work along this subsequence below. Take a compactly supported continuous test function $\Phi(a,b,U,U',u,u')$ supported in the interior of $J$ in $(a,b)$ and restricted to $x' - x \ge \zeta > 0$. Temporarily set undefined velocities to zero. Consider
\begin{equation}\label{eq:two}
  \int_J \frac{1}{4L^2}
  \sum_{\substack{x_i < x_j \\ z_{ij} \in RA(a,b) + \cutbox_L}}
  \Phi(a,b,U_i,U_j,G_i - bF_i, G_j - bF_j)\,da\,db.
\end{equation}

\medskip\noindent\textbf{Choosing small windows first, then averaging at large scale.}\ For fixed $L$ and $\epsilon$, choose $M \ge L$ so that the bad event of local approximation has probability less than $\epsilon$. By spatial ergodic averaging, for sufficiently large $R$, the area of bad centers in $J$ is at most $2|J|\epsilon$, plus $o(1)$ from encountering deleted labels. Parallelogram averages can be approximated from inside and outside by rational rectangles, since the measured event is bounded. At each good center, replace the two normal velocities by $c_R(a,b) \cdot U_i$ and $c_R(a,b) \cdot U_j$, each with error at most $2\epsilon$. One may take the first qualifying vector from a finite fine net in the fixed ball to ensure measurability, and set $c_R(a,b) = 0$ at bad centers. By \eqref{eq:area} and uniform continuity, the integral error tends to $0$ as $\epsilon \downarrow 0$.

We also need to remove the velocity-free mark fluctuations from the small windows. For any fixed continuous test function $g(U,U')$ supported away from $x = x'$, define
\[
  H_L(z; g) = \frac{1}{4L^2} \sum_{\substack{x_i < x_j \\ z_{ij} \in z + \cutbox_L}} g(U_i, U_j).
\]
By the ergodic theorem and \eqref{eq:area}, $\E |H_L(0; g) - \int g\,d\Pi_U| \to 0$. For a compact family of such test functions, passing to a finite uniform net likewise shows that the expectation of the supremum tends to $0$. Treating $(a,b,c)$ as a compact parameter and taking the test function $\Phi(a,b,U,U',c \cdot U, c \cdot U')$, for each fixed $L$ the integral of this supremum over $z = RA(a,b)$ converges to its expectation multiplied by $|J|$. Nowhere here is $c_R$ assumed independent of the local configuration.

Let $\epsilon$ decrease step by step, choosing $L$ large enough to make the expectation small, then choosing $M$, and finally taking $R$ sufficiently large. By a diagonal selection over a countable dense family of test functions and positive rational $\zeta$, we obtain $L = L(R) \to \infty$ with $L/R \to 0$ such that all errors above tend to $0$ simultaneously, with the choice of vectors independent of the test function. Passing to a further subsequence so that $da\,db\,\delta_{c_R(a,b)}$ converges weakly to $da\,db\,\kappa_{a,b}(dc)$, we see that the limit of \eqref{eq:two} is
\[
  \int_J\!\!\int\!\!\int
    \Phi(a,b,U,U',c \cdot U, c \cdot U')
    \,d\Pi_U(U,U')\,d\kappa_{a,b}(c)\,da\,db.
\]

\medskip\noindent\textbf{Integrating over each pair first instead.}\ Fix a pair $(i,j)$ and set $w = z_{ij} - RA(a,b)$. The Jacobian gives $da\,db = dw / (\lambda R^2)$. Since $L = o(R)$ and the test function is compactly supported in the interior of $J$, \eqref{eq:chart} and uniform continuity imply that \eqref{eq:two} differs by $o(1)$ from
\[
  \frac{1}{\lambda R^2} \sum_{x_i < x_j}
    \Phi(a_{ij}, b_{ij}, U_i, U_j, G_i - b_{ij} F_i, G_j - b_{ij} F_j).
\]
Every pair that can contribute has bounded coefficients, rank position $O_J(R)$, and both endpoints strictly inside their respective windows. Deleted labels involve $o(R^2)$ pairs and may be omitted. On $x' - x \ge \zeta$, the coefficients are continuous functions of the two labels and their heights. Hence we may pass to the limit using the product of the velocity empirical measure with itself. Changing variables $(y, y') = (a + bx, a + bx')$ yields
\[
  \int_J\!\!\int\!\!\int \Phi(a,b,U,U',u,u')
    \,dL_{U,a+bx,b}(u)\,dL_{U',a+bx',b}(u')\,d\Pi_U(U,U')\,da\,db,
\]
where \eqref{eq:pair} has been used. Equating the two limits, dividing out the positive density factor, taking a countable union as $\zeta \downarrow 0$, and exchanging the two points yields \eqref{eq:dob}. Since the ergodic tests are fixed in advance using a countable dense set of functions, rectangles, and integers $L, M$, the full-measure event does not depend on the subsequent sequence of velocities.
\end{proof}

\medskip\noindent\textbf{Why the conditional law degenerates.}\ For almost every parameter $(a,b)$, let $\Sigma$ be the covariance matrix of $\kappa_{a,b}$. By \eqref{eq:dob}, $U^\top \Sigma U' = 0$ holds $\mu_* \otimes \mu_*$-almost everywhere, since equal $x$-coordinates have zero measure under $\mu_* \otimes \mu_*$. Continuity and spanning yield $\Sigma = 0$. Hence there exists a deterministic vector $C(a,b)$ such that
\begin{equation}\label{eq:normal}
  G - bF = C(a,b) \cdot U
  \qquad \Lambda_{U,a+bx}\text{-almost surely}.
\end{equation}
Pairing with non-atomic partners extends this identity to $\mu$-almost every label at the $x$-coordinate atoms as well. Recovering $C$ from the mean via the inverse of $\int U U^\top \,d\mu$ shows that $C$ is measurable and locally bounded. Covering $\mathcal O$ by countably many compact rectangles, uniqueness ensures consistency on overlaps.

\Needspace{10\baselineskip}
\section{Recovering All Projective Motions from Planar Motions}\label{sec:motions}

\subsection{Planar motions of finite degree}
Following the polynomial approach of \cite[Proposition~9.3]{Sarkar}, set $D = 4s - 2$. We claim that on sufficiently large windows, for all $\|\sigma\| \le 1$, every motion preserving the selected collinearities of the planar projection $(x_i, y_i')$ to first order is given by evaluating polynomial fields of the form
\begin{equation}\label{eq:fields}
 \begin{aligned}
      G(U,y) &= \sum_{j=0}^{D} A_j(U) y^j,\\
      F(U,y) &= \sum_{j=1}^{D} \big(j x A_j(U) - B_j(U)\big) y^{j-1},
 \end{aligned}
\end{equation}
where $A_j, B_j$ are linear forms, and on $\mathcal S$ the identity
\begin{equation}\label{eq:fieldcondition}
  G(U, a + bx) - b F(U, a + bx) = C(a,b) \cdot U
\end{equation}
holds for some vector-valued polynomial $C$ of degree at most $D$. The converse follows directly from \eqref{eq:lift}, so the evaluations of these fields form the subspace of motions.

\begin{proof}
Suppose arbitrarily large windows violate the claim. In each velocity space, subtract a closest point (in the supremum norm) from the finite-dimensional subspace above and normalize. This produces motions of norm $1$ whose distance to the subspace remains $1$, with $\sigma$ allowed to vary with the scale. Pass to an empirical measure limit and apply Lemma~\ref{lem:dob}.

We first prove that $C$ in \eqref{eq:normal} is a polynomial. Change variables via $y = a + bx$ and take conditional expectations over the velocity. For almost every fixed $(U,y)$, the expression $C(y - bx, b) \cdot U$ is an affine function of $b$ (in the sense of holding almost everywhere on its domain). Therefore, for almost every $U$, in the sense of distributions on $\mathcal O$,
\[
  (x \partial_a - \partial_b)^2 (C \cdot U) = 0.
\]
Within the set of $U$ satisfying this equation, we may choose two bases under $\mu_*$ whose $2s$ $x$-coordinates are all distinct, since $\supp \mu_*$ spans $\R^s$ and deleting finitely many $x$-coordinates loses no mass. For each basis, the product of the $s$ corresponding second-order operators annihilates the entire vector $C$, as seen by taking inner products with each basis vector. The two products have homogeneous bivariate symbols of degree $2s$ that are coprime. Multiplying each by homogeneous polynomials of degree $2s - 1$ yields two subspaces of dimension $2s$ whose intersection is $\{0\}$, because any nonzero common multiple has degree at least $4s$. Hence they span all homogeneous polynomials of degree $4s - 1$, so all derivatives of $C$ of order $4s - 1$ vanish. Mollifying on interior balls and using the connectedness of the open set $\mathcal O$ yields the desired polynomial.

For $|y| < 1 - \eta$, sufficiently small $b$ satisfies $(y - bx, b) \in \mathcal O$. By Fubini's theorem, \eqref{eq:normal} implies that for almost every velocity mark and almost every small $b$, we have $G - bF = C(y - bx, b) \cdot U$. Comparing the constant and linear terms in $b$ gives \eqref{eq:fields}, where $A_j$ and $B_j$ are the coefficients of $a^j$ and $a^{j-1} b$ in $C(a,b) \cdot U$. Polynomial identity and the definition of the support then yield \eqref{eq:fieldcondition}.

Subtract the evaluations of this field at $(U_i, y_i')$ from the finite motion. Since $y_i' - y_i = o(1)$ uniformly, convergence of the empirical measure shows that for any fixed $\epsilon > 0$, only $o(R)$ labels in $|y_i| \le 1 - 2\eta$ have residual velocity exceeding $\epsilon$. Each outer-part boundary label with $|y_i| \ge 1 - 3\eta$ has two slope-separated families of $\gg R$ edges whose partners all lie in the central region $|y| \le 1 - 2\eta$. After discarding bad partners via pair uniqueness, at least one edge remains in each family. Equation \eqref{eq:lift} implies that the residual normal component is $O_\delta(\epsilon)$ at both slopes; solving the two linear equations shows that the residual velocity is $O_\delta(\epsilon)$. Among the remaining middle-part points, there may be a layer $1 - 2\eta < |y_i| \le 1 - \eta$; for these points we use two small-slope families whose partners all lie in the outer parts and are already controlled except for $o(R)$ exceptions. Finally, repeat the same step once more for all exceptional points in the central region. Thus the residual norm is uniformly $O_\delta(\epsilon)$, contradicting distance $1$.
\end{proof}

The argument above explicitly treats the narrow boundary layer of the middle part. When passing to the unscaled heights $h_i - \sigma \cdot U_i$, one simply changes the vertical velocity unit synchronously; the degree bound and linear-coefficient property in \eqref{eq:fields} are preserved.

\subsection{A tensor identity}
Write $u \odot v = u v^\top + v u^\top$. If a polynomial vector $V(U)$ satisfies that $U \odot V(U)$ is a linear function of $U$ on $\mathcal S$, then $V(U)$ is constant on $\mathcal S$. This is the form of \cite[Lemma~9.4]{Sarkar}. Choose a basis $e_1, \dots, e_s$ in $\mathcal S$ and express tensors in this basis. From
\[
  U \odot V(U) = \sum_j U_j \, e_j \odot V(e_j),
\]
it follows that $V_i(U) = V_i(e_i)$ whenever $U_i \ne 0$; otherwise pick $j$ with $U_j \ne 0$ and compare the $(i,j)$-entry to obtain $V_i(U) = V_i(e_j)$. Hence $V$ takes only finitely many values.

For the three vectors $u, w, z = \alpha u + \beta w$ of any selected edge, with $\alpha\beta \ne 0$ and $u, w$ linearly independent, substituting into linearity and comparing in a basis starting with $u, w$ yields a scalar $c$ such that
\[
  V(u) - V(z) = c\beta w, \qquad V(w) - V(z) = -c\alpha u, \qquad
  V(u) - V(w) = cz.
\]
If $c \ne 0$, then all three directions belong to the finite set of directions spanned by differences of values of $V$, and having first coordinate $1$ restricts their $x$-coordinates to finitely many values. By~(iii), such edges have intensity zero. Hence $V$ is almost surely constant along every selected edge. Connectedness and \eqref{eq:emp} extend constancy to all of $\mathcal S$. This conclusion applies simultaneously to all polynomials satisfying the hypothesis, because the solutions of each fixed degree form a finite-dimensional space determined by the fixed support; one treats a basis first and then takes a countable union over all degrees.

\subsection{Proof of Proposition~\ref{prop:rigidity}}
\begin{proof}[Proof of Proposition~\ref{prop:rigidity}]
Write a velocity as $(F_i, G_i) \in \R^s \times \R$, and subtract a pointwise radial component so that the first coordinate of $F_i$ vanishes. Projecting to $(x_i, h_i - \sigma \cdot U_i)$ yields the velocity $(F_{i,1}, G_i - \sigma \cdot F_i)$, where $F_{i,1}$ is the coordinate corresponding to $x$. Projection preserves first-order collinearity because the projected $3 \times 3$ minors are linear combinations of the original minors. Applying the first subsection first with $\sigma = 0$ and then with each coordinate vector shows that $G_i$ and $F_i$ are each given by evaluating bounded-degree polynomials $G$ and $F$ at $(U_i, h_i)$. Applying the same conclusion to all $\sigma$ in the unit ball, and invoking kernel stability for identities of fixed degree, we obtain
\[
  G(U, h) - \sigma \cdot F(U, h)
  = \sum_{j=0}^{D} L_{\sigma, j}(U)(h - \sigma \cdot U)^j
  \qquad (U \in \mathcal S,\ h \in \R),
\]
where each $L_{\sigma, j}$ is a linear form. Setting $h = \sigma \cdot U$ and solving for the constant term on a basis contained in $\mathcal S$ yields a vector-valued polynomial $C(\sigma)$ such that for all $\sigma \in \R^s$,
\begin{equation}\label{eq:spmotion}
  G(U, \sigma \cdot U) - \sigma \cdot F(U, \sigma \cdot U) = C(\sigma) \cdot U.
\end{equation}
The Hessian of the left-hand side with respect to $\sigma$ is $U \odot V(U)$, where
\[
  V(U) = \tfrac{1}{2}(G_{hh} - \sigma \cdot F_{hh})U - F_h
  \quad \text{evaluated at } h = \sigma \cdot U.
\]
By the tensor identity, $V(U) = v(\sigma)$ is independent of $U$. Since $\mathcal S$ spans $\R^s$,
\[
  D^2 C(\sigma)[z, w] = (z \cdot v) w + (w \cdot v) z.
\]
For linearly independent $z, w$, computing $D^3 C[z, z, w]$ by differentiating along $(z, z)$ and along $(z, w)$ separately and comparing the coefficients of $z$ yields $2 z \cdot Dv[w] = w \cdot Dv[z]$. Swapping $z$ and $w$ shows that both sides vanish; by continuity this holds for dependent $z, w$ as well, so $v$ is constant. Hence $C(\sigma) = C(0) + B\sigma + (\sigma \cdot v)\sigma$. Fixing $\sigma \cdot U = t$ in \eqref{eq:spmotion} and varying $\sigma$ yields
\[
  (F(U, t), G(U, t)) = (-B^\top U - tv,\ C(0) \cdot U)
  + \ell(U, t)(U, t),
\]
which is a single linear motion plus a pointwise radial motion. This proves~(1).

By kernel stability, the vectors $V_i$ span $\R^{s+1}$, so we may fix a finite spanning tuple together with finite paths of selected edges connecting them; these labels eventually all lie in the window. If a linear operator preserves the one-dimensional subspace spanned by each point, then its eigenvalues at the three vertices of any selected edge must agree, because the three vectors satisfy a unique linear relation with nonzero coefficients. Hence the operator acts as a single scalar on the spanning tuple, and therefore on the whole space.

Any scalar lift $w_i$ on the window corresponds to the vertical velocity $w_i e_{s+1}$. Part~(1) gives
\[
  w_i e_{s+1} = L V_i + t_i V_i.
\]
Eliminating the $L$ term along each edge using the lift equation and again invoking the uniqueness of the linear relation, we see that $t_i$ takes a single common value $t$ on the spanning tuple. Hence the image of $L + tI$ is vertical; since the first coordinate of every remaining label is nonzero, this forces $t_i = t$ for all labels in the window as well. Thus $w_i$ is a linear form in $V_i$. Every such linear form defines a global lift. For a global solution, its coefficients are already determined on the fixed spanning tuple, and every label eventually enters the window, so restriction is an isomorphism.
\end{proof}

\medskip\noindent\textbf{Which quantities are stationarily observable.}\ Form the free vector space with basis given by all labels and quotient by the rows of \eqref{eq:lift}. If a linear relation on a finite list of labels holds for every scalar lift, then it must lie in the algebraic span of these rows, since otherwise one could extend a linear functional on the quotient space separating it. The space of relations on a finite list can be computed as the increasing union of finite eliminations; since its dimension is finite, it eventually stabilizes. By Proposition~\ref{prop:rigidity}, the rank of any finite list of vectors $V_i$, coincidences of projective points, collinearities, and whether any finite subsystem is projectively rigid are all intrinsically determined in this way and invariant under translation. There is no need to adjoin the non-stationary heights $h_i$ as stationary marks.

\section{Types of Labels and Finite Rigid Subsystems}\label{sec:types}

Henceforth we use only the two conclusions of Proposition~\ref{prop:rigidity} together with \eqref{eq:emp} and \eqref{eq:pair}. We call a finite subsystem \emph{rigid} if, in the intrinsic coordinates $V_i$, its vectors span the whole space, every first-order collinearity-preserving motion is a projective motion, and the only linear operators preserving the one-dimensional subspace spanned by each point are scalar operators. Two labels are allowed to represent the same projective point; this never occurs within a selected edge.

\subsection{Grouping by minimal supporting subspaces}
Proceeding from lower to higher dimensions, extract the restrictions $\mu_E$ of the remaining measure to linear subspaces $E \subset \R^s$ carrying positive remaining mass. Within any fixed dimension, the intersection of two distinct subspaces has measure zero for the current measure, so at most countably many subspaces receive positive mass. Ultimately $\mu = \sum_E \mu_E$, where each $\mu_E$ assigns zero mass to every proper subspace of $E$. Attach to each label the name of the restriction to which it belongs, called its \emph{type}. The measure-zero ambiguity set contains no actual labels, as follows immediately from \eqref{eq:pair}. Within each type, the $x$-coordinate is either almost surely constant or atomless, as seen by testing $U_1 = c U_0$ (here $U_0 = 1$ and $U_1 = x$). Set $\widehat E = E \oplus \R$, with the height occupying the last coordinate.

By \eqref{eq:emp} (after adjoining countably many type-indicator marks), for every fixed $T > 0$ we have
\begin{equation}\label{eq:ncon}
 \sup_{H \subsetneq \widehat E}
  \#\{i : i \text{ has type } E,\ |h_i| \le T D_R,\ V_i \in H\} = o_T(R),
\end{equation}
where the supremum ranges over all proper linear subspaces $H \subsetneq \widehat E$. Indeed, after normalization the distribution $\mu_E \, dy$ gives zero mass to every hyperplane: for vertical hyperplanes by the defining property of the type, and in all other cases by integrating in $y$. If \eqref{eq:ncon} failed, rescaling the violating hyperplanes along with the height, extracting a convergent subsequence, and testing against a closed neighborhood of the limiting hyperplane produces a contradiction.

Choose three types $E_1, E_2, E_3$ having positive joint intensity of selected edges, allowing repeated types. The sum of any two contains the third, because the third label is a linear combination of the first two and its intensity marginal is bounded by a constant multiple of $\mu_{E_j}$, with positive mass. There are thus two cases.

\medskip\noindent\textbf{Pairwise incomparable types.}\ If none of the three types contains the other two, then they are pairwise incomparable. Any lifted selected line contains only finitely many labels, because its projection to $(x, h)$ is a non-vertical line whose height is bounded on $0 \le x \le 1$, and one applies \eqref{eq:chart}. By intrinsic measurability, we may fix a bound $B$ and keep only lines containing at most $B$ labels while retaining positive joint edge intensity. Inside the large box $\cutbox_R$, there are therefore $\gg R^2$ edges using only $O(R)$ labels. Retaining independently and uniformly one label at each coincident projective point preserves at least a $B^{-3}$ fraction of edges in expectation, and keeping one edge per line loses at most a further factor of $B^3$.

Choose generic linear forms $f, g$ vanishing on $E_1, E_2$ respectively and nonzero on all vectors used by the other two types; feasibility follows from incomparability and the fact that proper subspaces of each type have measure zero. For the third type, keep the larger half of edges on which $f/g$ has a fixed sign, and adjust the sign so that it is positive. Project to
\[
  \left(\frac{f(U)}{f(U) + g(U)},\ \frac{\ell(V)}{f(U) + g(U)}\right).
\]
A generic linear form $\ell$ makes these points pairwise distinct. The first two types have $x$-coordinates $0$ and $1$, while a point $(u, v)$ of the third type satisfies $0 < u < 1$ and determines the decreasing affine label $p \mapsto (v - (1 - u)p)/u$. Each part is injectively labeled, so Lemma~\ref{lem:add} gives $\fmark(\FF_R) \gg R^2$, contradicting \eqref{eq:smalllimit}.

\medskip\noindent\textbf{Inclusion among the types.}\ In the remaining case, we may fix a type $E$ whose subspace contains all three types. Since it contains vectors from three separated $x$-intervals, the $x$-coordinate on $E$ is atomless. Set $m = \dim \widehat E$. Call a tuple of $m + 1$ points a \emph{frame} if any $m$ of them are linearly independent. A point set containing no frame can be covered by at most $m$ proper subspaces: if it spans $\widehat E$, pick a basis, and adding any point outside all coordinate hyperplanes forms a frame. Henceforth frames are always taken in $\widehat E$ and consist of labels of type $E$.

\subsection{Finitely many algebraic coordinate systems}
Given $M$, there are only finitely many projective equivalence classes of rigid subsystems with at most $M$ labels, and each admits real algebraic coordinates. To verify the applicability of \cite[Lemma~10.1]{Sarkar}, pick a basis and map it to the standard coordinate points. Join two coordinate indices by an edge whenever some vector in the subsystem is nonzero in both coordinates. This graph must be connected, for otherwise assigning distinct nonzero diagonal entries on different connected components would yield a non-scalar stabilizing operator. Pick a spanning tree, choose a witness vector for each tree edge, and apply diagonal scaling so that its two corresponding entries are equal. Finally, normalize one nonzero entry of each vector to $1$.

All of these conditions together with the vanishing of $3 \times 3$ minors are equations with rational coefficients. Their differential has trivial kernel at a rigid solution: any velocity comes from a single linear operator plus pointwise radial velocities; the basis points force the operator to be diagonal, the tree edges force it to be scalar, and pointwise normalization forces the motion to vanish. Pick a full-rank square subsystem and adjoin an extra variable whose product with the Jacobian determinant of the square subsystem equals $1$. Every point of the resulting complex algebraic set is isolated; since it has finitely many irreducible components, it has finitely many points, and every coordinate of a zero-dimensional algebraic set defined over $\Q$ is algebraic. There are only finitely many choices of size, labels, selected incidences, normalizations, and square subsystem, giving the claimed finiteness.

\section{Controlling All Admissible Colorings via Heterochromatic Pairs}\label{sec:colour}

Color all labels of type $E$ red and blue. Call a coloring \emph{$M$-admissible} if no rigid subsystem of size at most $M$ contains both a red frame and a blue frame. Colorings need not be stationary. This section gives an alternative proof of \cite[Lemma~10.3]{Sarkar} in our setting, using \eqref{eq:area} directly together with the fact that every finite list is eventually contained in a rigid window.

\begin{lemma}\label{lem:mixcolour}
Let $\mathfrak A_M$ be the set of all $M$-admissible colorings. Almost surely, for every $\epsilon > 0$ there exist $M_0$ and $R_0$ such that for all $M \ge M_0$, all powers of two $R \ge R_0$, and all $\chi \in \mathfrak A_M$, the proportion of the minority color inside
\[
  S_R = \{i : i \text{ has type } E,\ |h_i| \le D_R\}
\]
is at most $\epsilon$.
\end{lemma}

\begin{proof}
Fix a rational number $\zeta > 0$. For integers $L \ge 1$, define
\[
  H_{L,M}(\omega) = \max_{\chi \in \mathfrak A_M}
    \#\{(i, j) : i, j \text{ have type } E,\ x_j - x_i \ge \zeta,\
         z_{ij} \in \cutbox_L,\ \chi_i \ne \chi_j\}.
\]
This is a measurable stationary observable. Each admissibility constraint is a closed condition on finitely many coordinates, and the space of colorings is compact; a local coloring extends if and only if every finite table of constraints is satisfiable. Since rigidity, frames, and types are all stationarily measurable, this can be tested via a countable family of checks on finite tables. The function $H_{L,M}$ decreases with $M$, and by \eqref{eq:area} we have $H_{L,M} \ll_\zeta L^2$.

For fixed $L$, the finite list of labels participating in these pairs eventually lies inside a single rigid window. Hence for sufficiently large $M$, under every admissible coloring at least one color contains no frame within this list, and is therefore covered by at most $m$ proper linear subspaces. Letting $L$ grow along powers of two, \eqref{eq:chart} gives that all labels in the list have height at most $C_\omega D_L$ in absolute value, with $O_\omega(L)$ labels in total. By \eqref{eq:ncon}, that color has at most $o_\omega(L)$ labels in the list, uniformly over the choice of subspaces, and each pairs with at most $O_\omega(L)$ partners. Therefore
\[
  \lim_{L \to \infty} \lim_{M \to \infty} \frac{\E H_{L,M}}{4L^2} = 0
\]
by the deterministic bound and dominated convergence. Fixing $L$ before letting $M \to \infty$ is essential.

Let $J_R(\chi, \zeta)$ denote the number of heterochromatic pairs in $\cutbox_R$ satisfying the separation condition above. For any admissible coloring, counting each pair across all small boxes containing it yields
\[
  4L^2 J_R(\chi, \zeta) \le
    \int_{\cutbox_{R+L}} H_{L,M}(\tau_z \omega)\,dz,
\]
where $\tau_z$ translates $z$ to the origin. Applying the ergodic average for fixed $L, M$, taking the $\limsup$ as $R \to \infty$ first, and then sending $M \to \infty$ and $L \to \infty$ in turn, we obtain
\begin{equation}\label{eq:colors}
  \lim_{M \to \infty} \limsup_{R \to \infty}
    R^{-2} \sup_{\chi \in \mathfrak A_M} J_R(\chi, \zeta) = 0.
\end{equation}

If the lemma failed, then along sequences $M, R \to \infty$ both colors would have at least $cR$ labels in $S_R$, since $|S_R| \sim 2 \mu_E(E) R$. By \eqref{eq:emp} and the atomlessness of the $x$-coordinate on type $E$, we may fix a sufficiently small rational $\zeta > 0$ such that $S_R$ contains fewer than $c^2 R^2 / 2$ ordered pairs with $|x_j - x_i| < \zeta$; this follows from the closed-neighborhood upper bound applied to the product of the uncolored empirical measure with itself. Thus there are $\gg R^2$ heterochromatic pairs with separation at least $\zeta$. Their coefficients are bounded, so they all lie in $\cutbox_{CR}$ for a fixed power of two $C$, contradicting \eqref{eq:colors} and the fact that $\mathfrak A_M$ shrinks as $M$ grows.
\end{proof}

\subsection{A majority color independent of the height origin}
Consider ordered pairs whose first vertex has type $E$ and whose second vertex lies in another $x$-coordinate interval. By \eqref{eq:pair}, the total number of such pairs in $\cutbox_R$ is $c R^2 + o(R^2)$ with $c > 0$. Call a color a \emph{majority color} if the $\liminf$ along powers of two of its share among the first vertices of these pairs exceeds $1/2$. For any fixed translation, the boundary difference is $o(R^2)$, as seen by summing unit boxes over a boundary strip of fixed width using \eqref{eq:area}. Hence this definition is independent of both the height origin and the rank origin.

Choose a sufficiently large fixed power of two $C$ such that all first vertices of these pairs lie in $S_{CR}$, with $|S_{CR}| \le A_0 R$ and each first vertex contributing at most $B_0 R$ pairs; this follows from \eqref{eq:chart} and $D_{2R}/D_R \to 2$. Take $\epsilon < \min(1/10, c / (8 A_0 B_0))$. By Lemma~\ref{lem:mixcolour}, for all sufficiently large $M$ and $R$, the larger color in $S_R$ under any admissible coloring cannot switch when $R$ doubles, because these sets are nested and $|S_{2R}|/|S_R| \to 2$. The other color contributes at most $\epsilon A_0 B_0 R^2$ pairs as first vertices, so the larger color must be the unique majority color. This holds simultaneously for all admissible colorings.

\subsection{A single size bound for a positive-intensity set of edges}
Restrict attention to edges of the three chosen types. The following selection follows \cite[Section~10.2]{Sarkar}, so that infinitely many places share a single family of finite subsystems. For an integer $M$, retain those edges satisfying both of the following conditions:
\begin{enumerate}
\item The intrinsically lifted line contains at most $M$ labels.
\item There exists a rigid subsystem of at most $M$ labels containing the edge such that, for every $\chi \in \mathfrak A_M$ and every majority color of $\chi$, this subsystem contains a frame of type $E$ in that color.
\end{enumerate}
This selection is stationary and measurable. Failure of~(2) for a candidate subsystem is equivalent to the existence of a color, a rational $q > 1/2$, and a starting scale such that some admissible coloring has no frame of that color in the subsystem while achieving proportion at least $q$ among first vertices on all larger power-of-two windows, which can be checked by the compactness argument of the preceding proof. The selected edges increase monotonically with $M$.

Every given edge is eventually selected. Take a sufficiently large window $W_R$ containing it, and choose $M \ge \max(R, |W_R|)$ exceeding the occupancy of its line. The window $W_R$ contains $\gg R$ labels of type $E$, including at least $S_{R/2}$ minus $o(R)$ labels. For $M$ and $R$ chosen in this way, every admissible coloring simultaneously has only $o(R)$ non-majority labels in $W_R$, by applying Lemma~\ref{lem:mixcolour} to $S_R$. By \eqref{eq:ncon}, the majority color must contain a frame. Thus, once $M$ is fixed sufficiently large, the selected edges have positive intensity. On the full-measure event where the ergodic averages hold simultaneously for all integers $M$, we may fix a single $M$ that both yields positive intensity and satisfies the majority-color criterion above, and keep it fixed henceforth.

\section{Using a Single Number Field Across All Windows}\label{sec:transition}

This section adopts the place coloring of \cite[Section~10.3]{Sarkar}. Here projective points are allowed to coincide across different labels and are deduplicated only at the end, while exact endpoint identities are preserved throughout in the original diagram.

\subsection{Projective transition matrices}
Fix a witness rigid subsystem for each retained edge. Applying a constant coloring shows that every witness contains a frame of type $E$. Using the algebraic normalization of Section~\ref{sec:types}, choose a basis from this frame to give coordinates on $\widehat E$. Because the size is bounded by the fixed integer $M$, there are only finitely many possible local coordinate tables, including all other vectors of the subsystem lying in $\widehat E$. Let $K \subset \R$ be the number field generated by these algebraic numbers, and choose a finite set $S$ of places of $K$ such that all nonzero minors of these tables and all coefficient ratios of the three-term relations of selected edges are units outside $S$. Thus at every place $\mathfrak p \notin S$, every local vector is primitive (its coordinates are integral with at least one unit coordinate), and reduction modulo $\mathfrak p$ preserves the rank of every subtable.

Choose one witness to provide reference coordinates. We prove that the projective transition matrix from every witness to the reference coordinates is defined over $K$ and, at every $\mathfrak p \notin S$, can be scaled by a scalar to become a locally invertible integral matrix. Fix such a place $\mathfrak p$ and any proper residue subspace $H$, and color all labels of type $E$ as follows: color a label blue if, in the reference coordinates, it is a $K$-rational projective point whose primitive reduction does not lie in $H$, and color all remaining labels red.

\medskip\noindent\textbf{This coloring is admissible.}\ If a rigid subsystem of at most $M$ labels contains a blue frame, then that frame forces the transition matrix to the reference coordinates to be defined over $K$. Indeed, using the first $m$ points of the frame as a basis on both sides makes the matrix diagonal, and the last point has all coordinates nonzero, uniquely determining the ratios of the diagonal entries. Hence every point of the subsystem in $\widehat E$ is $K$-rational in the reference chart. Scale the transition matrix at $\mathfrak p$ to be integral with nonzero reduction $T$. If the subsystem also contained a red frame, then the local reductions of the red frame would span the entire residue space while their images all lie in $H$ (a nonzero image represents the reference reduction, and the zero image automatically lies in $H$). Therefore $\im T \subset H$. The reference reductions of the blue frame all lie outside $H$, so their local reductions must all lie in $\ker T$. This contradicts the fact that the local reductions of the blue frame span the residue space and $T \ne 0$.

\medskip\noindent\textbf{All witnesses work simultaneously.}\ The reference witness cannot contain a red frame, because the reference table is $K$-rational and reduction preserves rank. By the majority-color property, blue must be the majority color, so every chosen witness contains a blue frame. Taking first any place $\mathfrak p \notin S$ and $H = \{0\}$ shows that every transition matrix is defined over $K$. Next, for any $\mathfrak p \notin S$, if the reduction of the transition matrix of some witness were singular, taking $H$ to be its image would force the blue frame just proved to exist into its kernel, a contradiction. As $\mathfrak p$ and $H$ vary, the available blue frame may change, whereas the edges and witnesses are fixed from the outset. This avoids taking an invalid infinite product of edge-retention fractions.

\subsection{Unifying edge coefficients by vertex rescaling}
Inside $\cutbox_R$ there are $\gg R^2$ retained edges as above on $O(R)$ labels. Following the method of Section~\ref{sec:types}, retain one label per coincident lifted point and then one edge per lifted line, losing at most a fixed factor of $M^6$. In the reference chart, represent each point by a $K$-rational vector $v_i$, and take an edge relation $\sum_{i \in e} a_{e,i} v_i = 0$ with all terms nonzero. For $\mathfrak p \notin S$, write
\[
  w_i(\mathfrak p) = \min_j \operatorname{ord}_{\mathfrak p}(v_{i,j}).
\]
If the local representatives along an edge $e$ are primitive vectors $u_i$, then we may write $v_i = \lambda_i B u_i$ with a single locally invertible integral matrix $B$ shared across the edge. Thus $w_i(\mathfrak p) = \operatorname{ord}_{\mathfrak p} \lambda_i$. Since the linear relation among the three vectors is unique and the local coefficient ratios are units,
\begin{equation}\label{eq:val}
  \operatorname{ord}_{\mathfrak p} a_{e,i} + w_i(\mathfrak p)
  \quad \text{is independent of } i \text{ along each edge.}
\end{equation}
Connect vertices belonging to the same edge, and choose a rooted spanning tree in each connected component. Whenever a parent vertex $i$ has been processed and a child vertex $j$ has not, take the connecting edge $e$, multiply $v_j$ by $a_{e,j} / a_{e,i}$ using the \emph{current} coefficients, and adjust all relations containing $j$ accordingly. This makes the two coefficients on $e$ equal, preserves \eqref{eq:val}, and equalizes $w_i(\mathfrak p)$ and $w_j(\mathfrak p)$ simultaneously across all places outside $S$. Processing edges in order makes $w(\mathfrak p)$ constant on each component, so all coefficient ratios---including those on non-tree edges---are $S$-units. Dividing each edge relation by one of its coefficients yields the input to Proposition~\ref{lem:unit}.

By Proposition~\ref{lem:unit}, on the original pattern with the identities of the three endpoint parts preserved, we have
\[
  \fmark(\FF_R) \gg R^2,
\]
where the implied constant may depend on $M, K, S$, and the density already fixed on the sample. Deleting points, selecting edges, and passing to a connected component only produce subpatterns, so this bound and \eqref{eq:smalllimit} hold along the same sample path. This contradiction proves Theorem~\ref{th:local} relative to the inputs above. \hfill$\square$

\medskip\noindent\textbf{Where the contradiction occurs.}\ No geometric convexity is required of the number-field coordinates in this section; they are used solely to find finite grids. The grids with endpoint identities live in the original exact real-plane realization, and the local convex-region estimate is applied in that realization. Hence there is no need to preserve the ordering of open line segments in the number-field model, the limiting height chart, or projective charts with poles.

\section{Obtaining a Single Global Curve from Short Arcs}\label{sec:global}

The blocker corollary of Section~\ref{sec:application} does not require this section. To study the proportion of mutually visible pairs, we add a geometric counting argument. Here we group by the \emph{geometric curves themselves} and take all designated endpoints on each curve, so there is no need to distinguish different merged grid sets on a single curve. The method comes from \cite[Section~3]{Sarkar}; below we present the version adapted to the preceding sections.

\begin{theorem}[Global version with designated endpoints, conditional strengthening]\label{th:global}
Let $P \subseteq V$ with $|V| = N$, and suppose every line contains at most $k$ points of $P$. Each selected line specifies two designated points of $P$ and a third distinct point of $V$, with each line selected at most once. If there are at least $d N^2$ selected lines, then under the rigidity and other inputs of the preceding sections, for sufficiently large $N$ there exists a geometrically irreducible real quadratic or cubic curve $C$ such that at least $c(d,k) N^2$ selected lines have both of their designated endpoints on $C$. The free point need not lie on $C$.
\end{theorem}

Suppose for contradiction that a sequence of counterexamples exists. Write $H^2$ for the maximum number of selected edges obtainable on a single such curve, so that $H = o(N)$. This quantity is invariant under projective changes of chart and nonincreasing upon passing to subfamilies. We will replace the two places in Sections~\ref{sec:cut} and~\ref{sec:recover} where \eqref{eq:small} is used; all remaining steps are unchanged.

\subsection{Counting short arcs}
In the chosen chart, arrange that all points of $P$ have distinct $x$-coordinates. Consider only finitely many distinct curves of the allowed type. Decompose each curve by the method of Section~\ref{sec:merging} into an absolutely bounded number of smooth graphs and exceptional points; if the leading coefficient is not constant with respect to the original $x$-axis, cut additionally at the $x$-coordinates of its zeros. Fix this decomposition for each curve. Choose positive integers $a, L$ with $L/a$ large and then $a^2/L$ sufficiently large. Along any graph, order all points of $P$ on it by increasing $x$-coordinate. Call a point $p$ a \emph{starting point} if the closed arc between $p$ and the $(a+1)$-st point $q$ to its right lies inside a window of the form
\[
  x_p \le x \le x_q, \qquad f_-(x) \le y \le f_+(x),
\]
where $f_-$ and $f_+$ are affine, $p$ and $q$ lie on opposite boundary lines, and the window contains at most $L$ points of $P$. Write $s_C$ for the number of starting points of the curve $C$.

\begin{lemma}\label{lem:short}
For any $0 \le w_C \le s_C$ and $1 \le W \le H$, we have
\[
  \sum_{W \le w_C \le H} w_C^2 \ll_{a,L} N H + N^2 / W.
\]
\end{lemma}
\begin{proof}
Fix a pair $p, q$. The union of all witnessing windows contains at most $4L$ endpoints. Indeed, each window contains the segment $pq$; above the chord, the regions cut off by upper boundary lines through $p$ are nested by slope, and similarly for those through $q$, with two analogous families below the chord, each union containing at most $L$ points. If $j = \lfloor 8L / a \rfloor + 1$ distinct curves used this pair, taking $a$ interior points from each curve would by B\'ezout's theorem yield at least $j a - 9 \binom{j}{2} > 4L$ points in their union, a contradiction. Hence the multiplicity is bounded.

Take $t$ curves each having at least $s$ starting points. On each graph, classify starting points by their index in the full list modulo $a + 2$, and retain the largest congruence class so that the closed arcs are pairwise disjoint; arcs on different graphs are also disjoint. Removing duplicate endpoint pairs produces a simple graph drawing with $e \gg_{a,L} t s$ edges and at most $N$ vertices. Distinct curves intersect at most nine times, so the number of crossings is $O(t^2)$: tangencies, arcs passing through endpoints of other arcs, and multiple coincidences can be redrawn inside small disks at the cost of at most a constant number of crossings per touching pair, keeping only actual endpoints as vertices of the graph. The crossing number lemma gives either $e < 4N$ or $e^3 \ll N^2 t^2$, whence $t \ll_{a,L} N/s + N^2/s^3$. Summing over dyadic intervals $[u, 2u)$ for $u = W, 2W, \dots$ yields the lemma.
\end{proof}

\subsection{Endpoint pairs inside bands}
Suppose there are $m$ edge-disjoint subfamilies, each having at least $\beta R^2$ selected edges, such that for each subfamily both endpoints of every edge lie on a single curve of that subfamily and inside a band containing at most $B R$ points of $P$. Each band is bounded over an $x$-interval by upper and lower piecewise affine graphs of positive vertical width with at most $B$ pieces (allowing open or closed boundaries). Then for sufficiently large $R$,
\begin{equation}\label{eq:packing}
  m R^2 \ll_{\beta, B} N H + N^2 / R.
\end{equation}

To prove this, on each piece of positive width write the height $h = (y - f(x)) / g(x)$, where $f$ and $f + g$ are the two boundaries with $g > 0$. Cut the curve graphs according to the monotonicity of $h$ and the level sets $h = 0, 1$. After implicit differentiation and clearing denominators, the critical condition is a polynomial of bounded degree; if it vanished identically on an interval, the curve would contain a line segment, a contradiction. Thus only a bounded number of additional pieces are introduced. All cutting $x$-coordinates and the vertical end-lines of the band lose at most $O_B(1)$ points of $P$.

On a monotone graph piece, the arc between an endpoint $p$ in the band and the $(a+1)$-st endpoint $q$ in the band to its right is trapped between the two affine level lines of $h(p)$ and $h(q)$. All intermediate endpoints on the curve must lie in the band, so $p$ and $q$ are also separated by $a + 1$ positions in the fixed full list of the graph, and the window lies completely inside the band. Each $x$-coordinate participates in at most $a + 2$ such windows on a given graph, and the number of graphs over any $x$-coordinate is bounded. Hence the number of non-starting points is at most
\[
  O_B\big(a + 1 + R(a + 2)/L\big),
\]
where tail points having fewer than $a + 1$ partners to the right have been included. Each point causes at most $B R$ lost edges. Choosing $L/a$ sufficiently large first, then $a$ so that $a^2/L$ is sufficiently large, and finally $R$ sufficiently large ensures that in every subfamily at least half of the edges have both endpoints equal to starting points.

For each distinct curve $C$ used, let $w_C^2$ be the total number of remaining edges assigned to $C$. Then $\sqrt{\beta / 2}\, R \le w_C \le \min(H, s_C)$, since the edges are distinct and each endpoint pair is unique. Substituting into Lemma~\ref{lem:short} yields \eqref{eq:packing}, with no step requiring the free point to be a starting point.

\subsection{Replacing the two local upper bounds}
\medskip\noindent\textbf{Ruling out simultaneous collapse of three projected intervals.}\ In a good sample from Lemma~\ref{lem:trapezoid}, there are $\gg N^2$ selected intersections lying in good trapezoids. There are $O((N/R)^2)$ trapezoids, and the band of each good trapezoid contains $O(R)$ points in total, hence at most $O(R^2)$ selected edges. Removing trapezoids with fewer than $\epsilon R^2$ edges for a sufficiently small fixed $\epsilon$ still leaves $\gg (N/R)^2$ trapezoids. Each trapezoid corresponds to a full band of the form \eqref{eq:open}.

For a fixed large $R$, if the pairwise cross-ratios of the three projected intervals tend to zero, then every labeled pattern recurring as $N \to \infty$ satisfies Proposition~\ref{lem:collapse}. Because there are only finitely many patterns, this conclusion holds simultaneously for all of the above trapezoids once $N$ is sufficiently large, with a quadratic lower-bound constant independent of $R$. By Lemma~\ref{lem:gridcarrier}, in each band we may select $\gg R^2$ edges whose two endpoints lie on a common curve. Edges from different bands are pairwise disjoint, since their dual points lie in disjoint open trapezoids. Inequality \eqref{eq:packing} then gives $1 \ll H/N + 1/R$, a contradiction. Thus Section~\ref{sec:separate} and the subsequent scanning and recovery steps remain valid.

\medskip\noindent\textbf{Large rank boxes almost surely contain no large merged set.}\ In the original coupling, do not yet condition on an ergodic component. Fix an integer $B$ and a positive rational $\beta$. Let $A_{N,R}$ be the event that, in the finite diagram, the box $\cutbox_{2R}$ centered at the sampled center contains more than $\beta R^2$ selected edges whose two designated endpoints lie on a single allowed curve and inside a parallel strip containing at most $B R$ points of $P$. Here we take strips over $0 \le x \le 1$ and count all scanned points of $P$; in these coordinates one may take the full endpoint set to be the scanned points of $P$. Only finitely many vertex subsets can be realized, so the event is measurable. Choose a maximal family of pairwise disjoint rank boxes of this type; doubling them covers all qualifying centers. The selected edges of disjoint rank boxes are pairwise disjoint, so \eqref{eq:packing} and the lower bound on polygon area yield
\begin{equation}\label{eq:sumprob}
  \Pr(A_{N,R}) \ll_{\beta, B, d} H / N + 1 / R.
\end{equation}
This step uses the unconditional uniform distribution of the center in the finite diagram.

Fix $R$ and first take $\liminf_N A_{N,R}$, the event that $A_{N,R}$ holds for all sufficiently large $N$ in the finite diagrams. Its probability is at most $O_{\beta, B, d}(1/R)$, which is summable over powers of two $R$. The Borel--Cantelli lemma and the countability of $B$ and $\beta$ imply that almost surely, for every pair of constants, only finitely many powers of two $R$ satisfy this event. Now pass to a positive-intensity ergodic component. Whenever $\fmark(\FF_R) \ge \beta R^2$, eventual agreement of the finite pattern, the grid carrier curve, and \eqref{eq:strip} imply that for this fixed sufficiently large $R$, the event $A_{N,R}$ eventually holds, where $B$ can be chosen to be an integer depending only on the sample and uniform over all subsequent scales. Consequently,
\[
  \fmark(\FF_R) = o_\omega(R^2)
  \quad \text{almost surely along powers of two.}
\]
This is precisely the qualitative form of \eqref{eq:smalllimit} required from the end of Section~\ref{sec:recover} onward. Absence of double atoms, thinning, rigidity, and the labeling steps apply verbatim, leading to the same contradiction and completing the conditional proof of Theorem~\ref{th:global}. \hfill$\square$

\section{Quantitative Consequences of the Global Strengthening}\label{sec:globalapps}

All global consequences in this section assume Theorem~\ref{th:global}. Set $n = |P|$ and $|V| \le (1 + C)n$, with every line containing at most $k$ endpoints, where $k$ and $C$ are fixed. Suppose we are given $e$ distinct unordered pairs of endpoints whose supporting lines each contain a third point of $V$; here $e$ may arise from any qualifying family of pairs.

\subsection{Curve concentration with an explicit constant}
Let $m_*$ denote the maximum number of endpoints contained in a single geometrically irreducible quadratic or cubic curve. Then uniformly,
\begin{equation}\label{eq:globalsharp}
  e \le \tfrac{1}{2} m_* n + o(n^2).
\end{equation}
To prove this, note first that Theorem~\ref{th:global} applies to any positive-density family of pairs: picking one pair per supporting line loses at most a factor of $\binom{k}{2}$, and the third point may be chosen arbitrarily. For any allowed curve $D$, the number of selected pairs having exactly one endpoint on $D$ is uniformly $o(n^2)$. Otherwise, applying the global theorem along a violating sequence to these cross-boundary pairs would produce another curve sharing $\Omega(n)$ endpoints with $D$. The two curves cannot coincide, because the other endpoint of each pair lies outside $D$, and cannot be distinct, because B\'ezout's theorem permits at most nine intersection points.

Given $\tau > 0$, as long as at least $\tau n^2$ pairs remain, apply the global theorem to the remaining endpoints to obtain a curve, remove all remaining endpoints on it as a group, and repeat (keeping the ambient set $V$ unchanged). Each step removes $\gg_{k, C, \tau} n$ points, so only boundedly many steps occur. Let the resulting disjoint groups have sizes $s_i$. Apart from $\tau n^2 + o_\tau(n^2)$ pairs, every selected pair lies within some group, where only cross-boundary pairs with the remaining complement at each removal enter the error term. Hence
\[
  e \le \sum_i \binom{s_i}{2} + \tau n^2 + o_\tau(n^2)
    \le \tfrac{1}{2} m_* n + \tau n^2 + o_\tau(n^2).
\]
Taking $n \to \infty$ and then $\tau \downarrow 0$ yields \eqref{eq:globalsharp}. For example, if at most $o(n)$ endpoints can lie on any single such curve, then the total number of such pairs is necessarily $o(n^2)$.

\medskip\noindent\textbf{A second derivation of the original blocker conjecture.}\ If $O(n)$ new points block all open segments, taking $e = \binom{n}{2}$ implies that a single allowed curve contains $n - o(n)$ endpoints. By the curve decomposition in Lemma~\ref{lem:patch}, at least a constant fraction of them lie in strictly convex position. Blocking all open segments within this subset alone already requires $\Omega(n \log n)$ blockers, contradicting the linear hypothesis. Here the $o(n^2)$ term is obtained for fixed $C$, and does not imply a general $n \log n$ lower bound.

\subsection{A linear-size subset with visibility density arbitrarily close to one}
\begin{corollary}\label{cor:dense}
Assuming Theorem~\ref{th:global}, fix $0 < \epsilon < 1$. For sufficiently large $n$, there exists $S' \subseteq P$ such that
\[
  |S'| \ge c_0 \epsilon \exp\!\left(-C_0 (1 + C) / \epsilon^2\right) n
\]
and at least a $(1 - \epsilon)$-fraction of the pairs in $S'$ are mutually visible in the \emph{entire} set $V$. Here $c_0, C_0 > 0$ may be taken as absolute constants, while the threshold on $n$ may also depend on $k$.
\end{corollary}
\begin{proof}
If $P$ itself qualifies, take $S' = P$. Otherwise, the number of non-visible pairs satisfies $e > \epsilon \binom{n}{2}$, so \eqref{eq:globalsharp} gives $m_* \ge \epsilon n / 2$. Every allowed curve decomposes into at most $130$ subsets in strictly convex position: specifically, in general coordinates as in Section~\ref{sec:merging}, the two classes of critical points number at most $6 + 15 = 21$, removing at most $63$ points and leaving at most $22$ intervals each containing at most three graphs. Thus there exists a subset $S$ in strictly convex position of size $m \ge \epsilon n / 260$.

Set $u = \lfloor m / 2 \rfloor$ and $v = |V \setminus S|$. Suppose every cyclic contiguous block of size $s$ with $s_0 \le s \le u$ has more than an $\epsilon$-fraction of non-visible chords. Then for each such $s$, the total number of occurrences of non-visible chords across all blocks exceeds $\epsilon m \binom{s}{2}$. Using the same second-difference weights as in \eqref{eq:inside} gives
\[
  v \ge \sum_j \frac{a_j}{j}
    \ge \epsilon m \sum_{s = s_0}^{u} \frac{1}{s + 1}
    \ge \epsilon m \log \frac{u + 2}{s_0 + 1}.
\]
Set $s_0 = \lfloor u \exp(-2 - v / (\epsilon m)) \rfloor$. For sufficiently large $n$, we have $s_0 \ge 2$ and the last expression strictly exceeds $v$, a contradiction. Therefore some block of size at least $s_0$ qualifies. Using $v \le (1 + C) n$ yields the stated form of the constants.
\end{proof}

\medskip\noindent\textbf{Counting visible cliques.}\ Setting $\epsilon = 1 / (2 \binom{r}{2})$ and drawing a uniform $r$-element subset of $S'$, the expected number of non-visible pairs is at most $1/2$. At least half of these subsets are pairwise mutually visible, yielding $\Omega_{k, C, r}(n^r)$ visible $r$-cliques globally. This uses both the global curve strengthening and the interval weighting; Corollary~\ref{th:vis} alone yields only existence.

\subsection{Linear blocker budgets and ratio records}
Returning to the case where the designated blocker lies inside the open segment, let $e$ again denote the number of designated pairs, and let $M$ denote the total number of distinct ratio records $(b, \min(t, 1 - t))$ as in Part~\ref{part:ratios}. The global theorem also implies
\begin{equation}\label{eq:linearrecords}
  e \le n \sqrt{3M} + o(n^2), \qquad
  M \ge \frac{e^2}{3 n^2} - o(n^2).
\end{equation}
The single-curve count in the proof does not need the global theorem; only partitioning all pairs onto finitely many curves uses it.

\begin{lemma}[Records on a single curve]\label{lem:alg}
Let $D$ be a geometrically irreducible real affine curve of degree $d \ge 2$. Each ratio record is used at most $d(d - 1)$ times among selected pairs on $D$, with at most one exceptional record, corresponding to the center of symmetry of $D$ and the midpoint ratio.
\end{lemma}
\begin{proof}
Orient each pair as $b = (1 - t) p + t q$ with $0 < t \le 1/2$, and write $T(p) = q = a p + (1 - a) b$, where $a = -(1 - t)/t$. If $F$ defines $D$, then $F(T(p)) - a^d F(p)$ has degree at most $d - 1$. If this polynomial is nonzero, B\'ezout's theorem yields at most $d(d - 1)$ possible input points $p$. If it vanishes identically, then $T$ preserves $D$. Whenever $|a| \ne 1$, picking any used endpoint on $D$ (which differs from $b$) produces an infinite collinear orbit, a contradiction. Hence $a = -1$. Two distinct centers of symmetry would compose to a nonzero translation, again yielding an infinite collinear orbit, so there is at most one.
\end{proof}

Use the disjoint grouping from the proof of \eqref{eq:globalsharp}. Each group has at most $\min(s_i^2 / 2, 6M) + s_i / 2$ selected pairs, with the last term accounting for the exceptional record. Since $\min(s_i^2 / 2, 6M) \le s_i \sqrt{3M}$, summing over $i$ and taking $n \to \infty$ followed by $\tau \downarrow 0$ yields \eqref{eq:linearrecords}. In particular, if $|B| \le C n$ blockers block a fixed positive proportion of pairs, then the number of distinct records they use must be quadratic.

If some records are each used at least $r$ times, applying \eqref{eq:linearrecords} only to the $e_r$ pairs they carry gives
\[
  \limsup_{n \to \infty} \frac{e_r}{n^2} \le \frac{3}{r}.
\]
Thus records whose multiplicity diverges with scale can together account for at most $o(n^2)$ pairs. When $e \ge \delta n^2$, draw a uniform pair and let $D$ be the multiplicity of its record. Fixing $r$ first, we have $\E \log D \le \log r + \Pr(D \ge r) \log n$; letting $r \to \infty$ gives $\E \log D = o(\log n)$. Hence $\HH(U \mid Z) \ge (1 - o(1)) \log n$, where $Z$ and $U$ are the chosen blocker and the undirected ratio. This is a conditional strengthening, under a linear blocker budget, of the entropy lower bound of Part~\ref{part:ratios}.

\medskip\noindent\textbf{Why a linear number of blockers can block a positive proportion of pairs.}\ Following \cite[p.~34]{PW}, take the $2m$ points on the parabola $y = x^2$ with $x$-coordinates $\pm 2^i$ for $1 \le i \le m$. Every pair with opposite signs of $x$ contains $(0, 2^{i+j})$ on its open segment, so $2m - 1$ blockers suffice to block $m^2$ pairs. Yet there are at least $m^2 / 2$ distinct records, as follows from Lemma~\ref{lem:alg} or directly by counting the pairs $(i + j, |i - j|)$. This example shows that changing ``all pairs'' to ``a fixed positive proportion of pairs'' alters the answer to the blocker-number problem.

\Needspace{35\baselineskip}
\section{Verification Roadmap and Scope of Conclusions}\label{sec:audit}

Table~\ref{tab:audit} summarizes how the components of the localization argument can be audited independently.

\begin{table}[htbp]
\centering
\caption{Modular verification roadmap for the localization argument.}\label{tab:audit}
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}p{.22\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Location & Independently checkable components \\
\midrule
Section~\ref{sec:application} & Uses only harmonic weighting and Tur\'an's theorem to reduce the absence of a fixed visible clique to \eqref{eq:lp}. Can be read independently assuming the local theorem. \\
\addlinespace[9pt]
Sections~\ref{sec:merging}--\ref{sec:unit} & Adapts the grid and labeling methods of \cite{Sarkar} using endpoint-only merging. The key change is allowing the middle part to consist of endpoints as well; the multiplicity and scale-summation estimates \eqref{eq:weighted}--\eqref{eq:scales} must hold simultaneously. \\
\addlinespace[9pt]
Sections~\ref{sec:cut}--\ref{sec:recover} & Backwards deletion counts only open trapezoids, and background points on arbitrary lines participate in dual sampling. Scanning requires checking \eqref{eq:counts}, \eqref{eq:sigma}, and splitting by the inverse denominator. Conclusion \eqref{eq:smalllimit} holds samplewise and replaces the global short-arc count. \\
\addlinespace[9pt]
Sections~\ref{sec:thin}--\ref{sec:motions} & The heaviest analytic steps. Key items to verify are the degrees retained after ergodic decomposition, uniform quantification over arbitrary velocities, \eqref{eq:area} and \eqref{eq:dob} in the double average, and kernel stability when recovering projective motions from planar motions. \\
\addlinespace[9pt]
Sections~\ref{sec:types}--\ref{sec:transition} & Integrates the maximum number of heterochromatic pairs locally before taking limits so that all admissible colorings share a single threshold. Places are chosen only after witnesses are fixed, ensuring that neither the number field nor the set of places varies with large windows. \\
\addlinespace[9pt]
Sections~\ref{sec:global}--\ref{sec:globalapps} & Adds the short-arc count grouped by geometric curves; \eqref{eq:sumprob} must be proved prior to conditioning. Given the global theorem, pair grouping, nearly complete visible subsets, and homothety counts on low-degree curves can be checked separately. \\
\bottomrule
\end{tabularx}
\end{table}

\Needspace{16\baselineskip}
\medskip\noindent\textbf{Strength of the conclusions.}\ Building on the methods of \cite{Sarkar}, this part develops a local argument preserving endpoint identities. This exposition has not undergone independent peer review or line-by-line formal verification. In particular, the local theorem cannot be deduced as a direct corollary of \cite[Theorem~1.1]{Sarkar}. Concentrating a positive proportion of endpoints on a single curve and obtaining $\Omega(n^r)$ visible cliques require the additional argument of Section~\ref{sec:global}. The ratio-count and energy estimates of Part~\ref{part:ratios} do not depend on the present part.

\medskip\noindent\textbf{Remaining conjectures.}\ This part does not establish the general $n \log n$ lower bound asked by Pinchasi, nor does it resolve \cite[Conjecture~11]{PW} concerning color classes that merely cross pairwise. Part~\ref{part:convex} gives a counterexample to \cite[Conjecture~12]{PW}, independently of the candidate proof presented here. If blockers are allowed to block an entire line from outside the segment between the two endpoints, convexity of a region no longer guarantees the needed interior points, and the proof of Corollary~\ref{th:vis} cannot be carried over.

\subsection{Attribution and scope of citations}
The preprint \cite{Sarkar} is the primary source for this part: triangular grids, collapse labelings, scale comparison, scanning recovery, scalar lifts, projective rigidity, majority colors, and place transitions all follow its program. When cross-checking, one should consult the December~13, 2026 version of \cite{Sarkar} at the following specific locations:
\begin{itemize}
\item \cite[Section~2]{Sarkar} for the nine-point theorem grids, \cite[Section~3]{Sarkar} for the short-arc method, and \cite[Sections~4--6]{Sarkar} for additive labelings, contraction limits, and number-field coefficients.
\item \cite[Section~7]{Sarkar} for projective separation and \cite[Section~8]{Sarkar} for the three stationarity properties, scanning, coordinate recovery, and thinning.
\item \cite[Section~9]{Sarkar} for lifts and infinitesimal rigidity---in particular, Proposition~9.3, Theorem~9.5, and Proposition~9.6---and \cite[Section~10]{Sarkar} for algebraic normalizations, types, and the arithmetic method.
\end{itemize}
The main theorem of \cite{Sarkar} imposes a uniform collinearity upper bound on all points, whereas here only designated endpoints are bounded per line. The two preprints \cite[Theorem~1.1]{Sarkar2} and \cite[Theorems~1 and~2]{Kominers} on the Big-Line--Big-Clique problem are cited solely to distinguish that problem from the blocker setting. In \cite{PW}, Conjecture~3 appears on p.~31 and Conjecture~9 and Proposition~10 appear on p.~35, with our parameter $k$ corresponding to $\ell - 1$ there. Among the auxiliary tools, \cite[Theorem~2.3]{PRRW} supplies the affine energy bound, \cite{ST} and \cite{FK} provide classical incidence and multidimensional Szemer\'edi inputs, \cite{Lindenstrauss} supplies pointwise ergodic theorems along dyadically dilated rectangles and tempered F\o lner sequences, \cite{Kallenberg} supplies weak-convergence couplings, conditional distributions, and ergodic decomposition, and \cite{LT} supplies the Palm and mass-stationarity framework.

\makeatletter
\renewcommand*\toclevel@section{0}
\makeatother
\section*{Use of AI}
We used OpenAI's Codex to explore proof strategies and to develop and revise the mathematical arguments. Codex also assisted with drafting and typesetting the manuscript and with formalizing results from Part~\ref{part:local} in Lean~4. Some formal proofs use different arguments from those given here. Checking that the Lean statements match the claims of this paper requires separate review.

\clearpage
\renewcommand{\bibliofont}{\normalsize}

\end{document}